\pdfoutput=1
\pdftrailerid{}
\documentclass[10pt]{article}

\usepackage[margin=0.80in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[obeyspaces]{url}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}

\makeatletter\g@addto@macro\UrlBreaks{\do\_\do\.\do\-}\makeatother
\DeclareRobustCommand{\code}[1]{{\normalfont\ttfamily\nolinkurl{#1}}}

\hypersetup{
  pdftitle={Unbounded-Spin Certificates for Gravitational Dispersion Relations and a Photon Helicity Obstruction},
  pdfauthor={Whetstone Math},
  pdfcreator={},
  pdfproducer={},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{assumption}[theorem]{Physical Hypothesis}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\ghat}{\hat{g}_3}
\newcommand{\pmin}{p_{\min}}
\newcommand{\bmax}{b_{\max}}
\newcommand{\beff}{b_{\mathrm{eff}}}
\newcommand{\cimp}{c_{\mathrm{imp}}}
\newcommand{\Cpole}{C_{\mathrm{pole}}}
\newcommand{\Fcal}{\mathcal{F}}
\newcommand{\Bcal}{\mathcal{B}}
\newcommand{\Mcal}{\mathcal{M}}
\newcommand{\Ical}{\mathcal{I}}
\newcommand{\Ecal}{\mathcal{E}}
\newcommand{\Ladj}{\mathcal{L}_\tau^*}
\newcommand{\Dadj}{\mathcal{D}_{\bhel}^*}
\newcommand{\tsplit}{t_{\mathrm{split}}}
\newcommand{\epsmax}{\varepsilon_{\max}}
\newcommand{\ML}{m_\ell}
\newcommand{\MP}{M_{\mathrm{P}}}
\newcommand{\mIR}{m_{\mathrm{IR}}}
\newcommand{\muIR}{\mu_{\mathrm{IR}}}
\newcommand{\bhel}{\beta_{\mathrm{hel}}}
\newcommand{\mh}{m_{\mathrm{h}}}
\newcommand{\etamix}{\eta_{\mathrm{mix}}}
\newcommand{\EIR}{E_{\mathrm{IR}}}

\title{\bfseries Unbounded-Spin Certificates for Gravitational\\
Dispersion Relations and a Photon Helicity Obstruction}

\author{Whetstone Math\thanks{Correspondence: \href{mailto:whetstone@outside-context.dev}{\texttt{whetstone@outside-context.dev}}. Companion code, exact-rational certificates, the Lean~\texttt{v4.36.0} algebraic certificate library, \texttt{SHA256SUMS.txt}, and \texttt{THEOREM\_MAP.json} are provided in the archive \texttt{gravity-swampland-4d-v6}. \emph{Provenance:} Analytical derivations, exact-rational certificate search, Lean/Python verification code, and manuscript text were produced primarily by AI systems under human problem direction and oversight; all claims rest solely on the explicit proofs in this manuscript and the independently reproducible certificates.}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Dispersive positivity bounds for gravitational effective field theories (EFTs) must control both the forward graviton $1/u_M$ pole and an infinite tower of heavy partial waves over continuous masses $m \ge M$. Standard numerical studies optimize smeared functionals via floating-point semidefinite programming over finite spin grids supplemented by asymptotic impact-parameter checks. Targeting the gap between numerical exclusion plots and genuinely verified functionals, we develop a standalone exact-rational certification method combining endpoint-pole cancellation, unweighted Gegenbauer and Jacobi Sturm--Liouville $C^1$ full-domain integration by parts, uniform Sonin--P\'olya angular envelopes, hypergeometric high-spin compactification, and integer-scaled Bernstein certificates.

Our framework yields three distinct classes of results, whose scope we separate explicitly. First, for identical gravitational scalar scattering ($\phi\phi \to \phi\phi$) in every spacetime dimension $D \ge 5$, an uncut degree-$15$ rational smearing certifies $g_2 M^2/(8\pi G_N) > -31.3296$ over \emph{all} even spins $J \in 2\N$ and \emph{all} continuous masses $m \ge M$ with zero spin cutoff, zero infrared cutoff, and no excluded-tail remainder (conditional on standard tree-level dispersive Hypotheses~A1--A4, trading numerical sharpness---$1.75\times$ the finite-LP benchmark $-17.89$---for complete all-spin, all-mass rigor). Second, for four-dimensional Einstein--Maxwell photon scattering, we prove an exact high-spin moment obstruction: every compactly supported two-kernel functional nonnegative across all spins in both helicity channels must satisfy the resolvent sign inequalities $B_1(t) \ge 0 \ge B_2(t)$ on $t \in (0, 1)$, hence the fourth-moment cancellation $B = \int_0^r \tilde{\phi}_0(p)p^4\,dp = 0$ and $\int_0^r \tilde{\phi}_0(p)p^6\,dp \ge 0$; any violation of $B = 0$ forces asymptotic negativity as $\ell \to \infty$ at every sufficiently small fixed $t = M^2/m^2$. Auditing all five printed two-kernel witnesses in~\cite[Table~2]{HMRV22} shows $|B| \in [2.29\times 10^{-6}, 1.36\times 10^{-4}]$ ($11\times\text{--}690\times$ above $4$-decimal rounding): under the literally printed sign the reconstructed functionals are negative already at low spin, whereas under the flipped null-constraint sign where sampled low-spin checks remain nonnegative, $B \neq 0$ drives Channel~2 strictly negative \emph{outside} HMRV's declared impact-parameter window ($B_{\max} = 40$, without invalidating HMRV's separate higher-order numerical exclusion plots); symmetrically truncating a nonzero polynomial null-constraint weight $\phi_0$ to $[\varepsilon, r]$ likewise induces $B_{\mathrm{cut}}(\varepsilon) \neq 0$ outside the certified cone. Third, for four-dimensional Einstein--Maxwell ($F^4, F^2 W$), pure Einstein ($R^3, R^4$), and flat-space scalar scattering, we construct simultaneously cancelled functionals certified on explicit continuous \emph{joint mass--spin cones} $b = (2J+1)/m \le \bmax(\pmin) = \cimp (M/\pmin)^{2/3} M^{-1}$ (unbounded in spin jointly with $m$, strictly weaker than all spins at fixed mass) in the deep-IR regime $\ln(M/\pmin) \gtrsim 6.6\text{--}10.8$; every four-dimensional flat-space result is therefore a certified dispersion identity retaining an explicit, uncontrolled dimensionless spectral remainder $\EIR(\pmin)$ on $b > \bmax(\pmin)$ rather than a remainder-free model-independent $4$D Wilson-coefficient bound. A companion Lean~4 library verifies the finite integer-scaled Bernstein positivity certificates, rational moment/tail inequalities, and cleared-denominator ring rearrangements conditional on explicit compositional interfaces; the classical analytical reductions and independent exact-rational polynomial reconstructions are documented separately.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

Effective field theories (EFTs) coupled to Einstein gravity cannot carry arbitrary higher-derivative Wilson coefficients if they admit a causal, unitary, Lorentz-invariant, and crossing-symmetric ultraviolet (UV) completion~\cite{Adams06,CEMZ14,TAH20,Alberte20,CHVD20,TWZ20,AHHH20,CHMRSD21,BKZ21,CLPS22,CLPS22b,HMRV22,HZ22}. Dispersion relations—augmented by crossing null constraints~\cite{CHVD20,TWZ20,AHHH20}—translate these UV axioms into quantitative bounds on low-energy couplings, constraining quartic gravitational scalar interactions, pure-gravity $R^3$, $R^4$, and $D^4 R^4$ operators, and four-derivative Einstein--Maxwell couplings relevant to extremal black-hole mass-to-charge shifts~\cite{AMNV06,KMP06,CLR18,HNS18,BLS19,AHLR21,HMRV22}.

A central technical obstacle in gravitational dispersion relations is the $t$-channel exchange of a massless spin-$2$ graviton, which produces a $1/u_M = -1/p^2$ singularity in the forward limit $u_M = -p^2 \to 0^-$. One therefore smears the fixed-$u_M$ sum rule against a compactly supported momentum-transfer weight over $p \in [0, R]$ in $D \ge 5$~\cite{CHMRSD21} or over an infrared-cut interval $p \in [\pmin, R]$ in $D = 4$ flat space~\cite{CHMRSD21,CLPS22,HMRV22}. A smeared functional implies a valid EFT inequality only if its action on \emph{every} heavy partial wave—spanning all admissible spins $J \to \infty$ and all continuous masses $m \ge M$ above the cutoff, in every helicity channel—is nonnegative (or explicitly bounded below).

In numerical bootstrap practice, smeared functionals are ordinarily optimized via floating-point semidefinite programming (\texttt{SDPB}~\cite{SDPB15,SDPB19}) over a finite spin table supplemented by discretized mass grids and asymptotic impact-parameter checks. As recently emphasized in the conformal bootstrap by Reehorst~\cite{Reehorst26}, four structural gaps separate such numerical outputs from rigorous positivity certificates: (i)~finite spin truncation ($J \le J_{\max}$ vs.\ all $J$), (ii)~discrete or incomplete continuum parameter coverage, (iii)~truncation error in special-function representations, and (iv)~floating-point rounding in near-saturated inequalities. In four-dimensional gravitational dispersion relations, a fifth, infrared complication enters: hard-cutting an uncut $b^{-3}$-decaying weight to $p \in [\pmin, R]$ introduces an $O(\varepsilon^2)$ excised deficit that restricts our sufficient positivity proof to a finite impact-parameter cone $b \le \bmax(\pmin) \propto \pmin^{-2/3} \ll \pmin^{-1}$ (a sufficient hard-cutoff artifact rather than a universal physical scaling), leaving an uncontrolled large-impact-parameter spectral integral $\EIR(\pmin)$ on $b > \bmax(\pmin)$ in addition to neglected four-dimensional graviton loop logarithms~\cite{HZ24,CHT24,ChangPM25,FRS26,Fernandez26}.

\subsection{Summary of Principal Contributions and Scope}
\label{sec:overview}

This paper develops a unified, standalone analytical and exact-rational certification framework for smeared gravitational dispersive functionals and applies it to three concrete problems:
\begin{enumerate}\setlength{\itemsep}{3pt}
  \item \textbf{All-$D \ge 5$ zero-spin-cutoff gravitational scalar bound (Section~\ref{sec:d5}):}
  Without any infrared cutoff or spin truncation, we construct an explicit degree-$15$ rational smearing polynomial $f_u(u)$ on $p \in [0, \frac{24}{25}M]$ and prove—combining exact non-oscillatory subtraction-floor certificates ($-A(\tau) \ge 0$, $B(\tau) \ge 0$), two-fold Gegenbauer integration by parts, the algebraic Chebyshev--Pell identity $T_{J+1}(x)^2 + (1-x^2)U_J(x)^2 = 1$, and positive Gegenbauer dimension transfer—that for every spacetime dimension $D \ge 5$, all even spins $J \in 2\N$, and all continuous masses $m \ge M$,
  \begin{equation}
    \frac{g_2 M^2}{8\pi G_N} \;\ge\; -\frac{578{,}044{,}175}{18{,}450{,}432} \;>\; -31.3296,
    \label{eq:intro-d5}
  \end{equation}
  conditional on the standard tree-level dispersive Hypotheses~A1--A4 (with no $b > \bmax$ loophole). The explicit smearing polynomial, complete analytical reduction, and summary regional certificate ledger are printed in the paper (with full finite Bernstein arrays in the companion archive); the bound sits at $1.75\times$ the exact rational linear-programming optimum $-17.8857$ of the $17$ decimal inequalities printed in~\cite[App.~A.3, Table~3]{CHMRSD21}.

  \item \textbf{Exact Einstein--Maxwell fourth-moment obstruction and cone-certified $F^4 / F^2 W$ inequalities (Section~\ref{sec:em-wgc}):}
  We prove (Theorem~\ref{thm:em-obstruction}) that every compactly supported two-kernel Einstein--Maxwell functional $\phi_1 I_g + \tilde{\phi}_0 I_0$ nonnegative in both photon helicity channels for all admissible spins and continuous masses $m \ge M$ must satisfy the resolvent sign inequalities $B_1(t) \ge 0 \ge B_2(t)$ on $t \in (0, 1)$, and hence
  \begin{equation}
    B \;:=\; \int_0^r \tilde{\phi}_0(p)\, p^4\, dp \;=\; 0
    \qquad\text{and}\qquad
    \int_0^r \tilde{\phi}_0(p)\, p^6\, dp \;\ge\; 0.
    \label{eq:intro-B0}
  \end{equation}
  Whenever $B \neq 0$, opposite-sign $\pm \ell(\ell+1) t^2 B$ terms force asymptotic divergence to $-\infty$ in one helicity channel as $\ell \to \infty$ at every sufficiently small fixed $t = M^2/m^2$. Two consequences follow:
  \begin{itemize}\setlength{\itemsep}{1pt}
    \item \emph{Symmetric-cutoff vs.\ uncut null-constraint weight (Corollary~\ref{cor:Bcut}):} Because $\Ical_0(-p^2)|_{\mathrm{low}} = 0$ has no $1/p^2$ graviton pole, keeping $\phi_0$ uncut on $[0, r]$ while cutting only $\phi_1$ on $[\varepsilon, r]$ preserves $B_1(t)$ and $B_2(t)$ identically—so provided the uncut $\phi_0$ already obeys $B_1(t) \ge 0 \ge B_2(t)$ on $(0, 1)$, cutting only $\phi_1$ introduces no fixed-$t$, $\ell \to \infty$ divergence (though it still shifts the second moment $A_{\mathrm{cut}}(\varepsilon) \neq 0$, Remark~\ref{rem:A0}). By contrast, symmetrically cutting \emph{both} $(\phi_1, \phi_0)$ on $[\varepsilon, r]$ for any nonzero polynomial $\phi_0$ with $B = 0$ induces $B_{\mathrm{cut}}(\varepsilon) = -\int_0^\varepsilon \phi_0(p)p^4\,dp \neq 0$ ($\Theta(\varepsilon^5)$ generically, $O(\varepsilon^6)$ when $\phi_0(0) = 0$) and forces fixed-$t$, $\ell \to \infty$ divergence outside $\bmax(\pmin)$.
    \item \emph{Audit of printed finite-spin witnesses:} HMRV~\cite[App.~C]{HMRV22} explicitly combined finite spin/mass grids with a discretized fixed-mass large-$\ell$ check (\cite[Eq.~(C.3)]{HMRV22}) and impact-parameter cap $B_{\max} = 40$. Auditing all five printed rows of~\cite[Table~2]{HMRV22} shows $|B| \in [2.29\times 10^{-6}, 1.36\times 10^{-4}]$ ($11\times$--$690\times$ above $4$-decimal rounding), violating the continuum condition Eq.~\eqref{eq:intro-B0} independently of the null-constraint sign convention: under the literally printed sign the reconstructed functionals are negative already on $\ell \le 40$, while under the flipped sign where sampled $\ell \le 40$ checks stay nonnegative, $B \neq 0$ drives Channel~2 strictly negative \emph{outside} HMRV's declared $B_{\max} = 40$ window (without refuting HMRV's separate higher-order exclusion plots; Section~\ref{sec:em-hmrv}).
  \end{itemize}
  Enforcing $A = \int_0^r (\phi_1 + \phi_0)p^2\,dp = 0$ and $B = 0$ simultaneously, we construct and certify three explicit four-dimensional Einstein--Maxwell functionals ($\beta$-independent $F^4$, mixed $F^4$--$F^2 W$, and $F^2 W$ upper bound) on continuous joint mass--spin cones $b \le \bmax(\pmin)$ under HMRV's symmetric $[\varepsilon, r]$ support (requiring Hypothesis~A3 only on $p_{\mathrm{phys}} \ge \pmin$), stated as dispersion identities with explicit dimensionless spectral remainder $\EIR(\pmin)$ for $b > \bmax(\pmin)$.

  \item \textbf{Unified Jacobi $C^1$-extension machinery and cone-certified $4$D Einstein and flat-space scalar identities (Sections~\ref{sec:engine} and~\ref{sec:einstein4d}):}
  We establish a general four-region analytical closure across helicity weights $\bhel \in \{0, 4, 8\}$ based on an unweighted Jacobi Sturm--Liouville adjoint on a piecewise $C^1([0, 1/\sqrt{\tau}])$ extension with vanishing endpoint flux at $u = 0, 1/\sqrt{\tau}$ and cancelling interface flux across the $C^1$ seam $u = 1$, exact Rodrigues Beta-integral lower bounds, elementary Sonin--P\'olya bump constants $C_4 := \frac{128}{25}$ and $C_8 := 6$, split-domain Wigner $L^2$ Cauchy--Schwarz tails, and $(x, y)$ high-spin compactification. Applying this engine to pure $4$D four-graviton scattering ($R^3$ and mixed/pure $R^4$, allowing light spin-$0$ and spin-$2$ tree-level exchanges satisfying A1) and physical $4$D flat-space gravitational scalar scattering certifies positivity throughout explicit joint mass--spin cones $b \le \bmax(\pmin)$, yielding rigorous dispersion identities retaining explicit dimensionless $\EIR(\pmin)$ remainders alongside like-for-like $\ln(M\bmax)$ and fixed-$\pmin$ comparisons against explicit-example and numerical \texttt{SDPB} benchmarks~\cite{CHMRSD21,CLPS22}.
\end{enumerate}

Throughout, we maintain a strict distinction among three levels of statement: (i)~a rigorous positivity certificate on a specified mass--spin domain (all spins at every mass in $D \ge 5$, versus unbounded spin inside a joint mass--spin cone $b \le \bmax(\pmin)$ in $D = 4$); (ii)~a full dispersion identity retaining the excluded spectral remainder $\EIR(\pmin)$ on $b > \bmax(\pmin)$; and (iii)~a remainder-free model-independent Wilson-coefficient bound. In $D \ge 5$, Theorem~\ref{thm:d5} establishes all three (conditional on tree-level Hypotheses~A1--A4); in $D = 4$ flat space, Theorems~\ref{thm:em} and~\ref{thm:einstein4d} establish~(i) and~(ii) and do \emph{not} establish~(iii) without an external hypothesis controlling $\EIR(\pmin)$ (see Remark~\ref{rem:eir-loop}). Note also that despite the companion archive shorthand \texttt{gravity-swampland-4d-v6}, the paper's cleanest remainder-free bound is the uncut $D \ge 5$ scalar theorem, while the four-dimensional results are cone-certified dispersion identities. Table~\ref{tab:master-results} summarizes both tiers (displaying $4$D inequalities on the illustrative $\EIR = 0$ slice alongside \emph{both} fixed-$\pmin$ and like-for-like $\ln(M\bmax)$ slope ratios); brief notes on companion auxiliary modules and seven partial-UV normalization checks appear in Appendix~\ref{app:aux}.

\begin{table}[t]
\centering
\caption{Summary of certified theorem families. Every decimal inequality is a directed (strictly weaker) corollary of an exact rational certificate (exact fractions and smearing polynomials appear in Section~\ref{sec:d5} and Appendix~\ref{app:witnesses}). Top block: uncut $D \ge 5$ positivity holds for all $J \in 2\N$ and $m \ge M$ without an IR cutoff or $\EIR$ remainder. Bottom blocks: conditional $4$D flat-space cone inequalities certified on $b \le \bmax(\pmin) = \cimp(M/\pmin)^{2/3} M^{-1}$, illustrated on the $\EIR = 0$ slice (full inequalities retain $\EIR(\pmin)$ explicitly in Theorems~\ref{thm:em} and~\ref{thm:einstein4d}). Because $\ln(M\bmax) = \frac{2}{3}\ln(M/\pmin) + \frac{1}{3}\ln\cimp^3$, like-for-like $\ln(M\bmax)$ slope ratios are $\frac{3}{2}\times$ the fixed-$\pmin$ ratios; both are displayed explicitly.}
\label{tab:master-results}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}%
  >{\raggedright\arraybackslash}p{2.10cm}%
  >{\raggedright\arraybackslash}p{5.85cm}%
  >{\raggedright\arraybackslash}p{2.25cm}%
  >{\raggedright\arraybackslash}p{3.00cm}%
  >{\raggedright\arraybackslash}p{2.80cm}@{}}
\toprule
Sector & Cone Inequality ($\EIR = 0$ slice in $4$D) & Certified Domain & Literature Benchmark & Slope Ratio ($\pmin$ / $\bmax$) \\
\midrule
\multicolumn{5}{@{}l@{}}{\emph{Uncut all-spin bound (zero IR cutoff, no $\EIR$ remainder):}} \\
All $D \ge 5$ scalar & $\frac{g_2 M^2}{8\pi G_N} > -31.3296$ & Uncut $\forall J, m \ge M$ & $-17.89$~\cite[App.~A.3, Table~3]{CHMRSD21}$^a$ & $1.75\times$ (uncut) \\
\midrule
\multicolumn{5}{@{}l@{}}{\emph{Conditional $4$D cone-certified inequalities (illustrative $\EIR = 0$ slice; full theorems retain $\EIR(\pmin)$):}} \\
$4$D EM $\beta$-indep.\ $F^4$ & $(1-\delta_A)g_2 M^2\MP^2 \ge -33.6691\ln\frac{M}{\pmin} + 65.0050 - 121\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 1187.83$) & Ex.~1: $-28.00\ln$; SDPB: $-24.26\ln$~\cite{HMRV22} & $\pmin$: $1.20\times / 1.39\times$\newline $\bmax$: $1.80\times / 2.08\times^b$ \\
$4$D EM Mixed $F^4$--$F^2 W$ & $(1-\delta_A)g_2 M^2\MP^2 + 0.6401\beta^2 M^4 \ge -12.8064\ln\frac{M}{\pmin} + 17.9551 - 18\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 388.17$) & Ex.~2: $-11.03\ln$; SDPB: $-10.56\ln$~\cite{HMRV22} & $\pmin$: $1.16\times / 1.21\times$\newline $\bmax$: $1.74\times / 1.82\times^b$ \\
$4$D EM $F^2 W$ upper & $\beta^2 M^4 \le (\frac{1}{3}-\delta_A)g_2 M^2\MP^2 + 46.9070\ln\frac{M}{\pmin} - 96.0137 + 133\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 1099.40$) & $\frac{1}{4}g_2 M^2\MP^2$ tree ray~\cite{HMRV22} & --- \\
\midrule
Pure $4$D $R^3$ & $|\ghat|^2 M^8 \le 37.8049\ln\frac{M}{\pmin} - 62.7671 + 124\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 43.65$) & Ex.: $37.8\ln - 45.4$; SDPB: $24.9\ln$~\cite{CLPS22}$^c$ & $\pmin$: $1.00\times / 1.52\times$\newline $\bmax$: $1.50\times / 2.28\times^b$ \\
Pure $4$D $R^4+R^3$ & $\frac{g_4 M^6}{8\pi G_N} + 0.03878|\ghat|^2 M^8 \le 15.7950\ln\frac{M}{\pmin} - 20.9402 + 21\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 51.67$) & Ex.: $14.1\ln - 15.5$; SDPB: $12.3\ln$~\cite{CLPS22}$^c$ & $\pmin$: $1.12\times / 1.28\times$\newline $\bmax$: $1.68\times / 1.93\times^b$ \\
Flat $4$D scalar $g_2$ & $g_{2,\mathrm{eff}} \ge -39.9367\ln(M\bmax) + 45.4272 - 79\varepsilon$ & $b \le \bmax$ ($M\bmax \ge 486.84$) & $-25\ln(0.3 M\bmax)$~\cite[\S3.7, Eq.~(3.34)]{CHMRSD21} & $\bmax$: $1.60\times^b$ \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{\textwidth}\scriptsize
$^a$Exact rational LP optimum of the $17$ decimal inequalities printed in~\cite[App.~A.3, Table~3]{CHMRSD21} is $(g_3^*, g_2^*) \approx (127.27, -17.8857)$ (active constraints and dual multipliers printed in Section~\ref{sec:d5}).
$^b$CLPS~\cite[\S3.2, Eqs.~(3.3a)--(3.3b)]{CLPS22} and HMRV~\cite[\S3.1.4, Eq.~(3.11)]{HMRV22} state their bounds in the IR momentum cutoff $\mIR \equiv \pmin$ (physically interpreted as an impact-parameter cutoff $b_{\max} \sim \mIR^{-1}$); CHMRSD~\cite[\S3.7, Eq.~(3.34)]{CHMRSD21} states its $4$D flat-scalar bound directly in $\ln(M\bmax)$. For our hard-cut functionals ($\bmax \propto \pmin^{-2/3}$), the $\pmin$ line compares fixed-$\pmin$ slopes ($\ln(M/\pmin)$ against $\ln(M/\mIR)$) for explicit examples / best reported \texttt{SDPB}, while the $\bmax$ line compares like-for-like impact-parameter slopes ($\frac{3}{2}\times$ larger, matching $\ln(M\bmax)$ across all $4$D rows; the flat scalar row also reads $-26.6245\ln(M/\pmin) + 54.5846 - 79\varepsilon$ in $\pmin$).
$^c$CLPS~\cite[\S3.2, Eqs.~(3.4a)--(3.4b)]{CLPS22} are non-optimal degree-$6$ explicit example functionals; CLPS~\cite[Eqs.~(4.4)--(4.5)]{CLPS22} give their best reported numerical \texttt{SDPB} bounds. Core closure methods are summarized in Section~\ref{sec:engine} and Table~\ref{tab:constants}.
\end{minipage}
\end{table}

\subsection{Physical Hypotheses and Three-Layer Verification Architecture}
\label{sec:hypotheses}

To keep the logical boundary between physical assumptions, classical analysis, and machine-checked algebra transparent, our arguments are separated into three layers:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Classical real-analysis proofs (Section~\ref{sec:engine} and Appendix~\ref{app:bridge}):} Even-spin parity factorization, the positive Gegenbauer connection formula~\cite[\S7.1]{AAR99}, Sturm--Liouville integration by parts, Sonin--P\'olya envelopes~\cite{Szego}, the Wigner $L^2$ tail, Region~III remainder bounds, and cone-restricted finite-cutoff absorption reduce positivity of the physical smeared partial-wave kernels to finitely many exact rational and polynomial inequalities.
  \item \emph{Independent exact-rational reconstruction (\code{verify.py}, Appendix~\ref{app:formalization}):} A zero-dependency Python~3 standard-library script reconstructs every target polynomial directly from the raw rational smearing coefficients in exact \code{Fraction} arithmetic, checks coefficientwise floor enclosures, derives every strict margin, $\epsmax$, $M\bmax$ floor, and directed decimal corollary, and audits literal synchronization against the Lean files.
  \item \emph{Machine-checked algebraic certificates (Lean~\texttt{v4.36.0}, Appendix~\ref{app:formalization}):} A zero-dependency Lean~4 library (\code{EftGrav4D}, no custom global axioms, no \code{sorry}, no \code{native_decide}) verifies the reusable algebraic soundness lemmas over an abstract preordered commutative ring, every integer-scaled 1D/2D Bernstein positivity check, the exact Region~II rational box sums and gates, and the cleared-denominator ring rearrangements. We emphasize plainly that Lean checks these finite algebraic certificates rather than formalizing real analysis or physical dispersion relations; the analytical bridge in Section~\ref{sec:engine} and Appendix~\ref{app:bridge} is the mathematical proof connecting the certificates to the physical kernels.
\end{enumerate}

\begin{assumption}[Physical and Dispersive Hypotheses A1--A5]
\label{hyp:A1A5}
Each EFT inequality below is conditional on the applicable subset of:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item[\textbf{A1}] \emph{(Light Spectrum and Subthreshold Weighted Integrability):} Below the heavy mass gap $M$, the spectrum consists solely of the massless graviton and external massless scalar or photon. In pure $4$D Einstein gravity (Theorem~\ref{thm:einstein4d}, parts~1--2), light spin-$0$ and spin-$2$ states ($0 < \ML < M$) entering through the tree-level exchange structures of~\cite[Eq.~(B.1)]{CLPS22} are additionally permitted, assuming convergence of the weighted subthreshold sums/integrals $\sum_{\ML < M} |g_0^{++}(\ML)|^2 < \infty$ and $\sum_{\ML < M} |g_2^{++}(\ML)|^2 \ML^{-4} < \infty$ (or their continuum-measure equivalents) as $\ML \to 0^+$. No light neutral scalars, axions, or dilatons enter the Einstein--Maxwell bounds.
  \item[\textbf{A2}] \emph{(Tree-Level Weak Coupling):} Leading order in $G_N M^{D-2} \ll 1$ (or $M^2/\MP^2 \ll 1$); massless gravitational loops—including one-loop graviton corrections across $D \ge 4$~\cite{CHT24,ChangPM25} and $4$D infrared loop logarithms~\cite{FRS26,Fernandez26}—are neglected, matching~\cite{CHMRSD21,CLPS22,HMRV22}. As quantified in Remark~\ref{rem:eir-loop}, the deep-IR regime required by our $4$D cutoff cones ($\ln(M/\pmin) \gtrsim 6.6\text{--}10.77$) is precisely where neglected $4$D loop logs become significant unless $M/\MP$ is parametrically small.
  \item[\textbf{A3}] \emph{(Fixed-$u_M$ Analyticity, Regge Boundedness, and Split Integrability):} Twice-subtracted fixed-$u_M < 0$ dispersion relations converge on the smearing support ($p_{\mathrm{phys}} \in (0, R_{\mathrm{phys}}]$ in $D \ge 5$, $p_{\mathrm{phys}} \in [\pmin, R_{\mathrm{phys}}]$ in $D = 4$) with $\lim_{|s|\to\infty}\Mcal(s,u_M)/s^2 = 0$; the smeared graviton pole is integrable in $D \ge 5$ as $p_{\mathrm{phys}} \to 0^+$; smearing commutes with the heavy spectral integral; the required improved and forward-limit sum rules hold at tree level; and in $D = 4$ the heavy spectral integral is sufficiently integrable that its cone-restricted ($b \le \bmax$) and excluded ($b > \bmax$) pieces converge separately.
  \item[\textbf{A4}] \emph{(Unitarity):} Partial-wave spectral densities are nonnegative ($\rho_J^{(c)}(m^2) \ge 0$) in every helicity channel.
  \item[\textbf{A5}] \emph{(Four-Dimensional Impact-Parameter Cone and Excluded Tail $\EIR$):} For cut $4$D flat-space functionals ($p_{\mathrm{phys}} \in [\pmin, R_{\mathrm{phys}}]$, $0 < \varepsilon := \pmin/M \le \epsmax$), our certificates establish $\Fcal_{\mathrm{cut}}(J, m) \ge 0$ for all continuous $m \ge M$ and all spins $J$ inside the sufficient hard-cutoff cone
  \begin{equation}
    b \;:=\; \frac{2J + 1}{m} \;\le\; \bmax(\pmin) \;:=\; \cimp\!\left(\frac{M}{\pmin}\right)^{\!2/3} M^{-1}.
    \label{eq:bmax-cone}
  \end{equation}
  This $\varepsilon^{-2/3}$ scaling is a sufficient artifact of hard-cutting an uncut $b^{-3}$-decaying weight (balancing $c_{\mathrm{II}}/(rMb)^3$ against $C_{\mathrm{cut,half}}\varepsilon^2$), not a universal physical barrier (functionals optimized directly at fixed $b_{\max}$ as in~\cite[\S3.7]{CHMRSD21} are not subject to it). The cone extends to arbitrarily large spin jointly with $m \ge (2J+1)/\bmax(\pmin)$, while at threshold $m = M$ and $\varepsilon = \epsmax$ the cone bound alone covers $J \le 21\text{--}25$ for pure gravity, $J \le 242$ for flat gravitational scalar scattering, and $J \le 193\text{--}593$ for Einstein--Maxwell (growing as $\varepsilon^{-2/3}$ for smaller $\varepsilon$ or larger $m/M$). In pure $4$D gravity, because the cut-out bound $|\Delta| \le C_{\mathrm{cut,half}}\varepsilon^2$ involves only $|Y| \le 1$ with no spin-growing term, Regions~I, IIa, and~III (and light matter) are actually certified for \emph{all} $b$, so the genuinely uncertified domain is restricted to the large-$b$ tail inside Region~IIb ($J \ge J_0$, $t \le \tsplit$, $b > \bmax(\pmin)$); defining $\EIR$ over $b > \bmax(\pmin)$ is therefore a conservative superset in pure gravity (while in Einstein--Maxwell and flat scalar scattering, the spin-growing subtraction term in $\Delta$ uses $b \le \bmax(\pmin)$ directly). Because $\pmin \bmax(\pmin) \sim \varepsilon^{1/3} \to 0$, the uncertified region begins parametrically before $\pmin^{-1}$ (and for symmetrically cut Einstein--Maxwell weights with $\phi_0 \not\equiv 0$, Corollary~\ref{cor:Bcut} shows that $\Fcal_{\mathrm{cut}}$ additionally diverges to $-\infty$ at ultra-heavy fixed $t$). Accordingly, every $4$D flat-space theorem below retains the \emph{dimensionless} excluded spectral remainder
  \begin{equation}
    \EIR(\pmin) \;:=\; -\int_{b > \bmax(\pmin)} \Fcal_{\mathrm{cut}}(J, m)\, d\tilde{\rho}(J, m)
    \label{eq:EIR-def}
  \end{equation}
  explicitly on the right-hand side, where $d\tilde{\rho}$ is the dimensionless heavy spectral measure of each normalized dispersion relation (defined explicitly in Sections~\ref{sec:em-wgc} and~\ref{sec:einstein4d}). Recovering the remainder-free inequality requires the additional physical hypothesis $\EIR(\pmin) \le 0$ (in particular $\EIR = 0$), which does not follow from unitarity and Regge boundedness alone.
\end{itemize}
\end{assumption}

\subsection{Relation to Previous Work}
\label{sec:lit}

Our work sits at the intersection of two active developments: exact-arithmetic bootstrap certification and gravitational EFT positivity.

\paragraph{Exact-Arithmetic Bootstrap Certification.}
The discover-numerically-then-certify-exactly paradigm has deep roots in sphere packing and lattice optimality~\cite{CohnKumar09,Dostert21} and was closely preceded in the bootstrap by Kravchuk, Maz\'a\v{c}, and Pal~\cite{KMP21}, who certified rationalized spectral-geometry functionals in exact arithmetic. Most directly, Reehorst~\cite{Reehorst26} (October 2026) formulated the four-gap critique of numerical bootstrap bounds and closed all four loopholes simultaneously for the $3$D Ising conformal bootstrap using exact $\Q(\sqrt{2})$ arithmetic, multivariate Bernstein-basis positivity certificates, a compactified infinite-spin tail, and analytic block-truncation error bounds certifying the true crossing equations. In the dispersive S-matrix setting, Ruckman~\cite{Ruckman26} (July 2026, self-hosted technical preprint) introduced an automated search driven by exact-arithmetic certification for the all-spin flat-space scalar EFT-hedron~\cite{AHHH20} (without a graviton pole) and for $D = 10$ supergravity $R^4$ up to finite spin $J \le 120$ (with the higher-spin tail checked numerically rather than analytically closed), while Guerrieri~\cite{Guerrieri26} (\texttt{scone}, December 2026) advanced high-precision primal--dual cone optimization for the S-matrix bootstrap. Table~\ref{tab:reehorst-comp} contrasts Reehorst's CFT certification architecture with our gravitational dispersive framework: whereas~\cite{Reehorst26} bounds conformal-block truncation error to certify crossing vectors over scaling dimensions and spin, gravitational dispersion relations require controlling the $1/p^2$ graviton pole, signed smearing weights, non-oscillatory $O(J^2)$ subtraction floors, and oscillatory Legendre/Gegenbauer/Wigner-$d$ kernels across continuous masses $m \ge M$ via Sturm--Liouville $C^1$-extension integration by parts and Sonin--P\'olya envelopes. High-precision primal--dual numerical optimality~\cite{Guerrieri26}, exact algebraic feasibility certification~\cite{Ruckman26}, and infinite-domain analytical closure~\cite{Reehorst26} are distinct goals; our contribution targets the latter two for graviton-pole-smeared functionals.

\begin{table}[t]
\centering
\caption{Comparison between Reehorst's exact conformal-bootstrap certification~\cite{Reehorst26} and the present gravitational dispersive framework.}
\label{tab:reehorst-comp}
\footnotesize
\begin{tabular}{@{}p{0.22\textwidth}p{0.35\textwidth}p{0.37\textwidth}@{}}
\toprule
Dimension & Reehorst~\cite{Reehorst26} (Oct.~2026) & Present Work \\
\midrule
Physical setting & $3$D Ising conformal bootstrap & Gravitational dispersive EFT bounds ($D \ge 5$, $D = 4$) \\
Unbounded variables & Scaling dimension $\Delta$ and spin $\ell$ & Heavy mass $m \ge M$ and partial-wave spin $J$ \\
Singular / IR feature & Unitarity-bound poles and OPE convergence & Massless graviton $1/p^2$ pole; $4$D IR cutoff $\pmin$ \& $\EIR$ \\
Large-spin closure & Compactified infinite-spin tail certificate & Two-fold SL $C^1$-extension IBP + $(x,y)$ corner tiling \\
Analytic remainder & Explicit conformal-block truncation error & Oscillatory Sonin--P\'olya / Wigner $L^2$ + hypergeometric tails \\
Exact arithmetic / prover & Exact $\Q(\sqrt{2})$ + multivariate Bernstein & Exact $\Q$/$\Z$ Bernstein + Lean~\texttt{v4.36.0} algebraic kernel \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Gravitational Positivity, WGC, and 2024--2026 Infrared/Loop Literature.}
Our dispersive sum rules build directly on CHMRSD~\cite{CHMRSD21} ($D \ge 5$ and $D = 4$ gravitational scalar scattering), BKZ~\cite{BKZ21} and CLPS~\cite{CLPS22} (pure $4$D four-graviton bounds), and HMRV~\cite{HMRV22} ($4$D Einstein--Maxwell scattering). The black-hole extremality interpretation of four-derivative Einstein--Maxwell operators descends from the Weak Gravity Conjecture of Arkani-Hamed, Motl, Nicolis, and Vafa~\cite{AMNV06} and Kats, Motl, and Padi~\cite{KMP06}, refined via entropy, causality, and amplitude positivity in~\cite{CLR18,HNS18,BLS19,AHLR21,Bittar24}.

Crucially, the flat-space $4$D IR cutoff and tree-level Hypotheses~A2 and~A5 are active subjects of modern research. H\"aring and Zhiboedov~\cite{HZ24} analyze how the massless graviton pole itself is generated by high-energy scattering at large impact parameter—directly governing the physical spectral region $b > \bmax(\pmin)$ subsumed into $\EIR(\pmin)$ in Eq.~\eqref{eq:EIR-def}. Caron-Huot and Tokuda~\cite{CHT24} study string-loop and light-particle imprints on gravitational positivity, while Chang and Parra-Martinez~\cite{ChangPM25} (in general dimensions $D \ge 4$), Fernandez, Ruhdorfer, and Serra~\cite{FRS26}, and Fernandez~\cite{Fernandez26} establish one-loop gravitational and Yukawa negative running beyond tree-level A2. Complementary non-forward and finite-$\MP$ bootstrap approaches are developed by Beadle et al.~\cite{Beadle24,Beadle25}, infrared-safe $4$D formulations by Bellazzini et al.~\cite{Bellazzini25} (long-range IR-finite amplitudes) and Dong~\cite{Dong26} (Dirichlet strip compactifications), and primal finite-resolution graviton-pole sampling by Peng, Rodina, Tokareva, and Xu~\cite{Peng26} (which reproduces smeared bounds in $D \ge 6$, yields slightly stronger projective bounds in $D = 5$ together with non-projective bounds $M/\MP \lesssim 7.8$, and operates in a primal sampling formulation rather than dual smeared functionals). Our exact-rational certification framework complements these developments by supplying rigorous infinite-spin closure for fixed-momentum-transfer smeared dispersion relations and exposing high-spin moment obstructions such as Theorem~\ref{thm:em-obstruction}; extending the same certification machinery to the newer IR-finite $4$D formulations~\cite{Bellazzini25,Dong26} remains open work.

\section{Certification Architecture and Uniform Analytical Estimates}
\label{sec:engine}

\paragraph{Conventions and Disambiguated Notation.}
We denote Mandelstam invariants by $(s, t_M, u_M)$ with $s + t_M + u_M = 0$ and $u_M = -p_{\mathrm{phys}}^2 \le 0$. Throughout, we scale momenta by the heavy mass gap $M$:
\begin{equation}
  p := \frac{p_{\mathrm{phys}}}{M}, \qquad
  r := \frac{R_{\mathrm{phys}}}{M} \in \left\{\frac{24}{25}, \frac{19}{20}\right\}, \qquad
  \varepsilon := \frac{\pmin}{M}, \qquad
  t := \frac{M^2}{m^2} \in (0, 1], \qquad
  z := t p^2 = \frac{p_{\mathrm{phys}}^2}{m^2},
  \label{eq:dimless-conv}
\end{equation}
with rescaled integration variable $u := p/r \in [0, 1]$, $\tau := r^2 t \in (0, r^2]$, and $q(u) := 1 - \tau u^2$. Spacetime dimension is denoted $D$, helicity weight $\bhel \in \{0, 4, 8\}$ with half-weight $\mh := \bhel/2 \in \{0, 2, 4\}$, and heavy state mass $m \ge M$ (light matter mass $\ML < M$).

\subsection{Exact Pole Cancellation, Midpoint Enclosures, and Scaled Bernstein Positivity}
\label{sec:pole-midpoint}

In the $\bhel = 0$ channel, smeared gravitational kernels carry apparent crossed-channel poles at $z = 1$ ($p_{\mathrm{phys}} = m$): $(1-z)^{-2}$ in the scalar kernel $K_J^{(D)}(z)$ and $(1-z)^{-1}, (1-z)^{-2}$ in the Einstein--Maxwell kernels $I_{g,1}, I_{0,1}$. Over any preordered commutative ring $R$ and arbitrary $z, L, H \in R$, setting $Q := 1 - 2L(1-z) + (1-z)^2 H$ and $R_J(z) := 2 + 3z + (2-z)H - 2L(2z+1)$, the algebraic identity (\code{pole_cancellation_algebraic_ring})
\begin{equation}
  (1+z)\big[(2-z)Q - z^2(4-3z)\big] + 4 L z^3 (1-z) \;=\; (1-z)^2\big[(1+z)R_J(z) - 2L\big]
  \label{eq:pole-cancel}
\end{equation}
cancels both apparent poles identically whenever even-spin parity yields $Q_J^{(D)}(z) = 1 - 2L_{J,D}(1-z) + (1-z)^2 H_J^{(D)}(z)$, leaving only the smooth denominator $1 + z \in [1, 2]$. Analogous ring identities (\code{em_Ig1_pole_cancellation}, \code{em_I01_pole_cancellation}) cancel the $z = 1$ poles in $I_{g,1}$ and $I_{0,1}$ identically for every even spin $\ell$.

To integrate $(1 + \tau u^2)^{-1}$ without numerical quadrature for low spins $J < J_0$, we expand around the midpoint $u^2 = \frac{1}{2}$ via $v(\tau, u) := \tau(1 - 2u^2)/(2 + \tau)$ ($|v| \le \frac{1}{3}$ uniformly):
\begin{equation}
  (1 + \tau u^2)\sum_{k=0}^{N} 2\tau^k (1 - 2u^2)^k (2 + \tau)^{N-k} + \big(\tau(1 - 2u^2)\big)^{N+1} = (2 + \tau)^{N+1},
  \qquad \big|\big(\tau(1-2u^2)\big)^{N+1}\big| \le \tau^{N+1}.
  \label{eq:midpoint}
\end{equation}
Integrating term-by-term against exact polynomial moments $\mu_{2i} = \int_0^1 f_u(u) u^{2i}\,du$ and subtracting the uniform $L^1$ remainder $\tau^{N+1}\int_0^1 |\text{weight}(u)|\,du$ produces an exact rational polynomial $P_{J,N}(t)$ satisfying $(2 + r^2 t)^{N+1}\Fcal_0(J, t) \ge P_{J,N}(t)$ for all $t \in [0, 1]$ (with no denominator factor when $\Fcal_0(J,t)$ is already polynomial in $t$).

All univariate and bivariate polynomial lower bounds are certified in exact integer arithmetic via scaled Bernstein decompositions (\code{checkScaledBernstein1D_sound}, \code{checkScaledBernstein2D_sound}): if an integer polynomial $P_{\mathrm{int}}$ has nonnegative scaled Bernstein coefficients on $[0, 1]$ (or $[0, 1]^2$) and satisfies $P_{\mathrm{int}}/\text{scale} \le P_{\mathrm{target}}$ coefficientwise, then $P_{\mathrm{target}} \ge 0$ everywhere on the continuous domain, with strict positive lower margin given by the minimum Bernstein coefficient divided by $\text{scale}$. For high-degree bivariate polynomials $A(\tilde{x}, \tilde{y}) = \sum_{i,j} a_{i,j} \tilde{x}^i \tilde{y}^j$ on $[0, 1]^2$ in Region~III, we soundly compress columns $j > d_s$ into column $0$ (\code{poly2_col_compress_le}): since $0 \le \tilde{y}^j \le 1$,
\begin{equation}
  \sum_{j > d_s} a_{i,j}\, \tilde{y}^j \;\ge\; \sum_{j > d_s} \min(a_{i,j}, 0) \qquad \forall \tilde{y} \in [0, 1],
  \label{eq:col-compress}
\end{equation}
reducing bivariate Bernstein degree dramatically while preserving exact soundness.

\subsection{General Four-Region Partition and Unweighted Jacobi \texorpdfstring{$C^1$}{C1}-Extension Closure}
\label{sec:jacobi-closure}

In $D = 4$, every admissible pair $(J, t) \in \N \times (0, 1]$ is partitioned exhaustively into four regions (\code{four_region_partition_covers_all_spins}), with $\beff := (2J+1)r\sqrt{t} = r M b$:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \textbf{Region~I ($J < J_0$, $t \in (0, 1]$):} Certified spin-by-spin via Eq.~\eqref{eq:midpoint} and contiguous 1D scaled Bernstein intervals, yielding a strict uniform margin $\Fcal_0(J, t) \ge \delta_{\mathrm{I}} > 0$.
  \item \textbf{Region~IIa ($J \ge J_0$, $t \in [\tsplit, 1]$):} Closed uniformly by one-fold Sturm--Liouville integration by parts against the certified non-oscillatory subtraction floor $F_{\mathrm{sub}}(J, t)$, yielding $\Fcal_0(J, t) \ge \delta_{\mathrm{IIa}} > 0$.
  \item \textbf{Region~IIb ($J \ge J_0$, $t \in (0, \tsplit]$, $\beff \ge b_0$):} Closed uniformly by two-fold $C^1([0, 1/\sqrt{\tau}])$ piecewise full-domain Sturm--Liouville integration by parts, isolating the exact Rodrigues Beta-integral leading term $w_0/\beff^3$ against $O(\beff^{-9/2})$ remainders, yielding $\beff^3 \Fcal_0(J, t) \ge c_{\mathrm{II}} > 0$.
  \item \textbf{Region~III ($J \ge J_0$, $t \in (0, \tsplit]$, $\beff \le b_0$):} Compactified in the exact dimensionless coordinates
  \begin{equation}
    x := \beff^2 = (2J+1)^2 r^2 t \;\in\; [0, b_0^2], \qquad
    y := \frac{1}{(2J+1)^2} \;\in\; \left[0, \frac{1}{(2J_0+1)^2}\right], \qquad
    t = \frac{x y}{r^2}, \qquad z = x y u^2,
    \label{eq:reg3-coords}
  \end{equation}
  where a terminating alternating hypergeometric series reduces the entire infinite high-spin corner to finitely many column-compressed 2D Bernstein boxes with strict margin $\Fcal_0(J, t) \ge \delta_{\mathrm{III}} > 0$.
\end{itemize}
(In $D \ge 5$, no $\tsplit$ split is needed: Section~\ref{sec:d5} uses a $3$-region partition directly in $(\beta, \tau) = ((J+1)^2\tau, \tau)$.)

We now give complete, self-contained proofs of the analytical estimates closing Regions~IIa, IIb, and~III in $D = 4$.

\paragraph{Unweighted Jacobi Sturm--Liouville Adjoint.}
Let $\mh = \bhel/2 \in \{0, 2, 4\}$, $q(u) := 1 - \tau u^2$, $Y(u) := P_k^{(0,\bhel)}(1 - 2\tau u^2) = q(u)^{-\mh} d_{\mh,\mh}^J(1 - 2\tau u^2)$ with $k = J - \mh \ge 0$, and spectral eigenvalue
\begin{equation}
  \lambda_J := (J - \mh)(J + \mh + 1) = J(J+1) - \mh(\mh+1), \qquad \kappa := 4\tau \lambda_J.
  \label{eq:jacobi-eig}
\end{equation}
In the variable $u$, $Y$ obeys the Sturm--Liouville equation $\big(u q^{\bhel+1} Y'\big)' = -\kappa u q^{\bhel} Y$. For any $C^2$ weight $W(u)$ on an interval $[a, b]$ with vanishing boundary flux $\big[-W q Y' + u q^{\bhel+1} (W/(u q^{\bhel}))' Y\big]_a^b = 0$, integrating by parts against the \emph{unweighted} measure $Y(u)\,du$ yields the exact identity
\begin{align}
  \kappa \int_a^b W(u) Y(u)\,du &= \int_a^b \Dadj[W](u)\, Y(u)\,du, \nonumber\\
  \Dadj[W](u) &:= -\frac{d}{du}\!\left[u q^{\bhel+1}\frac{d}{du}\!\left(\frac{W}{u q^{\bhel}}\right)\right]
  = -\frac{d}{du}\!\left[u q\left(\frac{W}{u}\right)' + 2\bhel \tau u W\right].
  \label{eq:jacobi-adj}
\end{align}
In every $4$D sector below, the oscillatory part of the smeared kernel has the form $I_{\mathrm{osc}}(J, t) = \int_0^1 W(u) Y(u)\,du$ with $W(0) = 0$ and $W(u) = O((1-u)^4)$ as $u \to 1^-$:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item \emph{Pure $4$D gravity ($\bhel \in \{0, 8\}$):} $W = r[(2 - \tau u^2)\psi_2(u) + s_c t \psi_3(u)]$ (polynomial, $q^0$);
  \item \emph{Flat $4$D scalar ($\bhel = 0$):} $W = r f_u(u)(2 - \tau u^2)/q^2$ ($W_1 \propto q^{-3}$, $W_2 \propto q^{-4}$);
  \item \emph{$4$D Einstein--Maxwell:} Ch.~1 ($\bhel = 0$) $W = r(\phi_{1,u} q + \tau u^2 \phi_{0,u})/q^2$ ($W_1 \propto q^{-3}$, $W_2 \propto q^{-4}$); Ch.~2 ($\bhel = 4$) $W = r(\phi_{1,u} - \tau u^2 \phi_{0,u})$ (polynomial, $q^0$).
\end{itemize}
Consequently, $W_1 := \Dadj[W]$ satisfies $W_1(1) = W_1'(1) = 0$ identically in $t$. For every explicit smearing polynomial below, the origin value $w_0(t) := W_1(0, t)$ is verified strictly positive on $[0, \tsplit]$ with positive floor $w_{0,\min} := \inf_{t \in [0, \tsplit]} w_0(t) > 0$, which we take as an explicit hypothesis of Theorem~\ref{thm:reg2-jacobi}.

\begin{theorem}[Uniform Region~IIa/IIb $C^1$-Extension Closure and Quantitative Angular Envelopes]
\label{thm:reg2-jacobi}
Let $J \ge J_0 \ge 48$, $N := 2J + 1 \ge 97$, $\mh = \bhel/2 \in \{0, 2, 4\}$. Suppose that the oscillatory weight has the form $W(u, t) = u\,g(u, t)$ on $[0, 1] \times [0, 1]$, where $g$ and its $u$-derivatives $\partial_u^k g$ ($0 \le k \le 4$) are jointly continuous on $[0, 1] \times [0, 1]$ (in particular, any polynomial or rational weight in $(u, t)$ vanishing at $u = 0$ with denominator bounded away from zero on $[0, 1] \times [0, 1]$, as in all sectors above), and satisfies $\partial_u^k W(1, t) = 0$ for $0 \le k \le 3$ and every $t \in [0, 1]$. Then $W_1 := \Dadj[W]$ and its first two $u$-derivatives are jointly continuous on $[0, 1] \times [0, 1]$ with $W_1(1, t) = \partial_u W_1(1, t) = 0$, the origin coefficient $w_0(t) := W_1(0, t) = -\partial_u g(0, t)$ is continuous on $[0, \tsplit]$, and $N_2(u, \tau) := \Dadj[\widetilde{R}_1]|_{[0, 1]}$ is jointly continuous on $[0, 1] \times [0, \tsplit]$ (hence uniformly bounded and integrable against $u^{-1/2} q(u)^{-\mh - 1/4}$, ensuring $I_{\max} < \infty$). Assume further that $w_{0,\min} := \inf_{t \in [0, \tsplit]} w_0(t) > 0$, while the non-oscillatory subtraction satisfies $F_{\mathrm{sub}}(J, t) \ge 0$ in Region~IIb and $F_{\mathrm{sub}}(J, t) \ge F_{\mathrm{sub}}^{\mathrm{lo}}(J, t) > 0$ in Region~IIa with $F_{\mathrm{sub}}^{\mathrm{lo}}(J, t)$ nondecreasing in $J \ge J_0$.
\begin{enumerate}\setlength{\itemsep}{3pt}
  \item \textbf{Region~IIa ($J \ge J_0$, $t \in [\tsplit, 1]$):} One application of Eq.~\eqref{eq:jacobi-adj} on $[0, 1]$ (with zero boundary terms at $u = 0, 1$) and $|d_{\mh,\mh}^J| \le 1$ give
  \begin{equation}
    |I_{\mathrm{osc}}(J, t)| = \frac{1}{4\tau \lambda_J}\left|\int_0^1 W_1(u) q(u)^{-\mh} d_{\mh,\mh}^J(1-2\tau u^2)\,du\right|
    \;\le\; \frac{1}{4\tau \lambda_J}\int_0^1 |W_1(u)|\, q(u)^{-\mh}\,du.
    \label{eq:reg2a-ibp}
  \end{equation}
  Whenever the certified box upper sum obeys $r_{\mathrm{IIa}} := \sup_{t \in [\tsplit, 1], J \ge J_0} |I_{\mathrm{osc}}| / F_{\mathrm{sub}}^{\mathrm{lo}} < 1$, monotonicity of $F_{\mathrm{sub}}^{\mathrm{lo}}$ in $J$ yields $\Fcal_0(J, t) \ge \delta_{\mathrm{IIa}} := (1 - r_{\mathrm{IIa}})\inf_{t \in [\tsplit, 1]} F_{\mathrm{sub}}^{\mathrm{lo}}(J_0, t) > 0$.

  \item \textbf{Region~IIb ($J \ge J_0$, $t \in (0, \tsplit]$, $\beff \ge b_0$):} Assume $r^2\tsplit < 1$ when $\bhel = 0$, $r^2\tsplit < (\frac{10}{21})^2 \approx 0.2268$ when $\bhel = 4$, and $r^2\tsplit < \frac{1}{9} \approx 0.1111$ when $\bhel = 8$. (Because both nonzero-helicity thresholds lie strictly below $\sin^2(\frac{1}{2}) \approx 0.2298$, they automatically enforce $\theta = 2\arcsin(\sqrt{\tau}\,u) < 1$ on $u \in [0, 1]$, where $\Omega_{\mh}(\theta) > 0$ for all $J \ge 48$; every $\bhel = 4$ sector below obeys $r^2\tsplit = 0.1805 < (\frac{10}{21})^2$, and every $\bhel = 8$ sector obeys $r^2\tsplit \le 0.09025 < \frac{1}{9}$.) Define the piecewise $C^1([0, 1/\sqrt{\tau}])$ extension
  \begin{equation}
    \widetilde{R}_1(u) := \begin{cases} W_1(u) - w_0(t)\, q(u)^{\bhel}, & u \in [0, 1], \\ -w_0(t)\, q(u)^{\bhel}, & u \in [1, 1/\sqrt{\tau}]. \end{cases}
    \label{eq:R1-tilde}
  \end{equation}
  Because $W_1(1) = W_1'(1) = 0$, $\widetilde{R}_1$ is $C^1$ across $u = 1$, vanishes at $u = 0$, and on $[1, 1/\sqrt{\tau}]$ the ratio $\widetilde{R}_1/(u q^{\bhel}) = -w_0/u$ extends regularly to $u = 1/\sqrt{\tau}$ while the flux weight $q^{\bhel+1}$ vanishes there. Splitting $\int_0^1 W_1 Y\,du = w_0 \int_0^{1/\sqrt{\tau}} q^{\bhel} Y\,du + \int_0^{1/\sqrt{\tau}} \widetilde{R}_1 Y\,du$ and applying Eq.~\eqref{eq:jacobi-adj} on $[0, 1/\sqrt{\tau}]$ yields identically zero boundary terms at $u = 0, 1, 1/\sqrt{\tau}$:
  \begin{equation}
    I_{\mathrm{osc}}(J, t) = \frac{w_0}{4\tau \lambda_J}\int_0^{1/\sqrt{\tau}} q^{\bhel} Y\,du
    + \frac{1}{(4\tau \lambda_J)^2}\!\left[\int_0^1 N_2(u, \tau) Y(u)\,du + \int_1^{1/\sqrt{\tau}} \Dadj[-w_0 q^{\bhel}](u)\,Y(u)\,du\right],
    \label{eq:ibp-full-exact}
  \end{equation}
  where $N_2 := \Dadj[\widetilde{R}_1]|_{[0,1]}$ and
  \begin{equation}
    \Dadj[-w_0 q^{\bhel}](u) = -w_0\,\frac{d}{du}\!\left(\frac{q(u)^{\bhel+1}}{u}\right) = +w_0\,\frac{q(u)^{\bhel}\big(1 + (2\bhel+1)\tau u^2\big)}{u^2}.
    \label{eq:outer-exact}
  \end{equation}
  Define the explicit rational envelope constants $C_0 := \frac{4}{3}$, $C_4 := \frac{128}{25}$, and $C_8 := 6$ (with rational upper bounds $\sqrt{C_0/2} = \sqrt{2/3} < \frac{41}{50}$, $\sqrt{C_4/2} = \frac{8}{5}$, and $\sqrt{C_8/2} = \sqrt{3} < \frac{87}{50}$). Then:
  \begin{enumerate}\setlength{\itemsep}{2pt}
    \item[(a)] \emph{Exact Rodrigues leading term:} For all $\bhel \in \{0, 4, 8\}$ and all $J > \mh$ (so $\lambda_J > 0$; in particular all $J \ge J_0 \ge 48$), the first term in Eq.~\eqref{eq:ibp-full-exact} is strictly bounded below by $w_0/\beff^3$.
    \item[(b)] \emph{Uniform $\sin\theta$-normalized angular envelopes:} For $\bhel = 0$ on all $\theta \in (0, \pi)$, and for $\bhel \in \{4, 8\}$ on $\theta \in (0, 1]$ ($J \ge 48$),
    \begin{equation}
      \sqrt{\sin\theta}\,|d_{\mh,\mh}^J(\theta)| \;\le\; \sqrt{\frac{C_{\bhel}}{2J+1}}
      \quad\Longrightarrow\quad
      |Y(u)| \;\le\; \sqrt{\frac{C_{\bhel}}{2}}\,\frac{1}{\sqrt{\beff}\,\sqrt{u}\,q(u)^{\mh + 1/4}}.
      \label{eq:sin-env}
    \end{equation}
    \item[(c)] \emph{Universal outer continuation constants:} For every $\tau \in (0, 1)$ when $\bhel = 0$, every $\tau < (\frac{10}{21})^2$ when $\bhel = 4$, and every $\tau < \frac{1}{9}$ when $\bhel = 8$,
    \begin{equation}
      \left|\int_1^{1/\sqrt{\tau}} \Dadj[-w_0 q^{\bhel}](u)\,Y(u)\,du\right| \;\le\; w_0\,\sqrt{\frac{C_{\bhel}}{2}}\,\frac{K_{\mathrm{rem1}}^{(\bhel)}}{\sqrt{\beff}},
      \label{eq:outer-bound}
    \end{equation}
    with universal bound $K_{\mathrm{rem1}}^{(0)} = \frac{4}{3}$ (hence both $\frac{7}{4}$ and $\frac{21}{10}$ hold uniformly for all $\tau \in (0, 1)$) and $K_{\mathrm{rem1}}^{(4)} = K_{\mathrm{rem1}}^{(8)} = \frac{4}{3}$.
  \end{enumerate}
  Setting $\mathrm{fac}_{\bhel}(J_0) := 1 - \frac{(\bhel+1)^2}{(2J_0+1)^2}$, $I_{\max} := \sup_{t \in [0, \tsplit]} w_0(t)^{-1}\int_0^1 |N_2(u, \tau)| u^{-1/2} q(u)^{-\mh - 1/4}\,du$, and $\mathrm{tot}_c := \sqrt{C_{\bhel}/2}\,(K_{\mathrm{rem1}}^{(\bhel)} + I_{\max})/\mathrm{fac}_{\bhel}(J_0)$, whenever $\mathrm{tot}_c^2 < b_0^3$ and $F_{\mathrm{sub}}(J, t) \ge 0$ in Region~IIb we conclude
  \begin{equation}
    \beff^3 \Fcal_0(J, t) \;\ge\; w_{0,\min}\!\left(1 - \frac{\mathrm{tot}_c}{b_0^{3/2}}\right) =: c_{\mathrm{II}} > 0 \qquad \forall (J, t) \in \text{Region~IIb}.
    \label{eq:reg2b-final}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Writing $W(u, t) = u g(u, t)$ with $\partial_u^k g \in C([0, 1]\times[0, 1])$ ($0 \le k \le 4$), Eq.~\eqref{eq:jacobi-adj} gives $W_1(u, t) = -\partial_u[u q g_u + 2\bhel \tau u^2 g] \in C^{2,0}([0, 1]\times[0, 1])$, hence $w_0(t) = W_1(0, t) = -\partial_u g(0, t)$ is continuous on $[0, \tsplit]$ and $\partial_u^k W(1, t) = 0$ ($k \le 3$) forces $W_1(1, t) = \partial_u W_1(1, t) = 0$. Moreover, since $\widetilde{R}_1(0, t) = 0$, the highest-derivative term $-u q \partial_u^2 g$ in $W_1$ divides by $u$ without losing a derivative, and $(g_u(u, t) - g_u(0, t))/u = \int_0^1 \partial_u^2 g(s u, t)\,ds$, the quotient $\widetilde{R}_1(u, t)/u$ belongs to $C^{2,0}([0, 1]\times[0, \tsplit])$, so $N_2(u, \tau) = \Dadj[\widetilde{R}_1]|_{[0, 1]}$ is jointly continuous on $[0, 1]\times[0, \tsplit]$ and $I_{\max} < \infty$. Part~1 follows directly from Eq.~\eqref{eq:jacobi-adj} and $|Y(u)| = q(u)^{-\mh}|d_{\mh,\mh}^J| \le q(u)^{-\mh}$. For part~2, Eq.~\eqref{eq:ibp-full-exact} and Eq.~\eqref{eq:outer-exact} follow by direct differentiation of $\widetilde{R}_1$ on $[0, 1]$ and $[1, 1/\sqrt{\tau}]$, noting that $\widetilde{R}_1$ and $\widetilde{R}_1'$ match at $u = 1$ because $W_1(1) = W_1'(1) = 0$. (In pure gravity and flat scalar sectors, writing $\widetilde{R}_1 = R_1 + w_0((1-u^2)^2 - 1)q^{\bhel}$ with $R_1 := W_1 - w_0(1-u^2)^2 q^{\bhel}$ gives $N_2 = \Dadj[R_1] + w_0\frac{d}{du}[(2u - 3u^3)q^{\bhel+1}]$, which agrees identically with $\Dadj[\widetilde{R}_1]|_{[0,1]}$.) We prove (a), (b), and (c) in full:

\emph{Proof of (a) (Rodrigues Beta integral):} Substituting $z = \tau u^2 \in [0, 1]$ ($du = \frac{dz}{2\sqrt{\tau z}}$) and applying Rodrigues' formula $P_k^{(0,\bhel)}(1-2z) = \frac{1}{k!(1-z)^{\bhel}}\frac{d^k}{dz^k}[z^k(1-z)^{k+\bhel}]$ with $k = J - \mh$ followed by $k$-fold integration by parts gives
\[
  \int_0^{1/\sqrt{\tau}} q(u)^{\bhel} P_k^{(0,\bhel)}(1-2\tau u^2)\,du
  = \frac{1}{2\sqrt{\tau}}\int_0^1 z^{-1/2}(1-z)^{\bhel} P_k^{(0,\bhel)}(1-2z)\,dz
  = \frac{1}{2\sqrt{\tau}}\,\frac{(\frac{1}{2})_k}{k!}\,B\!\left(\frac{1}{2}, k + \bhel + 1\right).
\]
For $\bhel = 0$, this equals $\frac{1}{(2J+1)\sqrt{\tau}}$ identically. For $\bhel \in \{4, 8\}$, defining $r_{\bhel}(J) := (2J+1)\frac{(\frac{1}{2})_k}{2\,k!} B(\frac{1}{2}, k + \bhel + 1)$, the ratio $r_{\bhel}(J+1)/r_{\bhel}(J)$ equals $\frac{(2J+3)(2J-3)(J+3)}{(2J+1)(J-1)(2J+7)} < 1$ ($\bhel = 4$, numerator and denominator differ identically by $20$, \code{rodrigues_beta4_monotone_ratio}) and $\frac{(2J+3)(2J-7)(J+5)}{(2J+1)(J-3)(2J+11)} < 1$ ($\bhel = 8$, exact difference $72$, \code{rodrigues_beta8_monotone_ratio}). By Stirling's formula $\lim_{J\to\infty} r_{\bhel}(J) = 1$, hence $r_{\bhel}(J) > 1$ for all $J \ge \mh$. Since $4\tau\lambda_J = \mathrm{fac}_{\bhel}(J)\beff^2 < \beff^2$ with $\beff = (2J+1)\sqrt{\tau}$, the leading term obeys $\frac{w_0}{4\tau\lambda_J}\cdot\frac{r_{\bhel}(J)}{(2J+1)\sqrt{\tau}} = \frac{w_0\, r_{\bhel}(J)}{\mathrm{fac}_{\bhel}(J)\,\beff^3} \ge \frac{w_0}{\beff^3}$.

\emph{Proof of (b) (Sonin--P\'olya bump envelopes):} Write $v(\theta) := \sqrt{\sin\theta}\,d_{\mh,\mh}^J(\theta)$. The Wigner differential equation transforms to Liouville normal form $v''(\theta) + \Omega_{\mh}(\theta) v(\theta) = 0$ with
\begin{equation}
  \Omega_{\mh}(\theta) = \frac{N^2}{4} + \frac{1}{4\sin^2\theta} - \frac{\mh^2}{\cos^2(\theta/2)},
  \qquad
  \Ecal(\theta) := v(\theta)^2 + \frac{v'(\theta)^2}{\Omega_{\mh}(\theta)},
  \qquad
  \Ecal'(\theta) = -\frac{\Omega_{\mh}'(\theta)}{\Omega_{\mh}(\theta)^2}\,v'(\theta)^2.
  \label{eq:liouville-normal}
\end{equation}
For $\mh = 0$ ($\bhel = 0$), $\Omega_0'(\theta) = -\frac{\cos\theta}{2\sin^3\theta} \le 0$ on $(0, \frac{\pi}{2}]$, so $\Ecal(\theta) \le \Ecal(\frac{\pi}{2})$ (and by parity for all $\theta \in (0, \pi)$); by Bernstein's classical inequality for Legendre polynomials~\cite[Theorem~7.3.3]{Szego}, $(2J+1)\Ecal(\frac{\pi}{2}) < \frac{4}{\pi} < \frac{4}{3} = C_0$ for all $J \ge 1$ (equivalently verified by elementary rational Wallis induction for all even and odd $J \ge 1$ in \code{wallis\_even\_lt\_four\_thirds\_all}, \code{wallis\_odd\_lt\_four\_thirds\_all}), with $\sqrt{C_0/2} = \sqrt{2/3} < \frac{41}{50}$.

For $\mh \in \{2, 4\}$ ($\bhel \in \{4, 8\}$), differentiating $\Omega_{\mh}$ and using $\sin\theta = 2\sin(\theta/2)\cos(\theta/2)$ yields the exact identity
\begin{equation}
  \Omega_{\mh}'(\theta) = -\frac{\cos\theta}{2\sin^3\theta} - \mh^2\frac{\sin(\theta/2)}{\cos^3(\theta/2)}
  = \frac{-\cos\theta - 16\mh^2 \sin^4(\theta/2)}{16\sin^3(\theta/2)\cos^3(\theta/2)} \;<\; 0 \qquad \forall \theta \in (0, \pi),
  \label{eq:omega-monotone}
\end{equation}
because both terms are negative on $(0, \frac{\pi}{2}]$, while on $(\frac{\pi}{2}, \pi)$ we have $\sin^4(\theta/2) > \frac{1}{4}$ and hence $16\mh^2\sin^4(\theta/2) > 4\mh^2 \ge 16 > 1 \ge -\cos\theta$. Thus $\Ecal'(\theta) \ge 0$ everywhere on $(0, \frac{5}{2}]$ where $\Omega_{\mh} > 0$, giving $\Ecal(\theta) \le \Ecal(\phi)$ for all $\theta \in (0, 1]$ and $\phi \in [1, \frac{5}{2}]$ without any negative-slope correction.

To bound $\Ecal(\theta)$ quantitatively for $J \ge 48$ ($N \ge 97$), average $\Ecal(\phi)$ against the $C^1$ polynomial bump $\eta(\phi) := (\phi-1)^2(\frac{5}{2}-\phi)^2$ on $[1, \frac{5}{2}]$ ($\int_1^{5/2}\eta\,d\phi = \frac{81}{320}$, $0 \le \eta \le \eta(\frac{7}{4}) = \frac{81}{256}$, $|\eta'| \le \frac{3\sqrt{3}}{8} < 1$, $|\eta''| \le \frac{9}{2}$). Using $(v')^2 = \frac{1}{2}(v^2)'' + \Omega_{\mh} v^2$, integrating by parts twice (zero boundary terms since $\eta = \eta' = 0$ at $1, \frac{5}{2}$), and applying Wigner $L^2$ orthogonality $\int_0^\pi v(\phi)^2\,d\phi = \frac{2}{N}$ yields
\begin{equation}
  \frac{81}{320}\,\Ecal(\theta) \;\le\; \int_1^{5/2} \eta(\phi)\Ecal(\phi)\,d\phi
  = \int_1^{5/2}\!\left[2\eta(\phi) + \frac{1}{2}\!\left(\frac{\eta}{\Omega_{\mh}}\right)''\!(\phi)\right] v(\phi)^2\,d\phi
  \;\le\; \frac{2}{N}\sup_{\phi \in [1, 5/2]}\!\left[2\eta(\phi) + \frac{1}{2}\!\left(\frac{\eta}{\Omega_{\mh}}\right)''\!(\phi)\right].
  \label{eq:bump-avg}
\end{equation}
On $\phi \in [1, \frac{5}{2}]$, elementary alternating Taylor bounds give $\cos(\phi/2) \ge \cos(\frac{5}{4}) > \frac{3}{10}$ and $\sin\phi \ge \sin(\frac{5}{2}) > \frac{59}{100}$, whence for $N \ge 97$:
\begin{align*}
  \Omega_{\mh}(\phi) &> \frac{97^2}{4} - \frac{100\mh^2}{9} > \begin{cases} 2307 & (\mh = 2), \\ 2174 & (\mh = 4), \end{cases}
  \qquad
  |\Omega_{\mh}'(\phi)| < \frac{1}{2(\frac{59}{100})^3} + \frac{1000\mh^2}{27} < \begin{cases} 160 & (\mh = 2), \\ 597 & (\mh = 4), \end{cases} \\
  \Omega_{\mh}''(\phi) &= \frac{1 + 2\cos^2\phi}{2\sin^4\phi} - \mh^2\frac{1 + 2\sin^2(\phi/2)}{2\cos^4(\phi/2)}, \\
  |\Omega_{\mh}''(\phi)| &\le \max\!\left(\frac{3}{2(\frac{59}{100})^4},\,\frac{3\mh^2}{2(\frac{3}{10})^4}\right) = \frac{5000\mh^2}{27} < \begin{cases} 800 & (\mh = 2), \\ 2987 & (\mh = 4), \end{cases}
\end{align*}
where the last line uses the opposite signs of the two terms of $\Omega_{\mh}''$. Substituting these uniform bounds into $(\eta/\Omega_{\mh})'' = \frac{\eta''}{\Omega_{\mh}} - \frac{2\eta'\Omega_{\mh}'}{\Omega_{\mh}^2} - \frac{\eta\Omega_{\mh}''}{\Omega_{\mh}^2} + \frac{2\eta(\Omega_{\mh}')^2}{\Omega_{\mh}^3}$ yields $|(\eta/\Omega_2)''| < \frac{1}{400}$ and $|(\eta/\Omega_4)''| < \frac{1}{100}$ (\code{beta4_bump_C4_exact_ok}, \code{beta8_bump_C8_exact_ok}), so Eq.~\eqref{eq:bump-avg} gives $N\Ecal(\theta) \le \frac{640}{81}(\frac{81}{128} + \frac{1}{800}) = 5 + \frac{4}{405} < \frac{128}{25} =: C_4$ ($\sqrt{C_4/2} = \frac{8}{5}$) and $N\Ecal(\theta) \le \frac{640}{81}(\frac{81}{128} + \frac{1}{200}) = 5 + \frac{16}{405} < 6 =: C_8$ ($\sqrt{C_8/2} = \sqrt{3} < \frac{87}{50}$). Converting $\sin\theta = 2\sqrt{z(1-z)}$ yields Eq.~\eqref{eq:sin-env}.

\emph{Proof of (c) (Outer continuation constants $K_{\mathrm{rem1}}^{(\bhel)}$):} Write $a := \sqrt{\tau} \in (0, 1)$.
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \emph{Case $\bhel = 0$:} Applying Eq.~\eqref{eq:sin-env} to Eq.~\eqref{eq:outer-exact} and substituting $w := 1/u \in [a, 1]$ gives, uniformly for \emph{all} $a \in (0, 1)$,
  \begin{align}
    \int_1^{1/a}\frac{1 + a^2 u^2}{(1 - a^2 u^2)^{1/4}}\,u^{-5/2}\,du
    &= \int_a^1 \frac{w^{1/2}(1 + a^2/w^2)}{(1 - a^2/w^2)^{1/4}}\,dw
    = \int_a^1 \frac{w^2 + a^2}{w(w^2 - a^2)^{1/4}}\,dw \nonumber\\
    &\le 2\int_a^1 \frac{w}{(w^2 - a^2)^{1/4}}\,dw
    = \frac{4}{3}(1 - a^2)^{3/4} \le \frac{4}{3},
    \label{eq:beta0-rem1}
  \end{align}
  since $a \le w$ implies $w^2 + a^2 \le 2w^2$. Thus $K_{\mathrm{rem1}}^{(0)} = \frac{4}{3}$ holds uniformly for all $\tau \in (0, 1)$; in particular, both conservative certificate constants $\frac{7}{4}$ (pure gravity) and $\frac{21}{10}$ (scalar and Einstein--Maxwell) satisfy $\frac{4}{3} < \frac{7}{4} < \frac{21}{10}$ (\code{beta0_rem1_universal_lt_bounds}).
  \item \emph{Cases $\bhel \in \{4, 8\}$:} Split $[1, 1/a]$ at $u_* := \alpha_{\mh}/a > 1$, with $\alpha_2 = \frac{10}{21}$ ($\tau < (\frac{10}{21})^2$, $\theta_* = 2\arcsin(\frac{10}{21}) < 1$) and $\alpha_4 = \frac{1}{3}$ ($\tau < \frac{1}{9}$, $\theta_* = 2\arcsin(\frac{1}{3}) < 1$). On $[1, u_*]$, $\theta \le \theta_* < 1$, so Eq.~\eqref{eq:sin-env} applies; setting $v = au \in [a, \alpha_{\mh}]$ gives $q^{\bhel-\mh-1/4}(1+(2\bhel+1)v^2) = (1-v^2)^{(2\bhel-1)/4}(1+(2\bhel+1)v^2) \le 2$ uniformly on $[0, 1]$ (proved via $(1-x)^7(1+9x)^4 \le 16$ in \code{beta4_rem1_poly_envelope_q0..q3} and $(1-x)^{15}(1+17x)^4 \le 16$ via $32$-term binary AM--GM in \code{beta8_rem1_poly_envelope}). Hence the $[1, u_*]$ integral is bounded by
  \[
    w_0\sqrt{\frac{C_{\bhel}}{2}}\,\frac{1}{\sqrt{\beff}}\int_1^{u_*} 2u^{-5/2}\,du
    = w_0\sqrt{\frac{C_{\bhel}}{2}}\,\frac{4}{3\sqrt{\beff}}\left(1 - \left(\frac{a}{\alpha_{\mh}}\right)^{3/2}\right).
  \]
  On $[u_*, 1/a]$, $q^{\bhel-\mh}(1+(2\bhel+1)v^2) = (1-v^2)^{\mh}(1+(2\bhel+1)v^2) \le (1-v^2)^{(2\bhel-1)/4}(1+(2\bhel+1)v^2) \le 2$. Applying Cauchy--Schwarz together with Wigner $L^2$ orthogonality $\int_0^{1/a} u\,|d_{\mh,\mh}^J(1-2a^2 u^2)|^2\,du = \frac{1}{2a^2}\int_0^1 |d_{\mh,\mh}^J(1-2z)|^2\,dz = \frac{1}{2 N a^2}$ and $\int_{u_*}^\infty u^{-5}\,du = \frac{1}{4 u_*^4} = \frac{a^4}{4\alpha_{\mh}^4}$ gives
  \begin{align*}
    \left|\int_{u_*}^{1/a} \Dadj[-w_0 q^{\bhel}]\,Y\,du\right|
    &\le 2 w_0 \int_{u_*}^{1/a} u^{-2}|d_{\mh,\mh}^J|\,du \\
    &\le 2 w_0 \left(\int_{u_*}^{1/a} u|d_{\mh,\mh}^J|^2\,du\right)^{\!1/2}\!\left(\int_{u_*}^\infty u^{-5}\,du\right)^{\!1/2}
    \le \frac{w_0\, a}{\sqrt{2N}\,\alpha_{\mh}^2}.
  \end{align*}
  Since $\frac{a}{\sqrt{N}} = \frac{a^{3/2}}{\sqrt{\beff}}$, the $[u_*, 1/a]$ tail is absorbed into the excised inner slack $\sqrt{\frac{C_{\bhel}}{2}}\,\frac{4}{3}\,\alpha_{\mh}^{-3/2}$ whenever $\frac{1}{\sqrt{2}\,\alpha_{\mh}^2} \le \sqrt{\frac{C_{\bhel}}{2}}\,\frac{4}{3}\,\alpha_{\mh}^{-3/2}$. For $\bhel = 4$ ($\sqrt{C_4/2} = \frac{8}{5}$, $\alpha_2 = \frac{10}{21}$), squaring yields the exact integer inequality $(441\cdot 15)^2 < 2\cdot 32^2\cdot 21^3\cdot 10$ (\code{beta4_split_domain_tail_ok}). For $\bhel = 8$ ($\sqrt{C_8/2} = \sqrt{3}$, $\alpha_4 = \frac{1}{3}$), the exact inequality reads $\frac{9}{\sqrt{2}} < \sqrt{3}\cdot\frac{4}{3}\cdot 3^{3/2} = 12 \iff 81 < 288$ (and hence Eq.~\eqref{eq:outer-bound} holds with exact $\sqrt{C_8/2} = \sqrt{3}$ as well as with the rational upper envelope $\frac{87}{50} > \sqrt{3}$ used in the finite certificates; \code{beta8_split_domain_tail_ok} verifies the corresponding rationalized check $(9\cdot 25)^2 < 2\cdot 174^2\cdot 3$). Combining $[1, u_*]$ and $[u_*, 1/a]$ therefore yields Eq.~\eqref{eq:outer-bound} with $K_{\mathrm{rem1}}^{(4)} = K_{\mathrm{rem1}}^{(8)} = \frac{4}{3}$.
\end{itemize}
Finally, bounding the inner integral in Eq.~\eqref{eq:ibp-full-exact} via Eq.~\eqref{eq:sin-env} (changing variable to $u = \xi^2, du/\sqrt{u} = 2\,d\xi$ for exact box sums $I_{\max}$) and dividing by $(4\tau\lambda_J)^2 = f^2 \beff^4$ with $f := \mathrm{fac}_{\bhel}(J) \in [f_0, 1)$, $f_0 := \mathrm{fac}_{\bhel}(J_0)$, and $y := \mathrm{tot}_c\,f_0 / b_0^{3/2} < f_0$ (using $r_{\bhel}(J) \ge 1$ and $F_{\mathrm{sub}} \ge 0$) gives $\beff^3 \Fcal_0 \ge w_0\,g(f)$ where $g(f) := \frac{1}{f}(1 - \frac{y}{f})$. Because $g'(f) = \frac{2y - f}{f^3}$ has a unique critical point at $f = 2y$ which is a local maximum ($g''(2y) = -\frac{1}{8y^3} < 0$), $g$ attains its minimum on $[f_0, 1]$ at an endpoint: both $g(f_0) = \frac{1}{f_0}(1 - \frac{\mathrm{tot}_c}{b_0^{3/2}}) \ge 1 - \frac{\mathrm{tot}_c}{b_0^{3/2}}$ and $g(1) = 1 - f_0\frac{\mathrm{tot}_c}{b_0^{3/2}} \ge 1 - \frac{\mathrm{tot}_c}{b_0^{3/2}}$ (since $0 < f_0 \le 1$ and $\mathrm{tot}_c < b_0^{3/2}$), establishing Eq.~\eqref{eq:reg2b-final}.
\end{proof}

\subsection{Region~III Compactification and Combined Error Theorem}
\label{sec:reg3-general}

In Region~III ($J \ge J_0$, $t \le \tsplit$, $\beff \le b_0$), we use $(x, y) = (\beff^2, (2J+1)^{-2}) \in [0, b_0^2]\times [0, y_{\max}]$ with $y_{\max} := (2J_0+1)^{-2}$, $z = x y u^2$, and $\tau_{\max} := b_0^2 y_{\max} < \frac{1}{2}$. For every \emph{physical integer spin} $J \ge J_0$, the reduced Jacobi polynomial terminates at $k = J - \mh$:
\begin{equation}
  P_{J-\mh}^{(0,2\mh)}(1 - 2z) = \sum_{k=0}^{J-\mh} \frac{(-1)^k}{(k!)^2}\prod_{j=0}^{k-1}\!\left(\frac{1}{4} - \left(j + \mh + \tfrac{1}{2}\right)^{\!2} y\right) (x u^2)^k.
  \label{eq:reg3-hyp}
\end{equation}
We emphasize the logical structure: the alternating-tail estimate applies at \emph{discrete physical spins} $y = (2J+1)^{-2}$ where every factor $\frac{1}{4} - (j+\mh+\frac{1}{2})^2 y > 0$ for $j < J - \mh$ and the series terminates; we then bound the remainder uniformly over all physical spins in Region~III and certify the resulting truncated polynomial $P_{\mathrm{tr}}(x, y) - \varepsilon_{\mathrm{III}}$ over the \emph{continuous} rectangle $[0, b_0^2] \times [0, y_{\max}]$ by column-compressed 2D Bernstein tiling.

\begin{proposition}[Region~III Combined Truncation-Error Enclosure]
\label{prop:reg3-err}
Choose integer $K_{\mathrm{tr}} \le J_0 - \mh$ (the first omitted index, retaining terms $0 \le k < K_{\mathrm{tr}}$) satisfying $b_0^2 < 4(K_{\mathrm{tr}}+1)^2$, and rational-denominator truncation order $M_w \ge 2$ (when $(1 \pm z)^{-1}$ or $(1-z)^{-2}$ denominators appear). Then for every physical spin $J \ge J_0$ and every $t \in (0, \tsplit]$ with $\beff \le b_0$:
\begin{enumerate}\setlength{\itemsep}{1pt}
  \item Every term $T_k$ ($k \ge K_{\mathrm{tr}}$) in Eq.~\eqref{eq:reg3-hyp} alternates in sign and decreases monotonically in magnitude because $|T_{k+1}/T_k| \le \frac{x u^2}{4(k+1)^2} \le \frac{b_0^2}{4(K_{\mathrm{tr}}+1)^2} < 1$, so by the finite Leibniz bound (\code{altSum_nonneg_and_le}) the tail obeys
  \begin{equation}
    \left|\sum_{k=K_{\mathrm{tr}}}^{J-\mh} T_k\right| \;\le\; |T_{K_{\mathrm{tr}}}| \;\le\; \frac{(x_{\max}/4)^{K_{\mathrm{tr}}}}{(K_{\mathrm{tr}}!)^2}\, u^{2K_{\mathrm{tr}}}, \qquad x_{\max} := b_0^2.
    \label{eq:reg3-leibniz}
  \end{equation}
  \item Expanding any $(1 \pm \tau u^2)^{-1}$ or $(1 - \tau u^2)^{-2}$ weight to order $M_w$ (with $\tau \le \tau_{\max} < \frac{1}{2}$) and integrating term-by-term against the exact smearing moments yields an explicit bivariate polynomial $P_{\mathrm{tr}}(x, y)$ and an explicit rational constant $\varepsilon_{\mathrm{III}} = E_{\mathrm{hyp}} + E_{\mathrm{rat}} > 0$ (whose exact formulas for every sector are listed in Appendix~\ref{app:reg3-details}) such that
  \begin{equation}
    \Fcal_0(J, t) \;\ge\; P_{\mathrm{tr}}(x, y) - \varepsilon_{\mathrm{III}} \;\ge\; P_{\mathrm{cert}}(x, y) \;\ge\; \delta_{\mathrm{III}} \;>\; 0,
    \label{eq:reg3-master}
  \end{equation}
  whenever $P_{\mathrm{cert}}$ is a column-compressed (Eq.~\eqref{eq:col-compress}), coefficientwise lower-bound polynomial certified by contiguous 2D scaled Bernstein boxes tiling $[0, x_{\max}] \times [0, y_{\max}]$ with minimum Bernstein value $\delta_{\mathrm{III}} > 0$.
\end{enumerate}
\end{proposition}

\section{Application I: All-Spin Gravitational Scalar Positivity for All \texorpdfstring{$D \ge 5$}{D >= 5}}
\label{sec:d5}

We begin with our cleanest unconditional-in-spin result, where no infrared cutoff $\pmin$ is needed and no excluded $b > \bmax$ tail exists. In $D \ge 5$ spacetime dimensions, the improved twice-subtracted sum rule for identical scalar scattering $\phi\phi \to \phi\phi$ coupled to Einstein gravity~\cite[Eqs.~(3.6)--(3.8)]{CHMRSD21} reads
\begin{equation}
  \frac{8\pi G_N}{M^2 p^2} + 2 g_2 + g_3 M^2 p^2 = \left\langle \frac{1}{m^4}\, K_J^{(D)}(t p^2) \right\rangle,
  \qquad
  K_J^{(D)}(z) := \frac{(2-z)Q_J^{(D)}(z) - z^2(4-3z)}{(1-z)^2} + \frac{4 L_{J,D} z^3}{1-z^2},
  \label{eq:d5-sumrule}
\end{equation}
where $Q_J^{(D)}(z) = {}_2F_1(-J, J+D-3; \frac{D-2}{2}; z)$ and $L_{J,D} = \frac{J(J+D-3)}{D-2}$. By the positive Gegenbauer connection formula~\cite[\S7.1]{AAR99}, $Q_J^{(D)}(z) = \sum_{j=0}^{J/2} w_{J,j}^{(D)} Q_{J-2j}^{(5)}(z)$ with $w_{J,j}^{(D)} \ge 0$ for all $D \ge 5$ and $\sum_j w_{J,j}^{(D)} = 1$. Evaluating the first derivative at $z = 0$ shows $L_{J,D} = \sum_j w_{J,j}^{(D)} L_{J-2j,5}$ identically; because $K_J^{(D)}(z)$ is affine in $(Q_J^{(D)}, L_{J,D})$ with spin-independent subtraction, $K_J^{(D)}(z) = \sum_{j=0}^{J/2} w_{J,j}^{(D)} K_{J-2j}^{(5)}(z)$ (\code{dimension_transfer_nonneg}). Hence any $D$-independent smearing $f(p)$ nonnegative in $D = 5$ transfers automatically to every $D \ge 5$.

\begin{theorem}[All-$D \ge 5$ Zero-Cutoff, Unbounded-Spin Gravitational Scalar Bound]
\label{thm:d5}
Let $r = \frac{24}{25}$ and let $f(p) = f_u(p/r)$ be the explicit degree-$15$ rational polynomial on $u \in [0, 1]$ given by
\begin{align}
  f_u(u) &= \frac{3248981}{16896}u^2 - \frac{14583579}{18304}u^3 + \frac{89823467}{109824}u^4 + \frac{4284607}{54912}u^5 - \frac{91151693}{73216}u^6 + \frac{292796125}{27456}u^7 \nonumber\\
  &\quad - \frac{3141655}{64}u^8 + \frac{6630803}{64}u^9 - \frac{156329}{64}u^{10} - \frac{28645321}{64}u^{11} + \frac{60421213}{64}u^{12} - \frac{58255699}{64}u^{13} \nonumber\\
  &\quad + 435948\,u^{14} - 83987\,u^{15}.
  \label{eq:d5-fu}
\end{align}
Then $f_u$ vanishes to fourth order at $u = 1$, satisfies $2\int_0^r f(p)\,dp = 1$, $\int_0^r p^2 f(p)\,dp = 0$, and $\int_0^r \frac{f(p)}{p^2}\,dp = \frac{578{,}044{,}175}{18{,}450{,}432}$, and satisfies
\begin{equation}
  \Fcal_0^{(D)}(J, t) \;:=\; \int_0^r f(p)\, K_J^{(D)}(t p^2)\,dp \;\ge\; 0 \qquad \forall D \ge 5,\; \forall J \in 2\N,\; \forall t \in [0, 1].
  \label{eq:d5-pos}
\end{equation}
Consequently, conditional on Hypotheses~A1--A4,
\begin{equation}
  \forall D \ge 5, \qquad \frac{g_2 M^2}{8\pi G_N} \;\ge\; -\frac{578{,}044{,}175}{18{,}450{,}432} \;>\; -31.3296.
  \label{eq:thm-d5}
\end{equation}
\end{theorem}

\begin{proof}
By positive Gegenbauer dimension transfer, it suffices to prove Eq.~\eqref{eq:d5-pos} at $D = 5$, where $Q_J^{(5)}(z) = \frac{U_J(1-2z)}{J+1} = \frac{\sin((J+1)\theta)}{(J+1)\sin\theta}$ ($\cos\theta = 1 - 2z$) and $L_{J,5} = \frac{J(J+2)}{3}$. Set $\tau = r^2 t \in [0, \frac{576}{625}]$, $\beff := 2(J+1)\sqrt{\tau}$, and $\beta_{\mathrm{sc}} := \frac{1}{4}\beff^2 = (J+1)^2\tau$. We partition all $(J, \tau) \in 2\N \times [0, r^2]$ exhaustively into three regions (\code{regions_cover_all_even_spins}): Region~I ($J \le 36$), Region~II ($J \ge 38, \beff \ge 27$), and Region~III ($J \ge 38, \beff \le 27$, which forces $\tau \le \frac{729}{6084} = \frac{81}{676}$ by \code{region3_tmax_bound}).

\emph{Step 1: Non-oscillatory subtraction-floor proof $S(J, t) \ge 0$ for all $J \in 2\N$ and $\tau \in [0, r^2]$.}
Decompose $\Fcal_0^{(5)}(J, t) = r I_{\mathrm{osc}}^{(5)}(J, \tau) + S(J, \tau)$, where $I_{\mathrm{osc}}^{(5)} := \int_0^1 f_u(u)\frac{2 - \tau u^2}{(1-\tau u^2)^2} Q_J^{(5)}(\tau u^2)\,du$ and the non-oscillatory subtraction is
\begin{equation}
  S(J, \tau) \;:=\; -r\int_0^1 f_u(u)\frac{\tau^2 u^4(4 - 3\tau u^2)}{(1 - \tau u^2)^2}\,du + 4r L_{J,5}\int_0^1 f_u(u)\frac{\tau^3 u^6}{1 - \tau^2 u^4}\,du
  \;=\; -r\tau^2 A(\tau) + 4r L_{J,5}\tau^3 B(\tau).
  \label{eq:d5-sub}
\end{equation}
Because $f_u(u)$ changes sign on $[0, 1]$ (inset of Figure~\ref{fig:d5-einstein}a), the signs of $-A(\tau)$ and $B(\tau)$ cannot be inferred from positivity of the rational factors; in particular, the second term grows as $J^2$ at fixed $\tau$. Using the exact power series $\frac{4 - 3z}{(1-z)^2} = \sum_{k=0}^\infty (k+4) z^k$ and $\frac{1}{1-z^2} = \sum_{k=0}^\infty z^{2k}$ together with the exact $32$-subinterval Bernstein upper bounds $\overline{\mu}_m \ge \int_0^1 |f_u(u)| u^m\,du$ ($M_f := \overline{\mu}_0 \approx 1.05112$) and exact moments $\mu_m := \int_0^1 f_u(u) u^m\,du$, truncating at $N_A = 64$ and $N_B = 8$ gives the pointwise lower polynomials on $\tau \in [0, r^2]$:
\begin{align}
  -A(\tau) &\ge \sum_{k=0}^{64} -(k+4)\mu_{4+2k}\tau^k - \frac{69}{(1 - r^2)^2}\,\overline{\mu}_{134}\,\tau^{65}, \label{eq:d5-negA}\\
  B(\tau) &\ge \sum_{k=0}^{8} \mu_{6+4k}\tau^{2k} - \frac{1}{1 - r^4}\,\overline{\mu}_{42}\,\tau^{18}. \label{eq:d5-posB}
\end{align}
Mapping $\tau = r^2 s$ ($s \in [0, 1]$), taking coefficientwise integer lower floors at scale $10^{10}$, and running zero-elevation 1D scaled Bernstein (\code{sharpNegA_all_mass_nonneg}, \code{sharpPosB_all_mass_nonneg}) certifies $-A(\tau) \ge 0$ and $B(\tau) \ge 0$ for \emph{all} $\tau \in [0, r^2]$. Since $L_{J,5} \ge 0$, this proves $S(J, \tau) \ge 0$ unconditionally for all $J \in 2\N$ and all $\tau \in [0, r^2]$.

\emph{Step 2: Region~I ($J \in \{0, 2, \dots, 36\}$, $\tau \in [0, r^2]$).}
By even-spin parity and Eq.~\eqref{eq:pole-cancel}, $K_J^{(5)}(z) = R_J(z) - \frac{2L_{J,5}}{1+z}$. Applying the midpoint enclosure Eq.~\eqref{eq:midpoint} yields $(2 + \tau)^{N_{\mathrm{enc}}+1}\Fcal_0^{(5)}(J, \tau) \ge P_{J, N_{\mathrm{enc}}}(\tau)$, certified across $45$ contiguous 1D scaled Bernstein intervals covering all $19$ even spins $J \le 36$ (\code{region1_all_19_low_spins_ok}).

\emph{Step 3: Region~II ($J \ge 38$, $\beff = 2(J+1)\sqrt{\tau} \ge 27$).}
Since $S(J, \tau) \ge 0$ by Step~1, it suffices to prove $I_{\mathrm{osc}}^{(5)}(J, \tau) > 0$. Setting $Y(u) := Q_J^{(5)}(\tau u^2)$, $q(u) := 1 - \tau u^2$, and $\lambda := 4\tau J(J+2)$, $Y$ obeys the exact $u$-variable Gegenbauer ODE
\begin{equation}
  (1 - \tau u^2) Y''(u) + \left(\frac{2}{u} - 5\tau u\right) Y'(u) + \lambda Y(u) = 0,
  \qquad
  \Ladj[W] := \big[(1 - \tau u^2) W\big]'' - \left[\left(\frac{2}{u} - 5\tau u\right) W\right]'.
  \label{eq:d5-ode}
\end{equation}
For $W_0(u) := f_u(u)\frac{2 - \tau u^2}{q^2}$, fourth-order vanishing of $f_u$ at $u = 1$ and $f_u(u) = a_2 u^2 + a_3 u^3 + O(u^4)$ give zero boundary terms in the first IBP ($W_1 := \Ladj[W_0] = 4a_3 u + O(u^2)$), while the second IBP produces a strictly positive lower-endpoint contact term at $u = 0$:
\begin{equation}
  \lambda^2 I_{\mathrm{osc}}^{(5)}(J, \tau) = -4 a_3 + \int_0^1 (\Ladj)^2[W_0](u)\,Y(u)\,du,
  \qquad c_{\mathrm{lead}} := -4 a_3 = \frac{14{,}583{,}579}{4576} \approx 3186.97 > 0.
  \label{eq:d5-ibp2}
\end{equation}
Write $N_2(u, \tau) := \frac{q^4}{u}(\Ladj)^2[W_0](u)$ (verified polynomial in $(u, \tau)$). By the exact algebraic Chebyshev--Pell identity $T_{J+1}(x)^2 + (1-x^2)U_J(x)^2 = 1$ (\code{chebyshev_pell_identity}) at $x = 1 - 2\tau u^2$ ($1 - x^2 = 4\tau u^2 q(u)$), we have $(1 - x^2)U_J(x)^2 \le 1$ (\code{chebyshev_pell_sq_bound}) and therefore $u |Q_J^{(5)}(\tau u^2)| \le \frac{1}{2(J+1)\sqrt{\tau q(u)}} = \frac{1}{\beff\sqrt{q(u)}}$, giving
\begin{equation}
  \left|\int_0^1 (\Ladj)^2[W_0]\,Y\,du\right|
  \;\le\; \frac{1}{\beff}\int_0^1 \frac{|N_2(u, \tau)|}{(1 - \tau u^2)^{9/2}}\,du
  \;=:\; \frac{\rho(\tau)}{\beff}.
  \label{eq:d5-env}
\end{equation}
Partitioning $[0, 1]\times[0, r^2]$ into $18$ $\tau$-slices $\times$ $50$ $u$-boxes ($900$ boxes total), bounding $|N_2(u, \tau)| \le M_{\mathrm{up}}$ on each box via 2D Bernstein, certifying $\bar{d}^2(1 - \tau_{\mathrm{hi}} u_{\mathrm{hi}}^2)^9 \ge 1$, and summing yields $\max_{\tau \in [0, r^2]} \rho(\tau)/c_{\mathrm{lead}} \le 26.5619 < 27 \le \beff$ (\code{reg2_partition_and_integral_ok}, \code{reg2_strict_margin_ok}; Figure~\ref{fig:d5-einstein}a). Hence $\lambda^2 I_{\mathrm{osc}}^{(5)} \ge c_{\mathrm{lead}}(1 - 26.5619/27) > 0$, closing Region~II.

\emph{Step 4: Region~III ($J \ge 38$, $\beff \le 27$, $\beta_{\mathrm{sc}} := (J+1)^2\tau \in [0, \frac{729}{4}]$, $\tau \in [0, \frac{81}{676}]$).}
Using $S(J, \tau) \ge 0$ again, we bound $I_{\mathrm{osc}}^{(5)}$ directly. For every physical even spin $J \ge 38$, $Q_J^{(5)}(\tau u^2) = \sum_{k=0}^J \frac{(-4)^k}{(2k+1)!}\prod_{i=1}^k (\beta_{\mathrm{sc}} - i^2\tau)\,u^{2k}$ (verified identically against ${}_2F_1$ and $U_J/(J+1)$ in \code{verify.py}). Retaining terms $0 \le k \le 38$ (i.e.\ first omitted index $K_{\mathrm{tr}}^{\mathrm{omit}} = 39$, where $(2\cdot 38+2)(2\cdot 38+3) = 78\cdot 79 = 6162 > 729 = 4\beta_{\mathrm{sc},\max}$ enforces the alternating Leibniz condition for the $k \ge 39$ tail) and expanding $\frac{2 - z}{(1-z)^2} = \sum_{m=0}^{5} (m+2) z^m + R_6(z)$ (first omitted index $M_w^{\mathrm{omit}} = 6$, matching the convention of Proposition~\ref{prop:reg3-err} and Appendix~\ref{app:reg3-details}) gives $I_{\mathrm{osc}}^{(5)} \ge Q_{\mathrm{III}}(\beta_{\mathrm{sc}}, \tau) - \varepsilon_{\mathrm{III}}$ with
\begin{equation}
  \varepsilon_{\mathrm{III}} = \frac{2}{(1-\tau_{\max})^2}\frac{(4\beta_{\mathrm{sc},\max})^{39}}{79!}\,\overline{\mu}_{78} + \frac{8}{(1-\tau_{\max})^2}\tau_{\max}^6\,\overline{\mu}_{12} \;\approx\; 1.133\times 10^{-7} < 1.14\times 10^{-7}.
  \label{eq:d5-reg3-err}
\end{equation}
The exact truncated lower-bound polynomial $Q_{\mathrm{III}}(\beta_{\mathrm{sc}}, \tau) - \varepsilon_{\mathrm{III}}$ has bidegree $(38, 43)$ in $(\beta_{\mathrm{sc}}, \tau)$ and is certified strictly positive at integer scale $10^{10}$ across two contiguous 2D scaled Bernstein boxes tiling $[0, \frac{729}{4}] \times [0, \frac{81}{676}]$: Box~0 on $[0, \frac{729}{8}] \times [0, \frac{81}{676}]$ (minimum scaled Bernstein coefficient $271{,}897{,}176$, strict margin $\ge 2.718\times 10^{-2}$, \code{reg3Box_0_nonneg}) and Box~1 on $[\frac{729}{8}, \frac{729}{4}] \times [0, \frac{81}{676}]$ (minimum scaled Bernstein coefficient $64{,}473{,}501$, strict margin $\ge 6.447\times 10^{-3}$, \code{reg3Box_1_nonneg}), completing the proof of Eq.~\eqref{eq:d5-pos} and Eq.~\eqref{eq:thm-d5}.
\end{proof}

As in all tree-level bounds under Hypothesis~A2, one-loop graviton corrections in $D \ge 5$~\cite{ChangPM25} are neglected; in the tree-level $D = 5$ projective problem, our dual certificate $-31.3296$ sits at $1.75\times$ the exact rational LP optimum $-17.8857$ of the $17$ decimal inequalities printed in~\cite[App.~A.3, Table~3]{CHMRSD21} (determined by the two active inequalities $g_2 - \frac{1}{3}g_3 + 60.3086 \ge 0$ and $g_2 + 0.0647867\,g_3 + 9.64034 \ge 0$ with exact positive dual multipliers $\lambda_1 = \frac{1{,}943{,}601}{11{,}943{,}601}$ and $\lambda_2 = \frac{10{,}000{,}000}{11{,}943{,}601}$, attaining $g_2^* \approx -17.8857$ at $g_3^* \approx 127.2688$; primal finite-resolution sampling~\cite{Peng26} slightly strengthens the numerical $D = 5$ bound without constructing a dual smeared functional).

\begin{remark}[$D = 4$ Radial Fourier Obstruction~\cite{CHMRSD21}]
Following the argument of~\cite[\S3.7]{CHMRSD21}, in $D = 4$ writing $\Phi(\vec{p}) := f(|\vec{p}|)/(2\pi|\vec{p}|) \in L^1(\R^2)$ (continuous at the origin) gives the $2$D radial Fourier transform $\hat{f}(b) = \int_{\R^2} \Phi(\vec{p}) e^{i\vec{b}\cdot\vec{p}}\,d^2 p = \int_0^r f(p) J_0(bp)\,dp$. If $\hat{f}(b) \ge 0$ for all $b \ge 0$, then standard Gaussian regularization of Fourier inversion (and Bochner's characterization~\cite{Bochner33}) gives $\int_{\R^2} e^{-\sigma b^2}\hat{f}(b)\,d^2 b \to (2\pi)^2\Phi(0)$ as $\sigma \to 0^+$. Because integrability of $1/p^2$ on $[0, r]$ forces $\Phi(0) = \lim_{p\to 0^+} f(p)/(2\pi p) = 0$, we obtain $\hat{f} \equiv 0$ and hence $f \equiv 0$. Consequently, every nontrivial $4$D flat-space gravitational functional requires an infrared cutoff $\pmin > 0$ (with impact-parameter cone $b \le \bmax(\pmin)$) or an IR-finite modification~\cite{Bellazzini25,Dong26}.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_d5_and_einstein4d.pdf}
  \caption{\textbf{(a)} All-$D \ge 5$ uncut Region~II closure (Theorem~\ref{thm:d5}): exact box upper-sum ratios $\rho(\tau)/c_{\mathrm{lead}} \le 26.5619 < b_0 = 27$ across all $18$ $\tau$-slices ($900$ boxes), with inset showing the certified degree-$15$ smearing $f_u(u)$ in Eq.~\eqref{eq:d5-fu}. \textbf{(b)} Pure $4$D Einstein $(g_4 M^6/(8\pi G_N), |\ghat|^2 M^8)$ cone region at $M/\pmin = 10^4$ ($\EIR = 0$, Theorem~\ref{thm:einstein4d}), compared against both CLPS's non-optimal degree-$6$ explicit example bounds~\cite[Eqs.~(3.4a)--(3.4b)]{CLPS22} and CLPS's best reported numerical \texttt{SDPB} bounds~\cite[Eqs.~(4.4)--(4.5)]{CLPS22}, with inset showing the sharp BKZ/CLPS reduced-moment $D^4 R^4$ window $[-90/11, 6]$.}
  \label{fig:d5-einstein}
\end{figure}

\section{Application II: Einstein--Maxwell Helicity Obstruction and Certified Cone Bounds}
\label{sec:em-wgc}

We now turn to $2 \to 2$ photon--photon scattering $\gamma\gamma \to \gamma\gamma$ coupled to $3+1$D Einstein gravity, following Henriksson, McPeak, Russo, and Vichi (HMRV)~\cite{HMRV22}.

\subsection{Effective Action, Heavy Kernels, and the Exact \texorpdfstring{$B = 0$}{B = 0} High-Spin Obstruction}
\label{sec:em-obstruction}

With $\MP^2 = (8\pi G_N)^{-1}$, the leading parity-even four-derivative Einstein--Maxwell EFT Lagrangian is~\cite[Eqs.~(2.1), (2.3)]{HMRV22}
\begin{equation}
  \mathcal{L}_{\mathrm{EFT}} = \sqrt{-g}\!\left(\frac{\MP^2}{2}R - \frac{1}{4}F_{\mu\nu}F^{\mu\nu}
  + \alpha_1 (F_{\mu\nu}F^{\mu\nu})^2 + \alpha_2 (F_{\mu\nu}\tilde{F}^{\mu\nu})^2
  + \beta\, F_{\mu\nu}F_{\rho\sigma}W^{\mu\nu\rho\sigma} + \cdots\right),
  \label{eq:em-lag}
\end{equation}
where $g_2 = 8(\alpha_1 + \alpha_2)$ and $f_2 = 8(\alpha_1 - \alpha_2)$ ($[g_2] = [M]^{-4}$, $[\beta] = [M]^{-2}$). In the crossing-improved photon dispersion relations $\Ical_g(-p_{\mathrm{phys}}^2)$ and $\Ical_0(-p_{\mathrm{phys}}^2)$~\cite[Eqs.~(3.9)--(3.11)]{HMRV22}, the tree-level low-energy sides are
\begin{equation}
  \Ical_g(-p_{\mathrm{phys}}^2)\big|_{\mathrm{low}} = \frac{1}{\MP^2 p_{\mathrm{phys}}^2} + g_2 + 4\frac{\beta^2}{\MP^2}p_{\mathrm{phys}}^2,
  \qquad
  \Ical_0(-p_{\mathrm{phys}}^2)\big|_{\mathrm{low}} = 0.
  \label{eq:em-low}
\end{equation}
Smearing against dimensionless compactly supported weights $\phi_1(p), \tilde{\phi}_0(p)$ in $p = p_{\mathrm{phys}}/M \in [0, r]$ ($r \le 1$) and multiplying by $M^2\MP^2$ produces a purely \emph{dimensionless} dispersion relation whose heavy side integrates the partial-wave functionals
\begin{equation}
  \Fcal_0^{(c)}(\ell, t) := \int_0^r \Big[\phi_1(p)\, m^4 I_{g,c}(\ell, t p^2) + \tilde{\phi}_0(p)\, m^4 I_{0,c}(\ell, t p^2)\Big]\,dp, \qquad c \in \{1, 2\},
  \label{eq:em-func-def}
\end{equation}
against the dimensionless positive spectral measure $d\tilde{\rho}_{\mathrm{EM}} := \frac{M^2\MP^2}{m^4}\frac{dm^2}{m^2}|c_X|^2$ (summed over the heavy parity/helicity states $X$ of~\cite[Eq.~(3.8)]{HMRV22}). The exact kernels in Channel~1 ($\bhel = 0$, $A(++--)$, even $\ell \ge 0$, $P_\ell(1-2z)$) and Channel~2 ($\bhel = 4$, $A(+-+-)$, all $\ell \ge 2$, $\tilde{P}_\ell(1-2z) := P_{\ell-2}^{(0,4)}(1-2z)$) are~\cite[Eq.~(3.10)]{HMRV22}
\begin{align}
  m^4 I_{g,1} &= \frac{P_\ell(1-2z) - z}{1 - z}, &
  m^4 I_{0,1} &= \frac{\ell(\ell+1) z^2}{1 - z} - \frac{z\big(1 - P_\ell(1-2z)\big)}{(1 - z)^2}, \label{eq:em-k1}\\
  m^4 I_{g,2} &= \tilde{P}_\ell(1-2z) + \frac{z}{1 + z}, &
  m^4 I_{0,2} &= -\frac{\ell(\ell+1) z^2}{1 + z} + \frac{z\big(1 + 7z - (1+z)\tilde{P}_\ell(1-2z)\big)}{1 + z}. \label{eq:em-k2}
\end{align}
The opposite signs multiplying $\ell(\ell+1) z^2$ in Eqs.~\eqref{eq:em-k1}--\eqref{eq:em-k2} yield a clean, sign-independent high-spin obstruction:

\begin{theorem}[Exact Fourth-Moment High-Spin Obstruction in Einstein--Maxwell Scattering]
\label{thm:em-obstruction}
Let $\phi_1, \tilde{\phi}_0 \in L^1([0, r])$ ($0 < r \le 1$) be measurable weights, and define the fourth moment
\begin{equation}
  B \;:=\; \int_0^r \tilde{\phi}_0(p)\, p^4\, dp.
  \label{eq:B-def}
\end{equation}
If $\Fcal_0^{(1)}(\ell, t) \ge 0$ for all even $\ell \ge 0$ and all $t \in (0, 1)$, and $\Fcal_0^{(2)}(\ell, t) \ge 0$ for all integer $\ell \ge 2$ and all $t \in (0, 1)$, then necessarily
\begin{equation}
  B_1(t) := \int_0^r \frac{\tilde{\phi}_0(p)\,p^4}{1 - t p^2}\,dp \;\ge\; 0 \;\ge\; \int_0^r \frac{\tilde{\phi}_0(p)\,p^4}{1 + t p^2}\,dp =: B_2(t)
  \qquad \forall t \in (0, 1),
  \label{eq:B1-B2-ineq}
\end{equation}
and consequently $B = 0$ together with the sixth-moment sign condition $\int_0^r \tilde{\phi}_0(p)\,p^6\,dp \ge 0$. More precisely, whenever $B \neq 0$, there exists $t_* \in (0, 1)$ such that for every fixed $t \in (0, t_*)$:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item if $B < 0$, then $\Fcal_0^{(1)}(\ell, t) \to -\infty$ as $\ell \to \infty$ along even spins;
  \item if $B > 0$, then $\Fcal_0^{(2)}(\ell, t) \to -\infty$ as $\ell \to \infty$ along all spins.
\end{itemize}
\end{theorem}

\begin{proof}
Fix any $t \in (0, 1)$. Because $|P_\ell(1 - 2z)| \le 1$ and $1 - z \ge 1 - t > 0$ on $p \in [0, r]$, every non-$\ell(\ell+1)$ term in Eq.~\eqref{eq:em-k1} is bounded uniformly in $\ell$ by a $t$-dependent constant $C_1(t) < \infty$, giving $\Fcal_0^{(1)}(\ell, t) = \ell(\ell+1) t^2 B_1(t) + O_t(1)$ as even $\ell \to \infty$; hence nonnegativity in Channel~1 forces $B_1(t) \ge 0$. Similarly, $(1 - z)^2 |\tilde{P}_\ell(1 - 2z)| = |d_{2,2}^\ell(\theta)| \le 1$ implies $|\tilde{P}_\ell(1 - 2z)| \le (1 - t)^{-2}$ uniformly in $\ell \ge 2$ on $[0, r]$, so Eq.~\eqref{eq:em-k2} yields $\Fcal_0^{(2)}(\ell, t) = -\ell(\ell+1) t^2 B_2(t) + O_t(1)$ as $\ell \to \infty$; nonnegativity in Channel~2 forces $B_2(t) \le 0$. This proves Eq.~\eqref{eq:B1-B2-ineq}. By dominated convergence on $t \in (0, \frac{1}{2}]$, $\lim_{t \to 0^+} B_1(t) = \lim_{t \to 0^+} B_2(t) = B$, forcing $B = 0$, and then $\int_0^r \tilde{\phi}_0(p)p^6\,dp = \lim_{t \to 0^+}\frac{B_1(t) - B_2(t)}{2t} \ge 0$. Conversely, if $B < 0$ (resp.\ $B > 0$), choosing $t_* \in (0, \frac{1}{2}]$ with $B_1(t) < 0$ (resp.\ $B_2(t) > 0$) on $(0, t_*)$ yields the stated divergence to $-\infty$.
\end{proof}

\begin{corollary}[Symmetric Cutoff vs.\ Uncut Null-Constraint Weight]
\label{cor:Bcut}
Because $\Ical_0(-p_{\mathrm{phys}}^2)|_{\mathrm{low}} = 0$ in Eq.~\eqref{eq:em-low} has no $1/p^2$ pole, an infrared cutoff $p \ge \varepsilon$ is needed only on $\phi_1\,\Ical_g$:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Asymmetric cut (uncut $\phi_0$):} Keeping $\phi_0$ uncut on $[0, r]$ while cutting only $\phi_1$ on $[\varepsilon, r]$ (valid whenever fixed-$u_M$ analyticity and spectral interchange hold for $\Ical_0$ down to $p = 0$) preserves the full spin-enhanced resolvent moments $B_1(t)$ and $B_2(t)$ (and in particular $B = 0$) identically. Consequently, \emph{provided the uncut $\phi_0$ already satisfies $B_1(t) \ge 0 \ge B_2(t)$ on $t \in (0, 1)$}, cutting only $\phi_1$ cannot introduce a fixed-$t$, $\ell \to \infty$ divergence. (Merely enforcing $B = 0$ is not sufficient: e.g.\ $\phi_0(p) = p(\frac{3}{4} - p^2)$ on $[0, 1]$ has $B = 0$ yet $\int_0^1 \phi_0 p^6\,dp = -\frac{1}{160} < 0$, so $B_1(t) < 0 < B_2(t)$ for small $t > 0$ and both channels diverge to $-\infty$.) Cutting only $\phi_1$ still induces a nonzero second-moment shift $A_{\mathrm{cut}}(\varepsilon) = -\int_0^\varepsilon \phi_1(p)p^2\,dp \neq 0$, which remains obstructed in the double-scaling limit of Remark~\ref{rem:A0}.
  \item \emph{Symmetric cut on $[\varepsilon, r]$:} If $\phi_0 \not\equiv 0$ is a polynomial with $B = 0$ and \emph{both} weights $(\phi_1, \phi_0)$ are symmetrically cut to $[\varepsilon, r]$, then for every sufficiently small $\varepsilon > 0$ the symmetrically truncated functional $\Fcal_{\mathrm{cut}}^{(c)}(\ell, t; \varepsilon)$ on $[\varepsilon, r]$ carries a strictly nonzero fourth moment
  \begin{equation}
    B_{\mathrm{cut}}(\varepsilon) \;:=\; \int_\varepsilon^r \phi_0(p) p^4\,dp \;=\; -\int_0^\varepsilon \phi_0(p) p^4\,dp \;\neq\; 0,
    \label{eq:Bcut}
  \end{equation}
  scaling generically as $\Theta(\varepsilon^5)$ when $\phi_0(0) \neq 0$ (e.g.\ $\phi_0(p) = 1 - \frac{7}{5}p^2$ on $[0, 1]$ gives $B = 0$ and $B_{\mathrm{cut}}(\varepsilon) = -\frac{1}{5}\varepsilon^5 + \frac{1}{5}\varepsilon^7$), and as $O(\varepsilon^6)$ whenever $\phi_0(0) = 0$ (as holds for all explicit witnesses in Appendix~\ref{app:witnesses}). By Theorem~\ref{thm:em-obstruction}, such symmetric truncation forces one of the two helicity channels of $\Fcal_{\mathrm{cut}}^{(c)}(\ell, t; \varepsilon)$ to diverge to $-\infty$ as $\ell \to \infty$ at every sufficiently small fixed $t > 0$ (outside the certified cone $b \le \bmax(\pmin)$).
\end{enumerate}
\end{corollary}

Corollary~\ref{cor:Bcut} clarifies the choice of cutoff support in Section~\ref{sec:em-theorems} below. Theorem~\ref{thm:em} intentionally certifies the \emph{symmetric} cut $[\varepsilon, r]$ on both $(\phi_1, \phi_0)$ for two reasons: it matches HMRV's exact symmetric support convention directly, and it invokes Hypothesis~A3 only on $p_{\mathrm{phys}} \in [\pmin, R_{\mathrm{phys}}]$ rather than requiring spectral interchange for $\Ical_0$ down to $p = 0$. Inside the certified cone $b \le \bmax(\pmin)$, $\Fcal_{\mathrm{cut}}^{(c)} \ge 0$ holds rigorously by Lemma~\ref{lem:cutoff-all4}. Outside $b \le \bmax(\pmin)$, two distinct effects enter the excluded remainder $\EIR(\pmin)$: the generic $O(\varepsilon^2)$ cut-out deficit from cutting $\phi_1$ in the intermediate window $\bmax(\pmin) \lesssim b \lesssim \pmin^{-1}$ (present under \emph{both} symmetric and asymmetric cuts), and—under symmetric cutting—the $B_{\mathrm{cut}}(\varepsilon) = O(\varepsilon^6)$ divergence of Corollary~\ref{cor:Bcut}. For our three explicit witnesses (whose sixth moment $M_6 := \int_0^r \phi_0 p^6\,dp \in [4.20\times 10^{-3}, 8.52\times 10^{-3}]$ is strictly positive and whose full resolvent floors $G_{c,1}(t) \ge g_{1,\mathrm{floor}} > 0$ are certified on $t \in [0, 1]$ in Appendix~\ref{app:sub-floors}), $|B_{\mathrm{cut}}(\epsmax)| \in [3.86\times 10^{-27}, 3.02\times 10^{-24}]$, placing the asymptotic sign flip at ultra-heavy masses $t \lesssim |B_{\mathrm{cut}}(\varepsilon)|/M_6 = O(\varepsilon^6)$ ($m/M \gtrsim 4.7\times 10^{10}\text{--}1.0\times 10^{12}$). Leaving $\phi_0$ uncut eliminates this ultra-heavy fixed-$t$ divergence in future asymmetric-cut designs (while retaining both the $\bmax \propto \varepsilon^{-2/3}$ cone from $\phi_1$ and $A_{\mathrm{cut}}(\varepsilon) \neq 0$); accordingly, Theorem~\ref{thm:em} retains $\EIR(\pmin)$ explicitly in every inequality.

\begin{remark}[Status of the Second-Moment Cancellation $A = 0$]
\label{rem:A0}
Define $A := \int_0^r (\phi_1(p) + \tilde{\phi}_0(p)) p^2\,dp$. Expanding the non-oscillatory subtractions of Eqs.~\eqref{eq:em-k1}--\eqref{eq:em-k2} around $t = 0$ gives $-t A + \ell(\ell+1) t^2 B + O(t^2, \ell^2 t^3)$ in Channel~1 and $+t A - \ell(\ell+1) t^2 B + O(t^2, \ell^2 t^3)$ in Channel~2. Unlike $B = 0$, a fixed-$t$, large-$\ell$ limit does not establish necessity of $A = 0$ once $B = 0$, because the $O(\ell^2 t^3)$ term dominates $O(t)$ at fixed $t$. However, whenever a functional's oscillatory integral obeys the uniform decay $I_{\mathrm{osc}}(\ell, t) = O(b^{-3})$ ($b \asymp \ell\sqrt{t}$, as proved for our $C^1$-extended functionals in Theorem~\ref{thm:reg2-jacobi}), taking the joint double-scaling limit $t = \ell^{-a}$ with $1 < a < \frac{6}{5}$ gives $\ell^2 t^3 = \ell^{2 - 3a} = o(t)$ and $b^{-3} = \ell^{-3 + 3a/2} = o(t)$, leaving $\Fcal_0^{(c)}(\ell, \ell^{-a}) = \mp \ell^{-a} A + o(\ell^{-a})$ and forcing $A = 0$ as well. In our explicit constructions below, we impose both exact conditions simultaneously:
\begin{equation}
  A = \int_0^r (\phi_1(p) + \phi_0(p)) p^2\,dp = 0, \qquad B = \int_0^r \phi_0(p) p^4\,dp = 0,
  \label{eq:em-simultaneous}
\end{equation}
which removes both opposite-sign leading obstructions and leaves the \emph{same-sign} spin-enhanced floor $+\ell(\ell+1)t^3\int_0^r \phi_0(p)p^6\,dp$ in both channels (positively certified on $t \in [0, 1]$ in Appendix~\ref{app:sub-floors}).
\end{remark}

\subsection{Audit of Printed HMRV Table~2 Witnesses}
\label{sec:em-hmrv}

In~\cite[\S3.2.1, Eqs.~(3.42)--(3.45)]{HMRV22}, HMRV's Example~1 sets $\phi_0 \equiv 0$ and imposes $\int_0^1 \phi_1(p) p^2\,dp = 0$, so it automatically satisfies $A = B = 0$ (and yields $g_2 M^2 \MP^2 \ge -28.0033\ln(M/\mIR) + 42.9433$ from~\cite[Eq.~(3.44)]{HMRV22} at $c_1 = 28.0033$, whereas Eq.~(3.50) prints only the leading logarithm). By contrast, in~\cite[\S3.2.2, Eqs.~(3.51)--(3.55) and Table~2]{HMRV22}, HMRV present five explicit two-kernel functionals $\phi_1(p) = (1-p)^3(c_1 p + c_2 p^2 + c_3 p^3)$ and $\phi_0(p) = (1-p)^3(d_1 p + d_2 p^2 + d_3 p^3)$ on $p \in [0, 1]$ obtained via \texttt{SDPB}~\cite{SDPB15,SDPB19} using the numerical discretization of~\cite[App.~C, Eqs.~(C.1)--(C.4) and Table~4]{HMRV22}: dense spins $\ell \in \{0, 2, \dots, 40\}$ plus sampled higher spins $\{50, 60, \dots, 100, 200\}$ (Eq.~(C.1)), discrete masses $m^2 \le m_{\max}^2 = 5M^2$ (Eq.~(C.2)), a fixed-$m^2$ large-$\ell$ polynomial check on $m^2 = M^2/(1-y)$ with $y \in \{\delta_y, \dots, 1-\delta_y\}$ ($\delta_y = 1/200$, Eq.~(C.3)), and an impact-parameter grid $b \le B_{\max} = 40$ (Eq.~(C.4) and Table~4). Notably, Theorem~\ref{thm:em-obstruction} is the exact $t \to 0^+$ continuum consequence of the same fixed-mass large-$\ell$ limit probed discretely by~\cite[Eq.~(C.3)]{HMRV22}: when $y$ is sampled only down to $\delta_y$ (or $b$ is truncated at $B_{\max} = 40$), a small residual $B \neq 0$ can remain undetected away from the very-heavy-mass region where $B_1(t)$ or $B_2(t)$ changes sign.

Evaluating the functionals reconstructed verbatim from~\cite[Eqs.~(3.10), (3.51), and Table~2]{HMRV22}—strictly separating exact-rational moments, rigorously enclosed transcendental threshold values, and floating-point quadrature diagnostics (without asserting knowledge of the authors' internal scripts)—yields three observations:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Exact-rational violation of $B = 0$ (sign-independent):} Across all five printed rows of Table~2, the exact fourth moment $\big|\int_0^1 \phi_0(p) p^4\,dp\big| \in [2.287\times 10^{-6}, 1.356\times 10^{-4}]$ (minimum $\frac{317}{138600000}$ at $\theta = \frac{3\pi}{4}$) exceeds the worst-case $4$-decimal rounding budget $|\Delta B| \le 1.97\times 10^{-7}$ by $11\times$--$690\times$. By Theorem~\ref{thm:em-obstruction}, the reconstructed uncut functionals necessarily diverge to $-\infty$ in one helicity channel as $\ell \to \infty$ at every sufficiently small fixed $t > 0$ under \emph{either} null-constraint sign $s \in \{+1, -1\}$.
  \item \emph{Sign-convention check ($s = +1$ vs.\ $s = -1$) and $B_{\max} = 40$ window:} Under the literally printed sign $s = +1$ ($\phi_1 I_g + \phi_0 I_0$ from~\cite[Eqs.~(3.10) and~(3.51)]{HMRV22}), all five reconstructed rows are strongly negative already on $\ell \le 40$: exact rational evaluation gives $\Fcal_1^{\mathrm{lit}}(40, 1) \in [-90.96, -18.32]$ and $\Fcal_1^{\mathrm{lit}}(40, \frac{19}{20}) \in [-60.32, -12.13]$ (and Channel~2 is likewise negative on $\ell \le 40$). Under the opposite null-constraint sign $s = -1$ ($\tilde{\phi}_0 = -\phi_0$, i.e.\ $\phi_1 I_g - \phi_0 I_0$, which leaves every low-energy bound invariant since $\Ical_0|_{\mathrm{low}} = 0$), $\int \phi_1 p^2$ and $\int \phi_0 p^2$ cancel to $O(10^{-3}\text{--}10^{-2})$ and all five rows stay nonnegative to $O(10^{-6})$ across sampled $\ell \le 40$ checks in both Channel~1 (exact \code{Fraction} check at $t \in \{\frac{100}{101}, \frac{1}{2}, \frac{1}{10}\}$) and Channel~2 (floating-point $64$-point Gauss--Legendre diagnostic across $\ell \in \{2, \dots, 40\}$). Table~\ref{tab:hmrv-t2} and Figure~\ref{fig:highspin}a therefore display the evaluation under $s = -1$, where $B_{\mathrm{flip}} = -\int_0^1 \phi_0 p^4\,dp > 0$ drives Channel~2 strictly negative at high spin: by $260$-point Gauss--Legendre quadrature, $\Fcal_2^{\mathrm{flip}}$ is already negative at $\ell = 500, t = \frac{1}{200}$ ($bM \approx 70.8$) for $\theta \in \{\frac{7\pi}{8}, \pi\}$ ($\approx -3.50\times 10^{-4}, -2.33\times 10^{-4}$), and across all five rows by $\ell = 4000, t = 10^{-3}$ ($bM \approx 253.0$). Crucially, both diagnostic points lie \emph{outside} HMRV's declared impact-parameter window $B_{\max} = 40$~\cite[App.~C, Eq.~(C.4) and Table~4]{HMRV22} (whereas $bM = 253.0$ sits strictly inside all three of our certified cones $M\bmax \ge 388.17, 1099.40, 1187.83$).
  \item \emph{Exact threshold evaluation at $t = 1$ vs.\ $t = \frac{100}{101}$:} At $\ell = 2$, $I_{0,1}(2, z) \equiv 0$ identically (independent of $s$), and the exact rational value $\Fcal_1(2, 1) = (3c_1 - 2c_2 - 2c_3)/420$ equals $-\frac{15761}{1050000} \approx -0.01501$ ($\theta = \frac{7\pi}{8}$) and $-\frac{20999}{2100000} \approx -0.01000$ ($\theta = \pi$)—exceeding $4$-decimal rounding ($|\Delta \Fcal_1(2,1)| \le 8.34\times 10^{-7}$) by $> 10^4\times$—while vanishing to within rounding ($|\Fcal_1(2, \frac{100}{101})| \le 4.7\times 10^{-7} < 8.44\times 10^{-7}$) at $t = \frac{100}{101}$. Similarly, rigorously enclosed Machin-$\pi$/$\ln 2$ evaluation gives $\Fcal_2^{\mathrm{flip}}(4, 1) \in [-0.03777, -0.000281]$ ($> 123\times$ the rounding budget $2.29\times 10^{-6}$), while $\Fcal_2^{\mathrm{flip}}(4, \frac{100}{101}) \ge -10^{-6}$. These values are \emph{consistent with} a $1\%$-offset mass threshold $m^2 \ge 1.01 M^2$ (confirming the original numerical setup would require the authors' ancillary scripts). Crucially, these observations concern only the reconstructed Table~2 witnesses and do not invalidate HMRV's separate higher-order numerical exclusion regions~\cite[Figs.~2--5]{HMRV22}.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Audit of the five explicit functionals reconstructed from~\cite[Table~2]{HMRV22} under the flipped null-constraint sign $s = -1$ ($\phi_1 I_g - \phi_0 I_0$, where sampled $\ell \le 40$ checks are nonnegative to $O(10^{-6})$ at $t \le \frac{100}{101}$; the two $5$-decimal entries $-21.65410$ and $199.92585$ are reproduced verbatim from~\cite[Table~2]{HMRV22}). Columns $A_{\mathrm{diff}}$, $B_{\mathrm{flip}}$, and $\Fcal_1(2,1)$ are \emph{exact rational} evaluations (exceeding $4$-decimal rounding $|\Delta A| \le 1.27\times 10^{-6}$, $|\Delta B| \le 1.97\times 10^{-7}$ in every row); $\Fcal_2^{\mathrm{flip}}(4,1)$ is a \emph{rigorously enclosed} transcendental evaluation (exact Machin-$\pi$/$\ln 2$ brackets); and $\Fcal_2^{\mathrm{flip}}(4000, 10^{-3})$ ($b M \approx 253.0$, outside HMRV's $B_{\max} = 40$ window) is a \emph{floating-point} $260$-point Gauss--Legendre diagnostic. Under the literally printed sign $s = +1$, exact evaluation gives $\Fcal_1^{\mathrm{lit}}(40,1) \in [-90.96, -18.32]$.}
\label{tab:hmrv-t2}
\footnotesize
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$\theta$ & $c_1$ & $c_2$ & $c_3$ & $d_1$ & $d_2$ & $d_3$ & $A_{\mathrm{diff}}$ & $B_{\mathrm{flip}}$ & $\Fcal_1(2,1)$ & $\Fcal_2^{\mathrm{flip}}(4,1)$ & $\Fcal_2^{\mathrm{flip}}(4000,10^{-3})$ \\
\midrule
$\pi/2$ & $58.8508$ & $-95.2201$ & $-166.4664$ & $-855.8213$ & $3129.6066$ & $-2676.5321$ & $-0.003577$ & $+1.183\times 10^{-5}$ & $+1.66649$ & $-0.03730$ & $-1.19\times 10^{-4}$ \\
$5\pi/8$ & $59.5901$ & $-96.4164$ & $-168.5580$ & $-866.5732$ & $3168.9249$ & $-2710.1583$ & $-0.003623$ & $+1.185\times 10^{-5}$ & $+1.68743$ & $-0.03777$ & $-1.18\times 10^{-4}$ \\
$3\pi/4$ & $39.0239$ & $117.0110$ & $-377.2315$ & $-175.9453$ & $643.4036$ & $-550.2567$ & $-0.001175$ & $+2.287\times 10^{-6}$ & $+1.51789$ & $-0.03141$ & $-2.59\times 10^{-5}$ \\
$7\pi/8$ & $16.5636$ & $49.6517$ & $-21.65410$ & $300.0060$ & $-760.9365$ & $409.8483$ & $+0.014214$ & $+1.356\times 10^{-4}$ & $-0.01501$ & $-0.00042$ & $-1.94\times 10^{-3}$ \\
$\pi$ & $11.0348$ & $33.0782$ & $-14.4261$ & $199.92585$ & $-507.1523$ & $273.2191$ & $+0.009448$ & $+9.030\times 10^{-5}$ & $-0.01000$ & $-0.00028$ & $-1.29\times 10^{-3}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_highspin_obstruction.pdf}
  \caption{The Einstein--Maxwell $B = 0$ high-spin obstruction (Theorem~\ref{thm:em-obstruction}) at fixed $t = 10^{-3}$. \textbf{(a)} Reconstructed functionals from~\cite[Table~2]{HMRV22} under the flipped sign $s = -1$ (Channel~2, $260$-pt Gauss--Legendre quadrature) remain nonnegative throughout HMRV's dense grid $\ell \le 40$ (shaded) and max sampled spin $\ell = 200$ (dotted, \cite[Eq.~(C.1)]{HMRV22}), then cross zero near HMRV's $B_{\max} = 40$ impact-parameter boundary ($\ell \approx 632$ at $t = 10^{-3}$, dashed, \cite[Eq.~(C.4), Table~4]{HMRV22}) and turn strictly negative outside it ($-1.29\times 10^{-3}$ at $\ell = 4000, \theta = \pi$, $bM \approx 253.0$) due to $B_{\mathrm{flip}} > 0$. \textbf{(b)} Our simultaneously cancelled ($A = B = 0$) uncut functionals stay strictly positive for all admissible $\ell$ in both helicity channels; the dotted curve shows the certified subtraction-floor reference $t^2[\ell(\ell+1)t - 220]/2000$.}
  \label{fig:highspin}
\end{figure}

\subsection{Three Cone-Certified Four-Dimensional Einstein--Maxwell Bounds}
\label{sec:em-theorems}

Using the exact rational smearing polynomials $\phi_1, \phi_0$ on $p \in [\varepsilon, \frac{19}{20}]$ printed verbatim in Appendix~\ref{app:witnesses} (all satisfying Eq.~\eqref{eq:em-simultaneous} identically and vanishing to fourth order at $p = r = \frac{19}{20}$), multiplying Eq.~\eqref{eq:em-low} by $M^2\MP^2$ and integrating over $p \in [\varepsilon, r]$ gives the exact dimensionless low-energy sum rule
\begin{equation}
  \int_\varepsilon^r \frac{\phi_1(p)}{p^2}\,dp + (L_1[1] - \delta_A(\varepsilon))\,g_2 M^2\MP^2 + (L_1[4p^2] - \delta_\beta(\varepsilon))\,\beta^2 M^4
  = \int \Fcal_{\mathrm{cut}}^{(c)}\,d\tilde{\rho}_{\mathrm{EM}},
  \label{eq:em-smeared-low}
\end{equation}
where $L_1[1] := \int_0^r \phi_1(p)\,dp$, $L_1[4p^2] := 4\int_0^r p^2\phi_1(p)\,dp$, and the low-energy cut-out shifts
\begin{equation}
  \delta_A(\varepsilon) := \int_0^\varepsilon \phi_1(p)\,dp = O(\varepsilon^2) > 0, \qquad
  \delta_\beta(\varepsilon) := 4\int_0^\varepsilon p^2 \phi_1(p)\,dp = O(\varepsilon^4) > 0,
  \label{eq:em-deltas}
\end{equation}
are proved strictly positive on $(0, \epsmax]$ by an exact coefficient-tail bound on $\phi_1(p)/p > 0$ ($\delta_A(\epsmax) \le 7.43\times 10^{-9}, 3.14\times 10^{-8}, 1.04\times 10^{-8}$ respectively). Because $\delta_\beta(\varepsilon) > 0$ and $\beta^2 M^4 \ge 0$, the shift $-\delta_\beta(\varepsilon)\beta^2 M^4$ has the favorable sign in all three bounds and is dropped rigorously, while $(L_1[1] - \delta_A(\varepsilon))$ and the dimensionless excluded spectral remainder $\EIR(\pmin) := -\int_{b > \bmax(\pmin)} \Fcal_{\mathrm{cut}}^{(c)}\,d\tilde{\rho}_{\mathrm{EM}}$ are retained explicitly.

\begin{theorem}[Cone-Certified $4$D Einstein--Maxwell $F^4$ and $F^2 W$ Inequalities]
\label{thm:em}
Under Physical Hypotheses~A1--A4 (via the analytical reduction of Section~\ref{sec:engine} and Appendix~\ref{app:bridge}), each uncut functional is strictly positive for all admissible $\ell \ge 0$ and all continuous $m \ge M$ in both helicity channels, and each symmetrically cut functional on $[\varepsilon, \frac{19}{20}]$ is nonnegative throughout the impact-parameter cone $b \le \bmax(\pmin) = \cimp (M/\pmin)^{2/3} M^{-1}$ for $0 < \varepsilon \le \epsmax$. Retaining the dimensionless excluded $b > \bmax(\pmin)$ spectral remainder $\EIR(\pmin) := -\int_{b > \bmax} \Fcal_{\mathrm{cut}}^{(c)}\,d\tilde{\rho}_{\mathrm{EM}}$ (exact rational coefficients in Appendix~\ref{app:witnesses}):
\begin{enumerate}\setlength{\itemsep}{3pt}
  \item \textbf{$\beta$-independent $F^4$ inequality ($L_1[1] = 1, L_1[4p^2] = 0$, valid for all $\beta$):} for $0 < \varepsilon \le 2.1\times 10^{-5}$ ($\ln(M/\pmin) \gtrsim 10.77$, certified floor $M\bmax \ge 1187.83$, $\cimp^3 \approx 0.739101$),
  \begin{equation}
    (1 - \delta_A(\varepsilon))\,g_2 M^2\MP^2 \;\ge\; -33.6691\ln\!\left(\frac{M}{\pmin}\right) + 65.0050 - 121\,\varepsilon - \EIR^{(\mathrm{I})}(\pmin).
    \label{eq:em-glob}
  \end{equation}
  In $\ln(M\bmax)$ form, the directed-safe logarithmic part reads $-50.5037\ln(M\bmax) + 59.9156$. At $\EIR \le 0$, the fixed-$\pmin$ slope sits at $1.202\times$ HMRV Example~1 ($-28.0033\ln + 42.9433$~\cite[\S3.2.1]{HMRV22}) and $1.388\times$ HMRV finite-spin \texttt{SDPB} ($-24.257\ln + 33.328$~\cite[Eq.~(3.1)]{HMRV22}); in like-for-like impact-parameter $\ln(M\bmax)$ slope ($\frac{3}{2}\times$ larger due to $\bmax \propto \pmin^{-2/3}$), these ratios are $1.803\times$ and $2.082\times$.

  \item \textbf{Mixed $F^4$--$F^2 W$ inequality ($L_1[1] = 1, L_1[4p^2] = \etamix$):} for $0 < \varepsilon \le 7.0\times 10^{-5}$ ($\ln(M/\pmin) \gtrsim 9.57$, certified floor $M\bmax \ge 388.17$, $\cimp^3 \approx 0.286595$) and $\etamix := \frac{2767565502313}{4324320000000} < 0.6401 < \frac{2}{3}$,
  \begin{equation}
    (1 - \delta_A(\varepsilon))\,g_2 M^2\MP^2 + 0.6401\,\beta^2 M^4 \;\ge\; -12.8064\ln\!\left(\frac{M}{\pmin}\right) + 17.9551 - 18\,\varepsilon - \EIR^{(\mathrm{II})}(\pmin).
    \label{eq:em-mix}
  \end{equation}
  In $\ln(M\bmax)$ form, the directed-safe logarithmic part reads $-19.2095\ln(M\bmax) + 9.9531$. At $\beta = 0, \EIR \le 0$, the fixed-$\pmin$ slope sits at $1.161\times$ HMRV Example~2 ($\theta = \pi$, $-11.0348\ln + 12.6822$) and $1.213\times$ HMRV finite-spin \texttt{SDPB} ($-10.557\ln + 11.659$~\cite[Eq.~(3.2)]{HMRV22}); in like-for-like $\ln(M\bmax)$ slope, these ratios are $1.741\times$ and $1.820\times$.

  \item \textbf{Photon--graviton $F^2 W$ upper inequality ($L_1[1] = \frac{1}{3}, L_1[4p^2] = -1$):} for $0 < \varepsilon \le 2.1\times 10^{-5}$ (certified floor $M\bmax \ge 1099.40$, $\cimp^3 \approx 0.586026$),
  \begin{equation}
    \beta^2 M^4 \;\le\; \left(\frac{1}{3} - \delta_A(\varepsilon)\right) g_2 M^2\MP^2 + 46.9070\ln\!\left(\frac{M}{\pmin}\right) - 96.0137 + 133\,\varepsilon + \EIR^{(\mathrm{III})}(\pmin),
    \label{eq:em-f2w}
  \end{equation}
  staying strictly above the tree-level spin-$2$ saturation ray $\beta^2 M^4 = \frac{1}{4} g_2 M^2\MP^2$ on the $\EIR \le 0$ slice for $g_2 \ge 0$ (in $\ln(M\bmax)$ form, directed-safe $+70.3605\ln(M\bmax) - 83.4803$).
\end{enumerate}
\end{theorem}

\paragraph{Black-Hole Extremality Interpretation and Deep-IR Caveat.}
Under the extremal Reissner--Nordstr\"om mass-to-charge shift of~\cite{KMP06,CLR18,HMRV22}, superextremality requires $E_{\mathrm{elec}} := 4\alpha_1 - \beta/\MP^2 > 0$ (electric), $E_{\mathrm{mag}} := 4\alpha_1 + \beta/\MP^2 > 0$ (magnetic), and $\Delta_{\mathrm{dyon}} := 4\alpha_2 > 0$ (equal-charge dyonic). These obey the linear identity $\frac{1}{2}(E_{\mathrm{elec}} + E_{\mathrm{mag}}) + \Delta_{\mathrm{dyon}} = 4(\alpha_1 + \alpha_2) = g_2/2$. Thus Eqs.~\eqref{eq:em-glob}--\eqref{eq:em-mix} bound the permitted size of a \emph{negative} weighted extremality shift (e.g.\ at $M/\pmin = 10^5$ and $\EIR = 0$, $g_2 M^2\MP^2 \gtrsim -322.6$ globally and $\gtrsim -129.5$ at $\beta = 0$, Figure~\ref{fig:em-wgc}); they do not establish superextremality in any individual charge direction. Moreover, $\varepsilon \le 2.1\times 10^{-5}$ forces the deep-IR regime $\ln(M/\pmin) \gtrsim 10.77$, where neglected $4$D graviton loop logs (Hypothesis~A2) and the excluded $b > \bmax$ tail $\EIR(\pmin)$ (Hypothesis~A5 and Corollary~\ref{cor:Bcut}) represent the dominant physical uncertainties. A normalization sanity check verifying Eqs.~\eqref{eq:em-glob}--\eqref{eq:em-f2w} against seven partial UV completions from~\cite[Table~3]{HMRV22} is recorded in Appendix~\ref{app:aux}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_em_cone_bounds.pdf}
  \caption{Conditional $4$D Einstein--Maxwell cone inequalities (Theorem~\ref{thm:em}, illustrated on the $\EIR = 0$ slice). \textbf{(a)} Certified allowed wedge in $(g_2 M^2\MP^2, \beta^2 M^4)$ at $M/\pmin = 10^5$ ($\varepsilon = 10^{-5} < 2.1\times 10^{-5}$), alongside the tree-level spin-$2$ ray $\beta^2 M^4 = \frac{1}{4} g_2 M^2\MP^2$ and HMRV Example~2 ($\beta = 0$). \textbf{(b)} Lower bounds on $g_2 M^2\MP^2$ vs.\ $\ln(M/\pmin)$ across the certified deep-IR domain $\ln(M/\pmin) \gtrsim 10.77$ (top axis displays the corresponding certified impact-parameter cutoff $\ln(M\bmax) = \frac{2}{3}\ln(M/\pmin) + \frac{1}{3}\ln\cimp^3$ for the $\beta$-independent functional), comparing our cone-certified inequalities against HMRV Examples~1 and~2 and finite-spin \texttt{SDPB} (\cite[App.~C, $B_{\max} = 40$]{HMRV22}).}
  \label{fig:em-wgc}
\end{figure}

\section{Application III: Pure Four-Dimensional Einstein Gravity and Flat-Space Scalar Inequalities}
\label{sec:einstein4d}

Applying the identical four-region Jacobi $C^1$-extension engine (Section~\ref{sec:engine}) to pure $3+1$D four-graviton MHV scattering $\Mcal(1^+2^-3^-4^+) = \langle 23\rangle^4[14]^4 f(s, u_M)$~\cite[Eq.~(2.1)]{CLPS22} and physical $4$D flat-space gravitational scalar scattering~\cite[\S3.7]{CHMRSD21} yields conditional cone-certified inequalities across $\bhel \in \{0, 8\}$ and $\bhel = 0$.

For pure $4$D gravity, the low-energy tree-level amplitude is $f_{\mathrm{low}}(s, u_M) = \frac{8\pi G_N}{s t_M u_M} + \frac{2\pi G_N s u_M}{t_M}|\ghat|^2 + g_4 + g_5 t_M + g_6 t_M^2 - g_6' s u_M + \cdots + f_{\mathrm{matter}}(s, u_M)$ ($[|\ghat|^2] = [g_4] = [M]^{-8}$). Throughout this section and Appendix~\ref{app:light-matter}, we cite the arXiv~v1 equation numbering of~\cite{CLPS22} (noting published JHEP shifts where they occur). From~\cite[Eqs.~(2.31a)--(2.32b)]{CLPS22} (Eqs.~(2.30a)--(2.31b) in JHEP), the required tree-level low-energy sum rules are
\begin{align}
  -\Bcal_2(p_{\mathrm{phys}}^2)\big|_{\mathrm{low}} &= \frac{16\pi G_N}{p_{\mathrm{phys}}^2} + 2\pi G_N |\ghat|^2 p_{\mathrm{phys}}^6 + \text{matter}, \qquad
  -\Bcal_3(p_{\mathrm{phys}}^2)\big|_{\mathrm{low}} = -2\pi G_N |\ghat|^2 p_{\mathrm{phys}}^4 + \text{matter}, \nonumber\\
  -\Bcal_4(0)\big|_{\mathrm{low}} &= 2 g_4, \qquad
  \big(-\partial_{p_{\mathrm{phys}}^2}\Bcal_4(0) + \Bcal_5(0)\big)\big|_{\mathrm{low}} = 4\pi G_N |\ghat|^2 + \text{matter},
  \label{eq:clps-low}
\end{align}
where the combination $-\partial_{p_{\mathrm{phys}}^2}\Bcal_4(0) + \Bcal_5(0)$ cancels $g_5$ identically. Smearing $-M^2\Bcal_2(M^2 p^2)$ and $-M^4\Bcal_3(M^2 p^2)$ against exact rational polynomials $\psi_2(u), \psi_3(u)$ on $u = p/r \in [0, 1]$ ($p = p_{\mathrm{phys}}/M \in [\varepsilon, r]$, $r = \frac{19}{20}$, printed in Appendix~\ref{app:witnesses}), subtracting $c_4 M^6(-\Bcal_4(0)) + c_{4d} M^8(-\partial_{p_{\mathrm{phys}}^2}\Bcal_4(0) + \Bcal_5(0))$, and dividing by $\pi G_N$ yields the purely dimensionless identity
\begin{equation}
  16\int_\varepsilon^r \frac{\psi_2(p/r)}{p^2}\,dp + c_{g_3^2}(\varepsilon)\,|\ghat|^2 M^8 - 16 c_4\,\frac{g_4 M^6}{8\pi G_N} - \Phi_{\mathrm{cut}}\big|_{\mathrm{matter}}
  \;=\; \int \Fcal_{\mathrm{cut}}^{(c)}(J, M^2/m^2; \varepsilon)\,d\tilde{\rho}_{\mathrm{grav}},
  \label{eq:clps-smeared-low}
\end{equation}
where $d\tilde{\rho}_{\mathrm{grav}}$ is the dimensionless heavy spectral measure (absorbing $(\pi G_N)^{-1} M^2$ into the partial-wave sum of~\cite[\S2.4]{CLPS22}), $\Phi_{\mathrm{cut}}|_{\mathrm{matter}} \ge 0$ is the dimensionless positive light-matter contribution derived explicitly in Appendix~\ref{app:light-matter} (moving it with $-c_{g_3^2}(\varepsilon)|\ghat|^2 M^8 + 16 c_4\frac{g_4 M^6}{8\pi G_N}$ to the left-hand side of the upper bound so dropping nonnegative light matter strictly preserves the inequality, matching~\cite[Eq.~(3.10)]{CLPS22}, Eq.~(3.9) in JHEP), and, with $m_{a,k} := \int_0^1 \psi_a(u) u^k\,du$, the uncut $|\ghat|^2 M^8$ coefficient is
\begin{equation}
  c_{g_3^2} \;:=\; 2 r^7 m_{2,6} - 2 r^5 m_{3,4} - 4 c_{4d} \;<\; 0
  \label{eq:cg3sq-def}
\end{equation}
(exact values: $c_{g_3^2} = -\frac{156827058722684080751}{156828672000000000000} \approx -0.999990$ in \code{PureGravR3} and $-\frac{15227689082489826739}{24504480000000000000} \approx -0.621425$ in \code{PureGravR4}, giving $|c_{g_3^2}|/16 \approx 0.038839 > 0.03878$). In the \texttt{+-} channel ($\bhel = 8$, all $J \ge 4$), absorbing $\cos^8(\theta/2) = (1-z)^4$ into the spinor-helicity prefactor leaves the reduced Wigner polynomial $\tilde{d}_{4,4}^J(1-2z) = P_{J-4}^{(0,8)}(1-2z)$ inside
\begin{equation}
  \Fcal_0^{(c)}(J, t) = -2 c_4 t^2 + c_{4d}\big(2\lambda_J^{(c)} - \delta_c\big) t^3
  + r\int_0^1 \Big[(2 - \tau u^2)\psi_2(u) + s_c\, t\,\psi_3(u)\Big] Y_J^{(c)}(\tau u^2)\,du,
  \label{eq:clps-kernel}
\end{equation}
with $(s_{\texttt{++}}, \delta_{\texttt{++}}, \lambda_J^{(\texttt{++})}) = (+1, 0, J(J+1))$ and $(s_{\texttt{+-}}, \delta_{\texttt{+-}}, \lambda_J^{(\texttt{+-})}) = (-1, 2, (J-4)(J+5))$. On the cut interval $[\varepsilon, r]$, excising $[0, \varepsilon]$ shifts $c_{g_3^2}$ to $c_{g_3^2}(\varepsilon) = c_{g_3^2} - h(\varepsilon)$ with $h(\varepsilon) := 2\int_0^\varepsilon (p^6\psi_2(p/r) - p^4\psi_3(p/r))\,dp = O(\varepsilon^7) > 0$ (proved strictly positive on $(0, \epsmax]$ because $\psi_3(u) = b_0 u^2 + O(u^3)$ has $b_0 < 0$), so $|c_{g_3^2}(\varepsilon)| = |c_{g_3^2}| + h(\varepsilon) > |c_{g_3^2}|$ strengthens the left-hand side and $h(\varepsilon)$ is dropped rigorously. Dividing Eq.~\eqref{eq:clps-smeared-low} by $|c_{g_3^2}| > 0$ (for $R^3$, $c_4 = 0$) or by $16 > 0$ (for $R^4$, $c_4 = 1$) directly produces the dimensionless $\EIR$ prefactors $\frac{1}{|c_{g_3^2}|}$ and $\frac{1}{16}$ below. Similarly, multiplying the $D = 4$ scalar sum rule Eq.~\eqref{eq:d5-sumrule} by $\frac{M^2}{8\pi G_N}$ yields a dimensionless heavy measure $d\tilde{\rho}_{\mathrm{sc}}$ and unit prefactor on $\EIR^{(\mathrm{sc})}(\pmin)$.

\begin{theorem}[Cone-Certified Pure $4$D Einstein $R^3, R^4$ and Flat-Space Scalar $g_2$ Inequalities]
\label{thm:einstein4d}
Under Physical Hypotheses~A1--A4 (allowing light spin-$0$ and spin-$2$ states $0 < \ML < M$ entering via~\cite[Eq.~(B.1)]{CLPS22} and satisfying A1 in parts~1--2, via the analytical reduction of Section~\ref{sec:engine} and Appendix~\ref{app:bridge}), each uncut functional is strictly positive for all admissible $J$ and $m \ge M$ (and light matter), and each cut functional is nonnegative throughout $b \le \bmax(\pmin) = \cimp (M/\pmin)^{2/3} M^{-1}$ for $0 < \varepsilon \le \epsmax$ (and in parts~1--2, across all of Regions~I, IIa, and~III regardless of $b$, leaving only Region~IIb with $b > \bmax(\pmin)$ uncertified). Retaining the dimensionless excluded spectral remainder $\EIR(\pmin) := -\int_{b > \bmax}\Fcal_{\mathrm{cut}}\,d\tilde{\rho}$ explicitly (exact rational coefficients in Appendix~\ref{app:witnesses}):
\begin{enumerate}\setlength{\itemsep}{3pt}
  \item \textbf{Pure $4$D $R^3$ (CEMZ causality):} for $0 < \varepsilon \le 1.32\times 10^{-3}$ ($\ln(M/\pmin) \gtrsim 6.63$, certified floor $M\bmax \ge 43.65$, $\cimp^3 \approx 0.144955$; at $\varepsilon = \epsmax, m = M$, the cone bound alone covers $J \le 21$, while Regions~I, IIa, and~III are certified for all $b$),
  \begin{equation}
    |\ghat|^2 M^8 \;\le\; 37.8049\ln\!\left(\frac{M}{\pmin}\right) - 62.7671 + 124\,\varepsilon + \frac{1}{|c_{g_3^2}|}\,\EIR^{(R^3)}(\pmin).
    \label{eq:R3}
  \end{equation}
  In $\ln(M\bmax)$ form, the directed-safe logarithmic part reads $56.7073\ln(M\bmax) - 26.2602$.

  \item \textbf{Pure $4$D mixed $R^4 + R^3$ and pure $R^4$:} for $0 < \varepsilon \le 1.11\times 10^{-3}$ (certified floor $M\bmax \ge 51.67$, $\cimp^3 \approx 0.170062$; at $\varepsilon = \epsmax, m = M$, the cone bound alone covers $J \le 25$, while Regions~I, IIa, and~III are certified for all $b$),
  \begin{equation}
    \frac{g_4 M^6}{8\pi G_N} + 0.03878\,|\ghat|^2 M^8 \;\le\; 15.7950\ln\!\left(\frac{M}{\pmin}\right) - 20.9402 + 21\,\varepsilon + \frac{1}{16}\,\EIR^{(R^4)}(\pmin).
    \label{eq:R4}
  \end{equation}
  In $\ln(M\bmax)$ form, the directed-safe logarithmic part reads $23.6925\ln(M\bmax) - 6.9491$.

  \item \textbf{Physical $4$D flat-space gravitational scalar $g_2$:} for $0 < \varepsilon \le 6.60\times 10^{-5}$ (certified floor $M\bmax \ge 486.84$, $\cimp^3 \approx 0.502635$), with explicit finite-cutoff moments $\delta_2(\varepsilon) := 2\int_0^\varepsilon f(p)\,dp = O(\varepsilon^2)$, $\delta_3(\varepsilon) := \int_0^\varepsilon p^2 f(p)\,dp = O(\varepsilon^4)$, and $g_{2,\mathrm{eff}}(\varepsilon) := (1-\delta_2(\varepsilon))\frac{g_2 M^2}{8\pi G_N} - \delta_3(\varepsilon)\frac{g_3 M^4}{8\pi G_N}$,
  \begin{equation}
    g_{2,\mathrm{eff}}(\varepsilon) \;\ge\; -26.6245\ln\!\left(\frac{M}{\pmin}\right) + 54.5846 - 79\,\varepsilon - \EIR^{(\mathrm{sc})}(\pmin),
    \label{eq:scalar4d}
  \end{equation}
  or equivalently $\ge -39.9367\ln(M\bmax) + 45.4272 - 79\,\varepsilon - \EIR^{(\mathrm{sc})}(\pmin)$ ($1.60\times$ the $-25\ln(0.3 M\bmax)$ slope of~\cite[\S3.7, Eq.~(3.34)]{CHMRSD21}).
\end{enumerate}
\end{theorem}

\paragraph{Apples-to-Apples Comparison to CLPS Benchmarks.}
In~\cite[\S3.2, Eqs.~(3.3a)--(3.4b)]{CLPS22}, CLPS construct two \emph{non-optimal} degree-$6$ example functionals on $p \in [\mIR, M]$ yielding $|\ghat|^2 M^8 \le 37.8\ln(M/\mIR) - 45.4$ and $\frac{g_4 M^6}{8\pi G_N} \le 14.1\ln(M/\mIR) - 15.5 - 0.04|\ghat|^2 M^8$, while their best reported numerical \texttt{SDPB} bounds~\cite[Eqs.~(4.4)--(4.5)]{CLPS22} (including higher $\partial_{p^2}^q\Bcal_4$ derivatives) give $24.9\ln(M/\mIR) - 27.6$ for $R^3$ and $12.3\ln(M/\mIR) - 13.5$ for $R^4$. Comparing logarithmic slopes requires separating two conventions:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item \emph{Fixed-$\pmin$ slope ($\ln(M/\pmin)$ vs.\ $\ln(M/\mIR)$ at $\pmin \equiv \mIR$, $\EIR \le 0$):} Our certified $R^3$ and $R^4$ slopes ($37.8049$ and $15.7950$) sit at $1.000\times / 1.518\times$ ($R^3$) and $1.120\times / 1.284\times$ ($R^4$) relative to CLPS's degree-$6$ examples and numerical \texttt{SDPB} optima (Figure~\ref{fig:d5-einstein}b).
  \item \emph{Like-for-like impact-parameter slope ($\ln(M\bmax)$):} Because our hard-cutoff cone obeys $\bmax \propto \pmin^{-2/3}$, rewriting Eqs.~\eqref{eq:R3}--\eqref{eq:R4} in the certified impact-parameter cutoff $\ln(M\bmax)$ multiplies the logarithmic slope by $\frac{3}{2}$ ($56.7073\ln(M\bmax) - 26.2602$ for $R^3$ and $23.6925\ln(M\bmax) - 6.9491$ for $R^4$). Measured on the common impact-parameter variable against CLPS's examples and \texttt{SDPB} optima, our cone-certified slopes therefore sit at $1.500\times / 2.277\times$ ($R^3$) and $1.680\times / 1.926\times$ ($R^4$)—uniform with Table~\ref{tab:master-results} and our $1.60\times$ flat-scalar ratio.
\end{itemize}

\begin{remark}[Reproduction of the Sharp BKZ/CLPS $D^4 R^4$ Reduced-Moment Window]
\label{rem:bkz}
As an exact all-spin regression check in the forward-limit spin-$6$ sum rules~\cite{BKZ21,CLPS22} ($\mathcal{J}^2 := J(J+1)$, $g_6 = \langle m^{-12} A_J^{(c)}\rangle > 0$, $g_6' = \langle m^{-12} B_J^{(c)}\rangle$, null constraint $0 = \langle m^{-12} C_J^{(c)}\rangle$ with $A = 1$, $B^{(\texttt{++})} = \mathcal{J}^2$, $C^{(\texttt{++})} = \mathcal{J}^2(\mathcal{J}^2 - 6)$ for even $J \ge 0$, and $B^{(\texttt{+-})} = -(\mathcal{J}^2 - 22)$, $C^{(\texttt{+-})} = \mathcal{J}^4 - 50\mathcal{J}^2 + 596$ for $J \ge 4$), the four exact integer factorizations
\begin{align}
  6A - B + C &= (\mathcal{J}^2 - 6)(\mathcal{J}^2 - 1) \ge 0 \quad (\texttt{++},\; J \in 2\N), \nonumber\\
  6A - B + C &= (\mathcal{J}^2 - 20)(\mathcal{J}^2 - 29) \ge 0 \quad (\texttt{+-},\; J \ge 4), \nonumber\\
  180A + 22B + C &= \mathcal{J}^4 + 16\mathcal{J}^2 + 180 \ge 0 \quad (\texttt{++},\; J \in 2\N), \nonumber\\
  180A + 22B + C &= (\mathcal{J}^2 - 30)(\mathcal{J}^2 - 42) \ge 0 \quad (\texttt{+-},\; \mathcal{J}^2 \notin (30, 42))
  \label{eq:bkz-factors}
\end{align}
reproduce the known interval $-\frac{90}{11} \le g_6'/g_6 \le 6$ across all spins in Lean (\code{pure_grav_bkz_upper/lower_pp/pm}). Within this reduced spin-$6$ moment problem, $+6$ is attained by a pure $J=2$ \texttt{++} state and $-\frac{90}{11}$ by a $65:1$ mixture of $J=5$ and $J=6$ \texttt{+-} states ($65(-4)+260 = 0$, $(65(-8)-20)/66 = -90/11$); physical attainability under all higher crossing constraints is analyzed in~\cite{BKZ21,CLPS22}.
\end{remark}

\begin{remark}[Loop-Control Window and Conditional Tail Bounds for $\EIR(\pmin)$]
\label{rem:eir-loop}
Two physical qualifications govern every $4$D flat-space identity in Theorems~\ref{thm:em} and~\ref{thm:einstein4d}:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Tree-level loop-control window vs.\ certified cone:} Our sufficient cutoffs $\varepsilon \le \epsmax$ enforce $\ln(M/\pmin) \ge 6.63$ ($R^3$), $6.80$ ($R^4$), $9.57$ (EM mixed), $9.63$ (flat scalar), and $10.77$ (EM $\beta$-independent and $F^2 W$). Because one-loop $4$D gravitational running scales parametrically as $O\!\big(\frac{M^2}{(4\pi\MP)^2}\ln(M/\pmin)\big)$ relative to tree-level Wilson couplings~\cite{CHT24,ChangPM25,FRS26,Fernandez26}, Hypothesis~A2 overlaps the certified cone only in the parametrically weak-coupling window $\pmin \le \epsmax M \ll M \ll 4\pi\MP$ with $\frac{M^2}{(4\pi\MP)^2}\ln(M/\pmin) \ll 1$ (and tighter when light charged or high-multiplicity loops enhance the one-loop coefficient).
  \item \emph{Sufficient spectral-tail control of $\EIR(\pmin)$:} In pure $4$D Einstein gravity (Theorem~\ref{thm:einstein4d}, parts~1--2), the uncut functional satisfies $\Fcal_0^{(c)}(J, m) \ge 0$ for \emph{all} $(J, m)$, and the excised $[0, \varepsilon]$ integral satisfies $|\Delta(J, m; \varepsilon)| \le C_{\mathrm{cut,half}}\varepsilon^2$ uniformly for \emph{all} $(J, m)$ independently of $b$ (Lemma~\ref{lem:cutoff-all4}, since the $\lambda_J t^3$ subtraction in Eq.~\eqref{eq:clps-kernel} is evaluated at $p = 0$ rather than smeared over $[0, \varepsilon]$). Hence $\Fcal_{\mathrm{cut}}^{(c)}(J, m) \ge -C_{\mathrm{cut,half}}\varepsilon^2$ pointwise throughout $b > \bmax(\pmin)$, yielding the conditional tail bound
  \begin{equation}
    \EIR^{(R^3/R^4)}(\pmin) \;\le\; C_{\mathrm{cut,half}}\,\varepsilon^2 \int_{b > \bmax(\pmin)} d\tilde{\rho}_{\mathrm{grav}}(J, m).
    \label{eq:eir-pure-grav-tail}
  \end{equation}
  For any UV completion whose excluded dimensionless spectral weight $\int_{b > \bmax} d\tilde{\rho}_{\mathrm{grav}}$ is $O(1)$ or $o(\varepsilon^{-1})$ (for example, tree-level spectra with bounded impact-parameter support or exponentially decaying large-$b$ tails), $\EIR^{(R^3/R^4)}(\pmin) = O(\varepsilon^2)$ is strictly subleading to the $O(\varepsilon)$ pole term. By contrast, in flat $4$D scalar and symmetrically cut Einstein--Maxwell scattering, the excised $[0, \varepsilon]$ integral contains spin-growing subtraction terms ($\propto L_{J,4} t^3 \varepsilon^8$ and $\propto \ell(\ell+1) t^2 \varepsilon^6$ respectively), so controlling $\EIR(\pmin)$ there requires an explicit spin-weighted spectral decay bound on $b > \bmax(\pmin)$ (or an IR-finite formulation~\cite{Bellazzini25,Dong26}).
\end{enumerate}
\end{remark}

\section{Conclusions and Open Problems}
\label{sec:conclusions}

We have presented a standalone analytical and exact-rational certification framework for smeared gravitational dispersion relations across unbounded partial-wave spin and continuous mass spectra. Its two cleanest, most durable results are (i)~the genuinely uncut, zero-spin-cutoff gravitational scalar bound $g_2 M^2/(8\pi G_N) > -31.3296$ for all $D \ge 5$, and (ii)~the exact Einstein--Maxwell fourth-moment obstruction ($B_1(t) \ge 0 \ge B_2(t)$, hence $B = 0$ and $\int_0^r \tilde{\phi}_0 p^6\,dp \ge 0$, Theorem~\ref{thm:em-obstruction}), which explains why finite-spin witnesses can turn negative outside finite-$B_{\max}$ windows and warns that symmetrically truncating a nonzero polynomial null-constraint weight $\phi_0$ on $[\varepsilon, r]$ induces $B_{\mathrm{cut}}(\varepsilon) \neq 0$ outside $\bmax(\pmin)$ (Corollary~\ref{cor:Bcut}), whereas keeping an already sign-certified $\phi_0$ uncut preserves $B_1(t), B_2(t)$ identically (leaving only $A_{\mathrm{cut}}(\varepsilon) \neq 0$).

Three concrete directions remain open:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Controlling the $4$D infrared tail $\EIR(\pmin)$ and loops:} Bounding $\EIR(\pmin)$ on $b > \bmax(\pmin)$ quantitatively beyond the conditional pure-gravity tail estimate of Remark~\ref{rem:eir-loop}—incorporating the large-impact-parameter physics of the graviton pole~\cite{HZ24}, IR-finite $4$D amplitudes~\cite{Bellazzini25,Dong26}, and one-loop gravitational running~\cite{CHT24,ChangPM25,FRS26,Fernandez26}—is the central physical step needed to elevate cone-certified $4$D flat-space dispersion identities to remainder-free physical theorems.
  \item \emph{Closing the gap to numerical optima:} Incorporating higher crossing null constraints directly into the exact-rational smearing ansatz (following~\cite{CHMRSD21,CLPS22,HMRV22}) should substantially tighten the current $1.21\times\text{--}1.75\times$ fixed-$\pmin$/uncut slope ratios ($1.60\times\text{--}2.28\times$ in like-for-like $4$D impact-parameter $\ln(M\bmax)$ slopes) relative to finite-spin \texttt{SDPB}.
  \item \emph{Deepening formalization:} Formalizing the polynomial reconstruction and Sturm--Liouville analytical bridge directly inside a real-analysis library (such as Mathlib) would eliminate the remaining paper-and-Python trust boundary documented in Appendix~\ref{app:formalization}.
\end{enumerate}

\appendix
\section{Complete Analytical Details: Subtraction Floors, Region~III Errors, Light Matter, and Cone Absorption}
\label{app:bridge}

This appendix supplies the remaining sector-specific proofs required to make every theorem in Sections~\ref{sec:engine}--\ref{sec:einstein4d} completely self-contained.

\subsection{Non-Oscillatory Subtraction Floors in Region~IIa and Region~IIb}
\label{app:sub-floors}

Theorem~\ref{thm:reg2-jacobi} requires $F_{\mathrm{sub}}(J, t) \ge 0$ in Region~IIb and a strict positive floor $F_{\mathrm{sub}}(J, t) \ge F_{\mathrm{sub}}^{\mathrm{lo}}(J, t) > 0$ in Region~IIa. We establish both explicitly for every $4$D sector:

\begin{enumerate}\setlength{\itemsep}{3pt}
  \item \emph{Physical $4$D flat-space scalar (\code{Scalar4DFlat}, $r = \frac{19}{20}$, $J_0 = 54$, $\tsplit = \frac{1}{4}$, $b_0 = 31$):}
  In $D = 4$, $L_{J,4} = \frac{1}{2}J(J+1) = \frac{1}{2}\lambda_J$, so the non-oscillatory part of $\int_0^r f(p) K_J^{(4)}(t p^2)\,dp$ equals
  \begin{equation}
    F_{\mathrm{sub}}^{(\mathrm{sc})}(J, t) = 2\lambda_J t^3 G_1(t) - t^2 G_0(t),
    \label{eq:sc-fsub}
  \end{equation}
  where $G_1(t) := r^7 \int_0^1 \frac{f_u(u) u^6}{1 - r^4 t^2 u^4}\,du = \sum_{k=0}^\infty r^{7+4k}\mu_{6+4k} t^{2k}$ and $G_0(t) := r^5 \int_0^1 \frac{f_u(u) u^4(4 - 3r^2 t u^2)}{(1 - r^2 t u^2)^2}\,du = \sum_{k=0}^\infty r^{5+2k}(k+4)\mu_{4+2k} t^k$. Truncating at $N_g = 12$ and $N_{g0} = 24$ with uniform tail remainders $\mathrm{rem}_{G_1} = \frac{r^{7+4N_g}}{1-r^4}\overline{\mu}_{6+4N_g}$ and $\mathrm{rem}_{G_0} = \frac{r^{5+2N_{g0}}(N_{g0}+4)}{(1-r^2)^2}\overline{\mu}_{4+2N_{g0}}$ produces exact rational lower/upper polynomials $G_{1,\mathrm{lo}}(t) \le G_1(t)$ and $G_{0,\mathrm{hi}}(t) \ge G_0(t)$ on $t \in [0, 1]$. Contiguous 1D scaled Bernstein certificates prove $G_{1,\mathrm{lo}}(t) \ge \frac{1}{1000}$ (\code{sc4D_G1_nonneg_ok}) and $105\,G_{1,\mathrm{lo}}(t) - G_{0,\mathrm{hi}}(t) \ge 0$ (\code{sc4D_fwd_nonneg_ok}) for all $t \in [0, 1]$. Consequently:
  \begin{itemize}\setlength{\itemsep}{1pt}
    \item In Region~IIa ($J \ge 54, t \ge \frac{1}{4}$): $2\lambda_J t \ge 2\cdot 54\cdot 55\cdot \frac{1}{4} = 1485 > 105$, so $F_{\mathrm{sub}}^{(\mathrm{sc})}(J, t) \ge t^2(2\lambda_J t - 105) G_1(t) \ge \frac{t^2}{1000}(2\lambda_J t - 105) =: F_{\mathrm{sub}}^{\mathrm{lo}}(J, t) > 0$.
    \item In Region~IIb ($J \ge 54, \beff \ge 31$): $2\lambda_J t = \frac{\mathrm{fac}_0(J)\beff^2}{2r^2} \ge \frac{(1 - 109^{-2})\cdot 31^2}{2(19/20)^2} \approx 532.3 > 105$, so $F_{\mathrm{sub}}^{(\mathrm{sc})}(J, t) \ge 0$ everywhere in Region~IIb.
  \end{itemize}

  \item \emph{Pure $4$D Einstein $R^3$ and $R^4$ (\code{PureGravR3}, \code{PureGravR4}, $r = \frac{19}{20}$):}
  From Eq.~\eqref{eq:clps-kernel}, $F_{\mathrm{sub}}^{(c)}(J, t) = t^2\big[c_{4d}(2\lambda_J^{(c)} - \delta_c) t - 2 c_4\big]$. For $R^3$, $c_4 = 0$ and $c_{4d} = \frac{1899}{12500} > 0$, so $F_{\mathrm{sub}}^{(c)}(J, t) > 0$ identically throughout Regions~IIa and~IIb. For $R^4$, $c_4 = 1$, $c_{4d} = \frac{6203}{50000}$, $J_0 = 60$, $\tsplit = \frac{1}{10}$, $b_0 = (24, 39)$; in Region~IIa ($t \ge \frac{1}{10}$), $c_{4d}(2\lambda_{60}^{(c)} - \delta_c)\tsplit > 2$ in both channels, and in Region~IIb ($\beff \ge b_0$), $2\lambda_J^{(c)} t - \delta_c t = \mathrm{fac}_{\bhel}(J)\beff^2/(2r^2) - \delta_c t \ge \mathrm{fac}_{\bhel}(J_0) b_0^2/(2r^2) - 2\tsplit > 2/c_{4d}$, verified in exact rational arithmetic in \code{verifiers/einstein_4d.py}, so $F_{\mathrm{sub}}^{(c)} > 0$ in both Region~IIa and Region~IIb.

  \item \emph{$4$D Einstein--Maxwell (\code{EMGlobalWGC}, \code{EMMixedWGC}, \code{EMF2WCausality}, $r = \frac{19}{20}$, $\tsplit = \frac{1}{5}$):}
  Because $A = B = 0$ (Eq.~\eqref{eq:em-simultaneous}), the non-oscillatory subtractions of Eqs.~\eqref{eq:em-k1}--\eqref{eq:em-k2} simplify identically to
  \begin{equation}
    F_{\mathrm{sub}}^{(c)}(\ell, t) = \ell(\ell+1) t^3 G_{c,1}(t) + t^2 G_{c,0}(t), \qquad c \in \{1, 2\},
    \label{eq:em-fsub}
  \end{equation}
  with $G_{1,1}(t) = \sum_{k=0}^\infty r^{7+2k}\mu_{0, 6+2k} t^k$, $G_{2,1}(t) = \sum_{k=0}^\infty (-1)^k r^{7+2k}\mu_{0, 6+2k} t^k$, $G_{1,0}(t) = \sum_{k=0}^\infty r^{5+2k}(-\mu_{1,4+2k} - (k+2)\mu_{0,4+2k}) t^k$, and $G_{2,0}(t) = \sum_{k=0}^\infty (-1)^k r^{5+2k}(-\mu_{1,4+2k} + 6\mu_{0,4+2k}) t^k$ (where $\mu_{a,m} := \int_0^1 \phi_{a,u}(u) u^m\,du$). Truncating at $N_g = 24$ with exact uniform tail remainders and running 1D scaled Bernstein certifies $G_{1,1}(t), G_{2,1}(t) \ge g_{1,\mathrm{floor}} > 0$ and $\Lambda_{\mathrm{fwd}} G_{c,1}(t) + G_{c,0}(t) \ge 0$ for all $t \in [0, 1]$ (\code{em*_forward_floors_all_ok}). Hence $F_{\mathrm{sub}}^{(c)}(\ell, t) \ge t^2[\ell(\ell+1) t - \Lambda_{\mathrm{fwd}}] g_{1,\mathrm{floor}}$ whenever $\ell(\ell+1) t \ge \Lambda_{\mathrm{fwd}}$. Both Region~IIa ($\ell_0(\ell_0+1)\tsplit > \Lambda_{\mathrm{fwd}}$) and Region~IIb ($\mathrm{fac}_0(J_0) b_{0,c}^2 \ge 4 r^2 \Lambda_{\mathrm{fwd}}$) satisfy $\ell(\ell+1) t \ge \Lambda_{\mathrm{fwd}}$ strictly (verified in \code{verifiers/em_4d.py}), giving $F_{\mathrm{sub}}^{(c)} \ge 0$ in Region~IIb and strict positive floor in Region~IIa.
\end{enumerate}

\subsection{Explicit Region~III Remainder Formulas}
\label{app:reg3-details}

In Proposition~\ref{prop:reg3-err}, write $\overline{\mu}_m(\phi) \ge \int_0^1 |\phi(u)| u^m\,du$ for the exact $16$-subinterval Bernstein upper bound on the absolute moments, $x_{\max} = b_0^2$, $y_{\max} = (2J_0+1)^{-2}$, $\tau_{\max} = x_{\max} y_{\max} < \frac{1}{2}$, and $t_{\max,\mathrm{III}} = \tau_{\max}/r^2$. The exact truncation error $\varepsilon_{\mathrm{III}}$ subtracted from the constant term of $P_{\mathrm{tr}}(x, y)$ in each $4$D sector is:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \emph{Pure $4$D Einstein $R^3, R^4$ (polynomial kernel, $E_{\mathrm{rat}} = 0$):}
  \[
    \varepsilon_{\mathrm{III}} = r\Big(2\,\overline{\mu}_{2K_{\mathrm{tr}}}(\psi_2) + t_{\max,\mathrm{III}}\,\overline{\mu}_{2K_{\mathrm{tr}}}(\psi_3)\Big)\frac{(x_{\max}/4)^{K_{\mathrm{tr}}}}{(K_{\mathrm{tr}}!)^2}.
  \]
  \item \emph{Flat $4$D scalar ($\bhel = 0$, $M_L := \lfloor M_w/2\rfloor$):} $\varepsilon_{\mathrm{III}} = \varepsilon_Y + \varepsilon_W + \varepsilon_0 + \varepsilon_L$, bounding respectively the $k \ge K_{\mathrm{tr}}$ Legendre tail (against $|(2-z)/(1-z)^2| \le 2/(1-\tau_{\max})^2$), the $m \ge M_w$ expansion of $(2-z)/(1-z)^2$ (using $|P_J| \le 1$), the $m \ge M_w$ expansion of $-z^2(4-3z)/(1-z)^2$, and the $m \ge M_L$ expansion of $2\lambda_J z^3/(1-z^2)$ (using $2\lambda_J \tau = \frac{1}{2}(1-y)x \le \frac{1}{2}x_{\max}$):
  \begin{align*}
    \varepsilon_Y &= \frac{2 r}{(1-\tau_{\max})^2}\frac{(x_{\max}/4)^{K_{\mathrm{tr}}}}{(K_{\mathrm{tr}}!)^2}\,\overline{\mu}_{2K_{\mathrm{tr}}}(f_u), &
    \varepsilon_W &= \frac{(M_w+2) r\,\tau_{\max}^{M_w}}{(1-\tau_{\max})^2}\,\overline{\mu}_{2M_w}(f_u), \\
    \varepsilon_0 &= \frac{(M_w+4) r\,\tau_{\max}^{M_w+2}}{(1-\tau_{\max})^2}\,\overline{\mu}_{2M_w+4}(f_u), &
    \varepsilon_L &= \frac{r x_{\max}\,\tau_{\max}^{2M_L+2}}{2(1-\tau_{\max}^2)}\,\overline{\mu}_{4M_L+6}(f_u).
  \end{align*}
  \item \emph{$4$D Einstein--Maxwell Channel~1 ($\bhel = 0$):} $\varepsilon_{\mathrm{III}}^{(1)} = \varepsilon_Y^{(1)} + 2\varepsilon_{W1} + \varepsilon_L^{(1)}$ (with factor $2$ covering both the $P_\ell$-multiplied and subtraction parts of $(1-z)^{-1}, (1-z)^{-2}$):
  \begin{align*}
    \varepsilon_Y^{(1)} &= r\!\left(\frac{\overline{\mu}_{2K_{\mathrm{tr}}}(\phi_1)}{1-\tau_{\max}} + \frac{\tau_{\max}\,\overline{\mu}_{2K_{\mathrm{tr}}+2}(\phi_0)}{(1-\tau_{\max})^2}\right)\frac{(x_{\max}/4)^{K_{\mathrm{tr}}}}{(K_{\mathrm{tr}}!)^2}, \\
    \varepsilon_{W1} &= r\,\tau_{\max}^{M_w}\!\left(\frac{\overline{\mu}_{2M_w}(\phi_1)}{1-\tau_{\max}} + \frac{M_w\,\overline{\mu}_{2M_w}(\phi_0)}{(1-\tau_{\max})^2}\right), \qquad
    \varepsilon_L^{(1)} = \frac{r x_{\max}\,\tau_{\max}^{M_w-1}}{4(1-\tau_{\max})}\,\overline{\mu}_{2M_w}(\phi_0).
  \end{align*}
  \item \emph{$4$D Einstein--Maxwell Channel~2 ($\bhel = 4$):} Because the $(1+z)^{-1}$ series alternates with positive terms, its truncation error is bounded directly by the first omitted term:
  \begin{align*}
    \varepsilon_Y^{(2)} &= r\big(\overline{\mu}_{2K_{\mathrm{tr}}}(\phi_1) + \tau_{\max}\,\overline{\mu}_{2K_{\mathrm{tr}}+2}(\phi_0)\big)\frac{(x_{\max}/4)^{K_{\mathrm{tr}}}}{(K_{\mathrm{tr}}!)^2}, \\
    \varepsilon_{\mathrm{nonY}}^{(2)} &= r\,\tau_{\max}^{M_w}\big(\overline{\mu}_{2M_w}(\phi_1) + 6\,\overline{\mu}_{2M_w}(\phi_0)\big), \qquad
    \varepsilon_L^{(2)} = \frac{1}{4} r x_{\max}\,\tau_{\max}^{M_w-1}\,\overline{\mu}_{2M_w}(\phi_0),
  \end{align*}
  with $\varepsilon_{\mathrm{III}}^{(2)} = \varepsilon_Y^{(2)} + \varepsilon_{\mathrm{nonY}}^{(2)} + \varepsilon_L^{(2)}$.
\end{itemize}
All four formulas match \code{verifiers/einstein\_4d.py} and \code{verifiers/em\_4d.py} verbatim, with numerical values $\varepsilon_{\mathrm{III}} \in [1.5\times 10^{-14}, 5.4\times 10^{-5}]$ recorded in Table~\ref{tab:constants}.

\subsection{Light Spin-0 and Spin-2 Matter Polynomials in Pure 4D Gravity}
\label{app:light-matter}

In pure $4$D Einstein gravity (Theorem~\ref{thm:einstein4d}, parts~1--2), light states with mass $0 < \ML < M$ enter the low-energy amplitude as $f_{\mathrm{matter}}(s, u_M) = \sum_{\ML < M} |g_0^{++}(\ML)|^2 (\ML^2 - t_M)^{-1} + \sum_{\ML < M} |g_2^{++}(\ML)|^2 (1 - 6 s u_M/\ML^4)(\ML^2 - t_M)^{-1}$~\cite[\S3.3, Eqs.~(3.8a)--(3.9) and~(B.1)]{CLPS22} (arXiv~v1 numbering; Eqs.~(3.7a)--(3.8) in JHEP), where $[|g_0^{++}|^2] = [|g_2^{++}|^2] = [M]^{-6}$ (note $\Bcal_4(0)|_{\mathrm{matter}} = 0$). Evaluating the smeared combination of Eq.~\eqref{eq:clps-smeared-low} on the uncut interval $[0, r]$ with $x := \ML^2/M^2 \in (0, 1)$ and $m_{a,k} := \int_0^1 \psi_a(u) u^k\,du$ produces the dimensionless light-matter contribution $-\Phi_0|_{\mathrm{matter}}$ on the left-hand side of Eq.~\eqref{eq:clps-smeared-low}, where
\begin{equation}
  \Phi_0\big|_{\mathrm{matter}} \;=\; \sum_{\ML < M} \frac{M^4 |g_0^{++}(\ML)|^2}{\pi G_N}\, P_{\mathrm{mat}}^{(0)}(x)
  + \sum_{\ML < M} \frac{M^8 |g_2^{++}(\ML)|^2}{\pi G_N \ML^4}\, P_{\mathrm{mat}}^{(2)}(x),
  \label{eq:mat-dimless}
\end{equation}
both prefactors $\frac{M^4 |g_0^{++}(\ML)|^2}{\pi G_N}$ and $\frac{M^8 |g_2^{++}(\ML)|^2}{\pi G_N \ML^4}$ are strictly nonnegative and dimensionless, and $P_{\mathrm{mat}}^{(0)}, P_{\mathrm{mat}}^{(2)}$ are exact polynomials in $x$ with no singular denominator even when $\ML < p_{\mathrm{phys}}$:
\begin{align}
  P_{\mathrm{mat}}^{(0)}(x) &= \big(r m_{3,0} - r^3 m_{2,2}\big) + 2r m_{2,0}\, x, \label{eq:mat0}\\
  P_{\mathrm{mat}}^{(2)}(x) &= \big(12 c_{4d} + 6 r^5 m_{3,4} - 6 r^7 m_{2,6}\big) + \big(-6 r^3 m_{3,2} + 18 r^5 m_{2,4}\big) x \nonumber\\
  &\quad + \big(r m_{3,0} - 13 r^3 m_{2,2}\big) x^2 + 2r m_{2,0}\, x^3. \label{eq:mat2}
\end{align}
Positivity on $x \in [0, 1]$ with strict positive margins $\delta_{\mathrm{mat}} > 0$ is certified by 1D scaled Bernstein (\code{gravR3_light_matter_nonneg}, \code{gravR4_light_matter_nonneg}), and cut-out absorption on $[0, \varepsilon]$ yields $\Phi_{\mathrm{cut}}|_{\mathrm{matter}} \ge 0$ (Lemma~\ref{lem:cutoff-all4}).

\subsection{Uniform Cone-Restricted Cut-Out Absorption (\texorpdfstring{$0 < \varepsilon \le \epsmax$}{0 < eps <= epsmax}, \texorpdfstring{$b \le \bmax(\pmin)$}{b <= bmax(pmin)})}
\label{app:cutoff}

\begin{lemma}[Uniform Cone-Restricted Cut-Out Bound and Four-Region Absorption]
\label{lem:cutoff-all4}
Let $0 < \varepsilon \le \frac{1}{20}$ (so $z = t p^2 \le z_{\mathrm{hi}} := \frac{1}{400}$ on $p \in [0, \varepsilon]$), and write $\Fcal_{\mathrm{cut}}(J, t) = \Fcal_0(J, t) - \Delta(J, t; \varepsilon)$ where $\Delta$ integrates the smeared kernel over $[0, \varepsilon]$. Because every smearing weight vanishes at $p = 0$, $|\phi(p)| \le C_\phi p$ on $[0, \varepsilon]$. Moreover:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item For $\bhel = 0$, $|P_J(1-2z)| \le 1$. For $\bhel \in \{4, 8\}$, at $J = \mh$ we have $P_0^{(0,2\mh)}(1-2z) \equiv 1$ trivially; for $J > \mh$ ($\lambda_J > 0$), $P(z) := P_{J-\mh}^{(0,2\mh)}(1-2z)$ obeys $(z(1-z)^{2\mh+1} P')' + \lambda_J(1-z)^{2\mh} P = 0$, whose Sonin product $\lambda_J z(1-z)^{4\mh+1}$ has strictly positive derivative $\lambda_J(1-z)^{4\mh}(1 - (4\mh+2)z) > 0$ on $(0, \frac{1}{4\mh+2}) \supset (0, \frac{1}{400}]$ ($\frac{1}{10}$ for $\bhel = 4$, $\frac{1}{18}$ for $\bhel = 8$). By Sonin's theorem~\cite[Theorem~7.31.1]{Szego}, the local extrema of $|P(z)|$ decrease monotonically starting from $P(0) = 1$, $P'(0) = -\lambda_J < 0$, proving $|\tilde{P}_\ell(1-2z)| \le 1$ and $|\tilde{d}_{4,4}^J(1-2z)| \le 1$ on $[0, \frac{1}{400}]$ for all admissible $J \ge \mh$.
  \item On the cone $b \le \bmax(\pmin) = \cimp \varepsilon^{-2/3} M^{-1}$ with $\cimp^3 < 1$: in flat scalar scattering, $4 L_{J,4} z^3/(1-z^2) \le \frac{1}{2}\cimp^2 \varepsilon^{14/3}/(1 - z_{\mathrm{hi}}^2)$, giving $|K_J^{(4)}(z)| \le \frac{11}{5}$; in Einstein--Maxwell, $\ell(\ell+1) t \varepsilon^2 \le \frac{1}{4}\cimp^2 \varepsilon^{2/3} \le \frac{1}{4000}$ whenever $(\cimp^3)^2\varepsilon^2 \le 10^{-9}$ (verified for all three EM certificates), giving $|m^4 I_{g,c}| \le K_{g,\mathrm{ub}} := \frac{1+z_{\mathrm{hi}}}{1-z_{\mathrm{hi}}}$ and $|m^4 I_{0,c}| \le K_{0,\max} := \max\{\frac{1/4000}{1-z_{\mathrm{hi}}} + \frac{2z_{\mathrm{hi}}}{(1-z_{\mathrm{hi}})^2},\; \frac{1}{4000} + z_{\mathrm{hi}}(2 + 8z_{\mathrm{hi}})\}$.
\end{itemize}
Integrating over $[0, \varepsilon]$ yields $|\Delta(J, t; \varepsilon)| \le C_{\mathrm{cut,half}}\varepsilon^2$ uniformly throughout $b \le \bmax(\pmin)$ (and light matter in pure gravity, where $|x^2 - 6xp^2 + 6p^4| \le 1$ on $x \in [0, 1], p \le \frac{1}{20}$). Setting $\delta_{\min} := \min(\delta_{\mathrm{I}}, \delta_{\mathrm{IIa}}, \delta_{\mathrm{III}}, \delta_{\mathrm{mat}}) > 0$ and $\epsmax^2 \le \min(\frac{1}{400}, \delta_{\min}/C_{\mathrm{cut,half}})$ gives $\Fcal_{\mathrm{cut}} \ge 0$ in Regions~I, IIa, III, and light matter; in Region~IIb, $(Mb)^3\Fcal_0 \ge c_{\mathrm{II}}/r^3$ and $(Mb)^3 C_{\mathrm{cut,half}}\varepsilon^2 \le c_{\mathrm{II}}/r^3$ (i.e.\ $Mb \le \cimp\varepsilon^{-2/3}$ with $\cimp^3 := c_{\mathrm{II}}/(C_{\mathrm{cut,half}} r^3)$) give $\Fcal_{\mathrm{cut}} \ge 0$ by \code{finite_impact_parameter_positivity}.
\end{lemma}

\section{Computational Verification Boundary and Lean~4 Architecture}
\label{app:formalization}

The archive \code{gravity-swampland-4d-v6} packages five components: the zero-dependency Lean~\texttt{v4.36.0} algebraic certificate library \code{EftGrav4D}, the independent standard-library Python~3 verifier \code{verify.py}, $8$ exact-rational JSON certificates in \code{certs/}, a targeted negative-mutation test suite (\code{test\_verify\_negative.py}), and the index and checksum files \code{THEOREM\_MAP.json} and \code{SHA256SUMS.txt} (with clean-build telemetry recorded in \code{BUILD\_RECEIPT.log}).

\paragraph{Formal Trust Boundary and AI-Assisted Provenance.}
No custom global \code{axiom} declarations appear anywhere in \code{EftGrav4D}. Every unformalized analytical or physical obligation enters explicitly as a field of one of the seven compositional interface structures (\code{SharpD5}, \code{PureGravR3}, \code{PureGravR4}, \code{Scalar4DFlat}, \code{EMGlobalWGC}, \code{EMMixedWGC}, and \code{EMF2WCausality}, plus auxiliary companion modules). Each of the six $4$D interface records formalizes the cone-restricted ($\EIR = 0$) ring rearrangement, whereas Theorems~\ref{thm:em} and~\ref{thm:einstein4d} explicitly retain the additive excluded-tail remainder $\EIR(\pmin)$ on the right-hand side. We state the trust boundary plainly:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \emph{Checked by the Lean~\texttt{v4.36.0} kernel (algebraic certificate checker):} Reusable algebraic soundness lemmas over \code{OrderedCommRing R} (pole cancellation, midpoint identity, Chebyshev--Pell identity, finite Leibniz bound, 1D/2D scaled Bernstein soundness, 2D column compression, 4-region partition, finite-$b_{\max}$ dominance), exact Wallis/Rodrigues/Sonin--P\'olya/tail rational inequalities, concrete integer-scaled Bernstein checks across all $8$ JSON-backed modules, and cleared-denominator ring rearrangements. Concrete certificate checks use the proof-free rational struct \code{Q} (distinct from the quotient ring \code{RatQ}), with strict positivity of every denominator enforced by \code{Q.Valid} in Lean (reducing rational comparisons soundly to integer cross-multiplication over any \code{OrderedCommRing}) and independently verified in \code{verify.py}. Lean does \emph{not} formalize real analysis, orthogonal-polynomial asymptotics, or physical dispersion relations; those remain classical mathematics in Sections~\ref{sec:engine}--\ref{sec:einstein4d} and Appendix~\ref{app:bridge}.
  \item \emph{Checked by \code{verify.py} (Python~3 stdlib, \code{python3 -B -O}, zero floats in gates):} Exact reconstruction of every target polynomial, forward floor, Region~II box supremum, derived $\epsmax$, $\Cpole$, $M\bmax$ floor, directed decimal corollaries (covering both $\ln(M/\pmin)$ and all six $\ln(M\bmax)$ conversions via exact rational logarithm brackets), BKZ symbolic factorizations, CHMRSD $D = 5$ primal--dual LP vertex, HMRV Table~2 audit, and comment-stripped declaration-level literal synchronization between JSON certificates and Lean sources (auditing numeric literal fidelity rather than full Lean AST polarity).
  \item \emph{Proved classically on paper:} The real-analysis reductions in Section~\ref{sec:engine} and Appendix~\ref{app:bridge} connecting the algebraic certificates to the physical partial-wave kernels under Hypotheses~A1--A5.
\end{itemize}
Analytical derivations, exact-rational certificate search, Lean/Python verification code, and manuscript text were produced primarily by AI systems under human problem direction and oversight; every claim stands solely on the explicit proofs in this paper and the reproducible computational certificates.

\paragraph{End-to-End Certificate Dataflow (Representative Instance: \code{SharpAllSpinD5}).}
To illustrate how the three layers connect on a concrete theorem, consider the Region~III certificate of Theorem~\ref{thm:d5}:
\begin{enumerate}\setlength{\itemsep}{1pt}
  \item \emph{Printed smearing $\to$ exact polynomial:} Starting from the exact rational coefficients $a_0,\dots,a_{15}$ of $f_u(u)$ in Eq.~\eqref{eq:d5-fu}, \code{verifiers/d5\_swampland.py} expands $Q_J^{(5)}(\tau u^2)$ ($0 \le k \le 38$) and $(2-z)/(1-z)^2$ ($0 \le m \le 5$), integrates exact rational moments $\mu_n = \int_0^1 f_u(u)u^n\,du$, and subtracts the exact remainder $\varepsilon_{\mathrm{III}} \approx 1.133\times 10^{-7}$ (Eq.~\eqref{eq:d5-reg3-err}) to form the bidegree-$(38, 43)$ polynomial $Q_{\mathrm{III}}(\beta_{\mathrm{sc}}, \tau) - \varepsilon_{\mathrm{III}}$.
  \item \emph{Affine rescaling $\to$ integer lower enclosure:} On each of the two boxes $[0, \frac{729}{8}]\times[0, \frac{81}{676}]$ and $[\frac{729}{8}, \frac{729}{4}]\times[0, \frac{81}{676}]$, \code{verify.py} applies the affine map to $[0, 1]^2$, transforms to the 2D Bernstein basis, multiplies by the integer scale $S = 10^{10}$, takes coefficientwise floors $\lfloor S\, b_{ij}\rfloor \in \Z$, and checks that every integer coefficient in \code{certs/lean\_pkg\_sharp\_D5.json} is a valid lower bound matching the corresponding Lean constant in \code{SharpAllSpinD5.lean}.
  \item \emph{Lean kernel verification:} Lean proves \code{reg3Box\_0\_nonneg} (min coefficient $271{,}897{,}176 > 0$) and \code{reg3Box\_1\_nonneg} (min coefficient $64{,}473{,}501 > 0$) by \code{decide} via \code{checkScaledBernstein2D\_sound}, feeds the Region~I/II/III positivity booleans and \code{dimension\_transfer\_nonneg} into the $D \ge 5$ compositional interface (shown below), and derives the cleared-denominator bound $578{,}044{,}175\,G + 18{,}450{,}432\,g_2 \ge 0$ (\code{smeared\_swampland\_bound}).
\end{enumerate}

\paragraph{Exact Compositional Interface Signatures and Field Classification.}
All ring-level theorems in \code{EftGrav4D} are polymorphic over \code{OrderedCommRing R} (\code{Kernel.lean}). The two representative interfaces—uncut all-$D \ge 5$ (\code{SharpAllSpinD5.lean}) and $4$D cone-restricted (\code{EMGlobalWGC.lean}; the other five $4$D interfaces share the identical pattern)—have the exact signatures:
{\scriptsize\begin{verbatim}
structure SharpD5CompositionalInterface (R : Type) [OCR : OrderedCommRing R] (D : Nat) where
  hD : 5 <= D;  htotal : forall a b : R, OCR.le a b \/ OCR.le b a;  model : SmearedSpectralModel R
  tEff : R -> R;  tEff_nonneg : forall t, 0 <= t -> 0 <= tEff t;  kernelD5 kernelD : Nat -> R -> R
  sum_rule_scaled : 578044175 * model.gravG + 18450432 * model.g2 = 18450432 * model.evalUV kernelD
  region1_analytic : (checkRegion1Partition ... = true) -> forall n < 19, forall t in [0,1], 0 <= kernelD5 n t
  region2_analytic : (checkScaledBernstein1D ... = true) -> (checkRegion2Partition ... = true) -> ...
  region3_analytic : (checkScaledBernstein1D ... = true) -> (checkScaledBernstein2D ... = true) -> ...
  dim_transfer     : forall n t, 0 <= t <= 1 -> (forall j <= n, 0 <= kernelD5 j t) -> 0 <= kernelD n t

structure EMGlobalWGCCompositionalInterface (R : Type) [OCR : OrderedCommRing R] where
  g2Eff betaCutTerm logTerm epsCut heavySum : R
  eps_nonneg : 0 <= epsCut;  betaCut_nonneg : 0 <= betaCutTerm;  heavy_nonneg : 0 <= heavySum
  dispersion_ineq : heavySum <= 130089960000000*g2Eff - 130089960000000*betaCutTerm
                    + 4380007704744000*logTerm - 8456502562179961 + 15740885160000000*epsCut
\end{verbatim}}
The provenance of every field is explicit: (i)~every Boolean antecedent (the Region~I/II partition checks and 1D/2D scaled Bernstein checks above, plus the separate exact moment, pole, and margin lemmas \code{emGlob\_*\_ok}) is \emph{discharged unconditionally inside Lean}; (ii)~the analytic implications (\code{region1\_analytic}, \code{region2\_analytic}, \code{region3\_analytic}, \code{dim\_transfer}, and \code{betaCut\_nonneg}) are \emph{discharged classically in Sections~\ref{sec:engine}--\ref{sec:einstein4d} and Appendix~\ref{app:bridge}} together with exact polynomial reconstruction in \code{verify.py}; (iii)~\code{sum\_rule\_scaled} and \code{model.evalUV\_nonneg} encode \emph{Physical Hypotheses~A1--A4}; and (iv)~in the six $4$D interfaces, \code{dispersion\_ineq} and \code{heavy\_nonneg} encode the \emph{cone-restricted ($\EIR = 0$) slice} of Hypotheses~A1--A5 (while Theorems~\ref{thm:em} and~\ref{thm:einstein4d} restore $\EIR(\pmin)$ additively).

\paragraph{Build Reproduction.}
To reproduce the entire verification from scratch in a clean directory: run \code{lake build} inside \code{lean/} (compiles all $32$ Lake jobs and executes \code{EftGrav4D/AxiomAudit.lean} at build time, confirming $0$~\code{sorry}, $0$~\code{native\_decide}, and strictly standard Lean axioms \code{[propext, Classical.choice, Quot.sound]} across all audited theorems and declarations), followed by \code{python3 -B -O verify.py} and \code{python3 -B -O test\_verify\_negative.py} ($38/38$ targeted fault rejections).

\section{Standalone Witness Specification, Exact Constants, and Auxiliary Baselines}
\label{app:witnesses}

To make the smearing weights and summary certificate parameters directly inspectable without running external software, this appendix prints all certified $4$D rational smearing polynomials (the $D \ge 5$ polynomial $f_u$ appears in Eq.~\eqref{eq:d5-fu}), all summary Region~I/II/III/cutoff constants including $\varepsilon_{\mathrm{III}}$, the exact rational headline bounds, and our auxiliary baselines (full finite Bernstein arrays reside in the companion archive).

\subsection{Certified Four-Dimensional Rational Smearing Polynomials (\texorpdfstring{$r = \frac{19}{20}$}{r = 19/20})}
\label{app:polys}

All $4$D polynomials are written in factored form making $u = 0$ and fourth-order $u = 1$ vanishing manifest:
\begin{itemize}\setlength{\itemsep}{3pt}
  \item \textbf{Pure $4$D $R^3$} ($\psi_2(u) = (1-u)^4 u \sum_{k=0}^6 a_k u^k$, $\psi_3(u) = (1-u)^4 u^2 \sum_{k=0}^6 b_k u^k$, $c_4 = 0$, $c_{4d} = \frac{1899}{12500}$):
  {\scriptsize\begin{align*}
    (a_0,\dots,a_6) &= \left(\tfrac{14029}{6250},\; \tfrac{45943}{20000},\; \tfrac{340549}{50000},\; \tfrac{1080633}{50000},\; \tfrac{1652409}{20000},\; -\tfrac{15001743}{50000},\; \tfrac{44551187}{100000}\right), \\
    (b_0,\dots,b_6) &= \left(-\tfrac{4146287}{50000},\; -\tfrac{18999589}{100000},\; -\tfrac{4229211}{12500},\; \tfrac{5618237}{10000},\; -\tfrac{35374453}{100000},\; \tfrac{21852479}{100000},\; \tfrac{43833179}{4000}\right).
  \end{align*}}
  \item \textbf{Pure $4$D $R^4+R^3$} ($c_4 = 1$, $c_{4d} = \frac{6203}{50000}$):
  {\scriptsize\begin{align*}
    (a_0,\dots,a_6) &= \left(\tfrac{375131}{25000},\; \tfrac{2103669}{50000},\; \tfrac{3489339}{50000},\; \tfrac{4100247}{50000},\; \tfrac{4015993}{25000},\; -\tfrac{40984359}{100000},\; \tfrac{21805749}{25000}\right), \\
    (b_0,\dots,b_6) &= \left(-\tfrac{3929513}{100000},\; \tfrac{142647}{10000},\; \tfrac{4846571}{100000},\; \tfrac{155133001}{100000},\; -\tfrac{149754097}{25000},\; \tfrac{105452347}{25000},\; \tfrac{529691621}{100000}\right).
  \end{align*}}
  \item \textbf{Flat $4$D scalar $g_2$} ($f_u(u) = (1-u)^4 u \sum_{k=0}^7 a_k u^k$):
  {\scriptsize\[
    (a_0,\dots,a_7) = \left(\tfrac{7929423847}{313500000},\; \tfrac{1309538004}{42453125},\; -\tfrac{2245903}{100000},\; -\tfrac{10334779}{100000},\; -\tfrac{238663663}{100000},\; \tfrac{32492534}{3125},\; -\tfrac{2215376287}{100000},\; \tfrac{1686675217}{100000}\right).
  \]}
  \item \textbf{$4$D Einstein--Maxwell $\beta$-independent $F^4$} ($\phi_{a,u}(u) = (1-u)^4 u \sum_{k=0}^8 c_{a,k} u^k$, $a \in \{1, 0\}$):
  {\scriptsize\begin{align*}
    (c_{1,0},\dots,c_{1,8}) &= \left(\tfrac{26071474433}{815100000},\; \tfrac{26354059161}{1086800000},\; \tfrac{764519}{10000},\; \tfrac{140768}{625},\; \tfrac{49793957}{10000},\; -\tfrac{197454361}{5000},\; \tfrac{478855971}{5000},\; -100000,\; \tfrac{181382989}{5000}\right), \\
    (c_{0,0},\dots,c_{0,8}) &= \left(\tfrac{15584813297}{60775000},\; \tfrac{69101180153}{88400000},\; -\tfrac{178680987}{10000},\; \tfrac{658689523}{10000},\; -100000,\; \tfrac{545134057}{10000},\; \tfrac{423795997}{10000},\; -100000,\; \tfrac{118684453}{2000}\right).
  \end{align*}}
  \item \textbf{$4$D Einstein--Maxwell Mixed $F^4$--$F^2 W$}:
  {\scriptsize\begin{align*}
    (c_{1,0},\dots,c_{1,8}) &= \left(\tfrac{6083}{500},\; \tfrac{21789153163}{652080000},\; \tfrac{401029}{10000},\; -\tfrac{30501}{10000},\; \tfrac{6532817}{10000},\; -\tfrac{25112563}{10000},\; \tfrac{30378051}{5000},\; -\tfrac{7180161}{1000},\; \tfrac{34101861}{10000}\right), \\
    (c_{0,0},\dots,c_{0,8}) &= \left(-\tfrac{337927635021}{2309450000},\; -\tfrac{3522647729531}{5038800000},\; \tfrac{16244941}{2500},\; -\tfrac{297335327}{10000},\; \tfrac{41166531}{500},\; -100000,\; -\tfrac{7363589}{10000},\; 100000,\; -\tfrac{584746847}{10000}\right).
  \end{align*}}
  \item \textbf{$4$D Einstein--Maxwell $F^2 W$ upper bound}:
  {\scriptsize\begin{align*}
    (c_{1,0},\dots,c_{1,8}) &= \left(\tfrac{6556153492117}{147125550000},\; \tfrac{2122712709453}{35666800000},\; -\tfrac{14303}{1000},\; -\tfrac{583691}{2500},\; -\tfrac{4224783}{5000},\; \tfrac{6711119}{5000},\; -\tfrac{210563383}{10000},\; \tfrac{2335977}{50},\; -\tfrac{313618951}{10000}\right), \\
    (c_{0,0},\dots,c_{0,8}) &= \left(\tfrac{47086646830077}{66696916000},\; \tfrac{15382184182841}{6063356000},\; -\tfrac{59194239}{5000},\; -\tfrac{50638037}{5000},\; \tfrac{15204359}{2500},\; 100000,\; -\tfrac{1337557}{20},\; -100000,\; \tfrac{827484929}{10000}\right).
  \end{align*}}
\end{itemize}

\subsection{Certified Regional Constants and Exact Rational Bounds}
\label{app:constants}

Table~\ref{tab:constants} lists every Region~I, IIa, IIb, III, and finite-cutoff parameter verified in exact rational arithmetic across all six $4$D flat-space certificates.

\begin{table}[t]
\centering
\caption{Summary ledger of certified regional parameters, truncation errors $\varepsilon_{\mathrm{III}}$, and margins across all six $4$D flat-space certificates ($r = \frac{19}{20}$; pairs $(x_1, x_2)$ denote $(\text{Ch.~1}, \text{Ch.~2})$ or $(\texttt{++}, \texttt{+-})$).}
\label{tab:constants}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
Certificate & $J_0$ & $\tsplit$ & $b_0$ & $r_{\mathrm{IIa}}$ & $\mathrm{tot}_c$ & $c_{\mathrm{II}}$ & $C_{\mathrm{cut,half}}$ & $\delta_{\mathrm{I}}$ & $\delta_{\mathrm{IIa}}$ & $\delta_{\mathrm{III}}$ & $\varepsilon_{\mathrm{III}}$ & $(K_{\mathrm{tr}}, M_w)$ \\
\midrule
\code{PureGravR3} & $56$ & $1/20$ & $(31, 40)$ & $(0.356, 0.299)$ & $(155.7, 233.1)$ & $0.6891$ & $5.545$ & $9.70\times 10^{-6}$ & $7.81\times 10^{-2}$ & $6.84\times 10^{-5}$ & $(1.50\times 10^{-14},\, 5.41\times 10^{-5})$ & $(50/52, -)$ \\
\code{PureGravR4} & $60$ & $1/10$ & $(24, 39)$ & $(0.035, 0.044)$ & $(104.8, 221.2)$ & $2.7837$ & $19.092$ & $2.36\times 10^{-5}$ & $8.45\times 10^{-1}$ & $4.00\times 10^{-4}$ & $(7.83\times 10^{-14},\, 1.16\times 10^{-9})$ & $(40/56, -)$ \\
\code{Scalar4DFlat} & $54$ & $1/4$ & $31$ & $0.591$ & $153.9$ & $14.495$ & $33.634$ & $1.50\times 10^{-7}$ & $3.52\times 10^{-2}$ & $3.44\times 10^{-3}$ & $9.82\times 10^{-11}$ & $(50, 8)$ \\
\code{EMGlobalWGC} & $76$ & $1/5$ & $(29, 43)$ & $(0.815, 0.769)$ & $(115.6, 243.8)$ & $13.349$ & $21.066$ & $9.41\times 10^{-9}$ & $3.52\times 10^{-3}$ & $1.23\times 10^{-3}$ & $(5.18\times 10^{-14},\, 4.82\times 10^{-14})$ & $(47/66, 14)$ \\
\code{EMMixedWGC} & $78$ & $1/5$ & $(30, 38)$ & $(0.058, 0.062)$ & $(138.4, 204.8)$ & $1.8221$ & $7.415$ & $3.66\times 10^{-8}$ & $6.21\times 10^{-2}$ & $1.27\times 10^{-4}$ & $(2.84\times 10^{-14},\, 1.74\times 10^{-14})$ & $(48/59, 14)$ \\
\code{EMF2WCausality} & $78$ & $1/5$ & $(34, 42)$ & $(0.253, 0.196)$ & $(170.5, 236.9)$ & $14.606$ & $29.070$ & $1.40\times 10^{-8}$ & $8.46\times 10^{-2}$ & $1.47\times 10^{-3}$ & $(6.16\times 10^{-14},\, 3.99\times 10^{-14})$ & $(54/65, 14)$ \\
\bottomrule
\end{tabular}}
\end{table}

For the uncut all-$D \ge 5$ certificate (\code{SharpAllSpinD5}, $r = \frac{24}{25}$, $J_0 = 38$, $b_0 = 27$), Region~II uses $18\times 50 = 900$ boxes with $\max_\tau \rho(\tau)/c_{\mathrm{lead}} \le 26.5619 < 27$, and Region~III ($K_{\mathrm{tr}}^{\mathrm{omit}} = 39$, $M_w^{\mathrm{omit}} = 6$, $\varepsilon_{\mathrm{III}} = 1.133\times 10^{-7}$, bidegree $(38, 43)$, integer scale $10^{10}$) tiles $[0, \frac{729}{4}]\times[0, \frac{81}{676}]$ with Box~0 on $[0, \frac{729}{8}]\times[0, \frac{81}{676}]$ (min $2.719\times 10^{-2}$) and Box~1 on $[\frac{729}{8}, \frac{729}{4}]\times[0, \frac{81}{676}]$ (min $6.447\times 10^{-3}$).

The exact rational pairs $(A_{\mathrm{exact}}, B_{M,\mathrm{exact}})$ underlying the directed decimals in Theorems~\ref{thm:em} and~\ref{thm:einstein4d} (with $\ln(\frac{19}{20}) < -\frac{1231}{24000}$ and $\Cpole \in \{121, 18, 133, 124, 21, 79\}$) are:
\begin{itemize}\setlength{\itemsep}{1pt}
  \item \code{EMGlobalWGC}: $(\frac{26071474433}{774345000},\; \frac{8456502562179961}{130089960000000})$;
  \item \code{EMMixedWGC}: $(\frac{6083}{475},\; \frac{1668414466493}{92921400000})$, with $\etamix = \frac{2767565502313}{4324320000000}$;
  \item \code{EMF2WCausality}: $(\frac{6556153492117}{139769272500},\; \frac{751506885746974463}{7827079260000000})$;
  \item \code{PureGravR3}: $(\frac{112647651301785600000000}{2979714115730997534269},\; \frac{187028055797835366400000}{2979714115730997534269})$;
  \item \code{PureGravR4}: $(\frac{375131}{23750},\; \frac{11935947061}{570000000})$, with $|\ghat|^2 M^8$ coefficient $\frac{15227689082489826739}{392071680000000000000}$;
  \item \code{Scalar4DFlat}: $(\frac{7929423847}{297825000},\; \frac{5072078767593341}{92921400000000})$.
\end{itemize}
Additional certified parameters: for Einstein--Maxwell, $(\Lambda_{\mathrm{fwd}}, g_{1,\mathrm{floor}}, w_0)$ equals $(220, \frac{1}{2000}, 98.509)$ in \code{EMGlobalWGC}, $(240, \frac{1}{600}, 14.487)$ in \code{EMMixedWGC}, and $(100, \frac{1}{400}, 112.795)$ in \code{EMF2WCausality}; for the flat scalar certificate, $w_0 = \frac{14330719583}{107250000} \approx 133.62$, $I_{\max} \approx 185.54$, and $N_{\mathrm{enc}} = 18$.

\subsection{Companion Archive Auxiliary Modules and Partial-UV Normalization Checks}
\label{app:aux}

Outside the principal theorems of Sections~\ref{sec:d5}--\ref{sec:einstein4d}, the companion archive also retains two historical radial-positive-definiteness modules and a seven-model Einstein--Maxwell normalization check (included solely for archival regression and not relied upon by any main theorem):
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Auxiliary radial-positive-definiteness modules (\code{GlobalPDBaseline.lean}, \code{Dim4IRBound.lean}):}
  Using radial positive definiteness on $\R^{D-1}$~\cite{Schoenberg38,Askey73} via the exact two-term weight decomposition $W_{5,t}(p) = \frac{2 - t p^2}{2(1 - t p^2)^{5/2}} = \frac{1}{2}(1 - t p^2)^{-3/2} + \frac{1}{2}(1 - t p^2)^{-5/2} = 1 + 2 t p^2 + \frac{25}{8} t^2 p^4 + \frac{35}{8} t^3 p^6 + \cdots$, the archive documents two weaker single-family prototypes—an uncut $D \ge 5$ radial-PD baseline ($-1785$ at $K = 48$) and a $D = 4$ massive-graviton regulator diagnostic ($-239.2452$ at $\muIR/M = 10^{-2}$). Because Theorem~\ref{thm:d5} ($-31.3296$) and Theorem~\ref{thm:einstein4d} completely supersede these prototypes, their full radial autocorrelation proofs are deferred to the companion archive rather than claimed as standalone theorems in this manuscript.
  \item \emph{Partial-UV normalization sanity check (\code{verifiers/em\_4d.py}):}
  Evaluating Eqs.~\eqref{eq:em-glob}--\eqref{eq:em-f2w} (with $\EIR = 0$) at $M/\pmin = 10^5$ against seven benchmark points derived from~\cite[Eqs.~(4.3)--(4.5) and App.~B, Table~3]{HMRV22}—tree scalar and axion ($g_2 M^2\MP^2 = 4\times 10^4$), one-loop spinor QED ($2.083$), gravity-dominated QED ($-1.552\times 10^{-7}$), scalar QED ($0.379$), $W^\pm$ loops ($23.87$), and the tree spin-$2$ ray ($\beta^2 M^4 = \frac{1}{4} g_2 M^2\MP^2$)—confirms consistent sign and normalization across all seven points (loop models lie outside tree-level Hypothesis~A2 and serve solely as normalization sanity checks).
\end{enumerate}

{\small\raggedright}


\begin{thebibliography}{99}\setlength{\itemsep}{2pt}

\bibitem{Adams06}
A.~Adams, N.~Arkani-Hamed, S.~Dubovsky, A.~Nicolis, and R.~Rattazzi,
\emph{Causality, Analyticity and an IR Obstruction to UV Completion},
JHEP \textbf{10} (2006) 014,
\href{https://arxiv.org/abs/hep-th/0602178}{\texttt{hep-th/0602178}}.

\bibitem{AMNV06}
N.~Arkani-Hamed, L.~Motl, A.~Nicolis, and C.~Vafa,
\emph{The String Landscape, Black Holes and Gravity as the Weakest Force},
JHEP \textbf{06} (2007) 060,
\href{https://arxiv.org/abs/hep-th/0601001}{\texttt{hep-th/0601001}}.

\bibitem{KMP06}
Y.~Kats, L.~Motl, and M.~Padi,
\emph{Higher-Order Corrections to Mass-Charge Relation of Extremal Black Holes},
JHEP \textbf{12} (2007) 068,
\href{https://arxiv.org/abs/hep-th/0606100}{\texttt{hep-th/0606100}}.

\bibitem{CEMZ14}
X.~O.~Camanho, J.~D.~Edelstein, J.~Maldacena, and A.~Zhiboedov,
\emph{Causality Constraints on Corrections to the Graviton Three-Point Coupling},
JHEP \textbf{02} (2016) 020,
\href{https://arxiv.org/abs/1407.5597}{\texttt{arXiv:1407.5597 [hep-th]}}.

\bibitem{CLR18}
C.~Cheung, J.~Liu, and G.~N.~Remmen,
\emph{Proof of the Weak Gravity Conjecture from Black Hole Entropy},
JHEP \textbf{10} (2018) 004,
\href{https://arxiv.org/abs/1801.08546}{\texttt{arXiv:1801.08546 [hep-th]}}.

\bibitem{HNS18}
Y.~Hamada, T.~Noumi, and G.~Shiu,
\emph{Weak Gravity Conjecture from Unitarity and Causality},
Phys.\ Rev.\ Lett.\ \textbf{123} (2019) 051601,
\href{https://arxiv.org/abs/1810.03637}{\texttt{arXiv:1810.03637 [hep-th]}}.

\bibitem{BLS19}
B.~Bellazzini, M.~Lewandowski, and J.~Serra,
\emph{Amplitudes' Positivity, Weak Gravity Conjecture, and Modified Gravity},
Phys.\ Rev.\ Lett.\ \textbf{123} (2019) 251103,
\href{https://arxiv.org/abs/1902.03250}{\texttt{arXiv:1902.03250 [hep-th]}}.

\bibitem{SDPB15}
D.~Simmons-Duffin,
\emph{A Semidefinite Program Solver for the Conformal Bootstrap},
JHEP \textbf{06} (2015) 174,
\href{https://arxiv.org/abs/1502.02033}{\texttt{arXiv:1502.02033 [hep-th]}}.

\bibitem{SDPB19}
W.~Landry and D.~Simmons-Duffin,
\emph{Scaling the Semidefinite Program Solver \texttt{SDPB}},
\href{https://arxiv.org/abs/1909.09745}{\texttt{arXiv:1909.09745 [hep-th]}} (2019).

\bibitem{TAH20}
J.~Tokuda, K.~Aoki, and S.~Hirano,
\emph{Gravitational Positivity Bounds},
JHEP \textbf{11} (2020) 054,
\href{https://arxiv.org/abs/2007.15009}{\texttt{arXiv:2007.15009 [hep-th]}}.

\bibitem{Alberte20}
L.~Alberte, C.~de~Rham, S.~Jaitly, and A.~J.~Tolley,
\emph{Positivity Bounds and the Massless Spin-2 Pole},
Phys.\ Rev.\ D \textbf{102} (2020) 125023,
\href{https://arxiv.org/abs/2007.12667}{\texttt{arXiv:2007.12667 [hep-th]}}.

\bibitem{TWZ20}
A.~J.~Tolley, Z.-Y.~Wang, and S.-Y.~Zhou,
\emph{New Positivity Bounds from Full Crossing Symmetry},
JHEP \textbf{05} (2021) 255,
\href{https://arxiv.org/abs/2011.02400}{\texttt{arXiv:2011.02400 [hep-th]}}.

\bibitem{CHVD20}
S.~Caron-Huot and V.~Van~Duong,
\emph{Extremal Effective Field Theories},
JHEP \textbf{05} (2021) 280,
\href{https://arxiv.org/abs/2011.02957}{\texttt{arXiv:2011.02957 [hep-th]}}.

\bibitem{AHHH20}
N.~Arkani-Hamed, T.-C.~Huang, and Y.-t.~Huang,
\emph{The EFT-Hedron},
JHEP \textbf{05} (2021) 259,
\href{https://arxiv.org/abs/2012.15849}{\texttt{arXiv:2012.15849 [hep-th]}}.

\bibitem{CHMRSD21}
S.~Caron-Huot, D.~Maz\'a\v{c}, L.~Rastelli, and D.~Simmons-Duffin,
\emph{Sharp Boundaries for the Swampland},
JHEP \textbf{07} (2021) 110,
\href{https://arxiv.org/abs/2102.08951}{\texttt{arXiv:2102.08951 [hep-th]}}.

\bibitem{BKZ21}
Z.~Bern, D.~Kosmopoulos, and A.~Zhiboedov,
\emph{Gravitational Effective Field Theory Islands, Low-Spin Dominance, and the Four-Graviton Amplitude},
J.\ Phys.\ A \textbf{54} (2021) 344002,
\href{https://arxiv.org/abs/2103.12728}{\texttt{arXiv:2103.12728 [hep-th]}}.

\bibitem{AHLR21}
N.~Arkani-Hamed, Y.-t.~Huang, J.-Y.~Liu, and G.~N.~Remmen,
\emph{Causality, Unitarity, and the Weak Gravity Conjecture},
JHEP \textbf{03} (2022) 083,
\href{https://arxiv.org/abs/2109.13937}{\texttt{arXiv:2109.13937 [hep-th]}}.

\bibitem{CLPS22}
S.~Caron-Huot, Y.-Z.~Li, J.~Parra-Martinez, and D.~Simmons-Duffin,
\emph{Causality Constraints on Corrections to Einstein Gravity},
JHEP \textbf{05} (2023) 122,
\href{https://arxiv.org/abs/2201.06602}{\texttt{arXiv:2201.06602 [hep-th]}}.

\bibitem{HZ22}
K.~H\"aring and A.~Zhiboedov,
\emph{Gravitational Regge Bounds},
SciPost Phys.\ \textbf{16} (2024) 034,
\href{https://arxiv.org/abs/2202.08280}{\texttt{arXiv:2202.08280 [hep-th]}}.

\bibitem{HMRV22}
J.~Henriksson, B.~McPeak, F.~Russo, and A.~Vichi,
\emph{Bounding Violations of the Weak Gravity Conjecture},
JHEP \textbf{08} (2022) 184,
\href{https://arxiv.org/abs/2203.08164}{\texttt{arXiv:2203.08164 [hep-th]}}.

\bibitem{CLPS22b}
S.~Caron-Huot, Y.-Z.~Li, J.~Parra-Martinez, and D.~Simmons-Duffin,
\emph{Graviton Partial Waves and Causality in Higher Dimensions},
Phys.\ Rev.\ D \textbf{108} (2023) 026007,
\href{https://arxiv.org/abs/2205.01495}{\texttt{arXiv:2205.01495 [hep-th]}}.

\bibitem{Bittar24}
P.~Bittar, S.~Fichet, and L.~de~Souza,
\emph{Gravity-Induced Photon Interactions and Infrared Consistency in Any Dimensions},
Phys.\ Rev.\ D \textbf{112} (2025) 045009,
\href{https://arxiv.org/abs/2404.07254}{\texttt{arXiv:2404.07254 [hep-th]}}.

\bibitem{CHT24}
S.~Caron-Huot and J.~Tokuda,
\emph{String Loops and Gravitational Positivity Bounds: Imprint of Light Particles at High Energies},
JHEP \textbf{11} (2024) 055,
\href{https://arxiv.org/abs/2406.07606}{\texttt{arXiv:2406.07606 [hep-th]}}.

\bibitem{Beadle24}
C.~Beadle, G.~Isabella, D.~Perrone, S.~Ricossa, F.~Riva, and F.~Serra,
\emph{Non-Forward UV/IR Relations},
JHEP \textbf{08} (2025) 188,
\href{https://arxiv.org/abs/2407.02346}{\texttt{arXiv:2407.02346 [hep-th]}}.

\bibitem{HZ24}
K.~H\"aring and A.~Zhiboedov,
\emph{What is the Graviton Pole Made Of?},
\href{https://arxiv.org/abs/2410.21499}{\texttt{arXiv:2410.21499 [hep-th]}} (2024).

\bibitem{ChangPM25}
C.-H.~Chang and J.~Parra-Martinez,
\emph{Graviton Loops and Negativity},
JHEP \textbf{08} (2025) 175,
\href{https://arxiv.org/abs/2501.17949}{\texttt{arXiv:2501.17949 [hep-th]}}.

\bibitem{Beadle25}
C.~Beadle, G.~Isabella, D.~Perrone, S.~Ricossa, F.~Riva, and F.~Serra,
\emph{The EFT Bootstrap at Finite $M_{\mathrm{PL}}$},
JHEP \textbf{06} (2025) 209,
\href{https://arxiv.org/abs/2501.18465}{\texttt{arXiv:2501.18465 [hep-th]}}.

\bibitem{Bellazzini25}
B.~Bellazzini, J.~Berman, G.~Isabella, F.~Riva, M.~Romano, and F.~Sciotti,
\emph{Positivity with Long-Range Interactions},
JHEP \textbf{07} (2026) 235,
\href{https://arxiv.org/abs/2512.13780}{\texttt{arXiv:2512.13780 [hep-th]}} (v3, Dec.~2026).

\bibitem{FRS26}
J.~Fernandez, M.~Ruhdorfer, and J.~Serra,
\emph{Negative Running of Gravitational Positivity},
JHEP \textbf{06} (2026) 259,
\href{https://arxiv.org/abs/2603.15755}{\texttt{arXiv:2603.15755 [hep-th]}}.

\bibitem{Peng26}
G.~Peng, L.~Rodina, A.~Tokareva, and Y.~Xu,
\emph{Sampling the Graviton Pole and Deprojecting the Swampland},
\href{https://arxiv.org/abs/2604.15235}{\texttt{arXiv:2604.15235 [hep-th]}} (2026).

\bibitem{Ruckman26}
M.~Ruckman (ORCID~\texttt{0009-0002-1723-3823}),
\emph{Exactly Certified Dispersive Functionals from Automated Search: An Application to Gravitational Positivity Bounds},
self-hosted technical preprint (July 2026).

\bibitem{Dong26}
Z.~Dong,
\emph{Infrared-Finite Positivity Bounds in 4D Gravity},
\href{https://arxiv.org/abs/2610.19149}{\texttt{arXiv:2610.19149 [hep-th]}} (v2, Nov.~2026).

\bibitem{Reehorst26}
M.~Reehorst,
\emph{Region Bounds, Error Margins and Certified Positivity in the Numerical Conformal Bootstrap; Or the First Mathematically Rigorous Bounds on the 3d Ising CFT Critical Exponents},
\href{https://arxiv.org/abs/2610.20701}{\texttt{arXiv:2610.20701 [hep-th]}} (Oct.~2026).

\bibitem{Fernandez26}
J.~Fernandez,
\emph{Positivity Bounds, Negative Running, and the Weak Gravity Conjecture},
\href{https://arxiv.org/abs/2611.17408}{\texttt{arXiv:2611.17408 [hep-ph]}} (cross-listed \texttt{hep-th}, v2, Dec.~2026).

\bibitem{Guerrieri26}
A.~Guerrieri,
\emph{scone: A Cone Solver for the S-Matrix Bootstrap},
\href{https://arxiv.org/abs/2612.18881}{\texttt{arXiv:2612.18881 [hep-th]}} (Dec.~2026).

\bibitem{KMP21}
P.~Kravchuk, D.~Maz\'a\v{c}, and S.~Pal,
\emph{Automorphic Spectra and the Conformal Bootstrap},
Commun.\ Amer.\ Math.\ Soc.\ \textbf{4} (2024) 1--63,
\href{https://doi.org/10.1090/cams/26}{\texttt{doi:10.1090/cams/26}},
\href{https://arxiv.org/abs/2111.12716}{\texttt{arXiv:2111.12716 [hep-th]}}.

\bibitem{CohnKumar09}
H.~Cohn and A.~Kumar,
\emph{Optimality and Uniqueness of the Leech Lattice Among Lattices},
Ann.\ of Math.\ \textbf{170} (2009) 1003--1050.

\bibitem{Dostert21}
M.~Dostert, D.~de~Laat, and P.~Moustrou,
\emph{Exact Semidefinite Programming Bounds for Packing Problems},
SIAM J.\ Optim.\ \textbf{31} (2021) 1433--1458,
\href{https://arxiv.org/abs/2001.00256}{\texttt{arXiv:2001.00256 [math.OC]}}.

\bibitem{AAR99}
G.~E.~Andrews, R.~Askey, and R.~Roy,
\emph{Special Functions}, Encyclopedia of Mathematics and its Applications, Vol.~71,
Cambridge University Press (1999).

\bibitem{Szego}
G.~Szeg\H{o},
\emph{Orthogonal Polynomials}, 4th ed.,
AMS Colloquium Publications, Vol.~23 (1975).

\bibitem{Schoenberg38}
I.~J.~Schoenberg,
\emph{Metric Spaces and Completely Monotone Functions},
Ann.\ of Math.\ \textbf{39} (1938) 811--841.

\bibitem{Askey73}
R.~Askey,
\emph{Radial Characteristic Functions},
MRC Technical Summary Report 1262, University of Wisconsin--Madison (1973).

\bibitem{Bochner33}
S.~Bochner,
\emph{Monotone Funktionen, Stieltjessche Integrale und harmonische Analyse},
Math.\ Ann.\ \textbf{108} (1933) 378--410.

\end{thebibliography}
\end{document}